\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.08in,top=1.04in,bottom=1.08in,headheight=15pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{18,69,87}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Observed laws and digit histories on distance fibers of random self-affine sets},
 pdfauthor={Mark Gladden - Astra 6.3}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\dist}{\operatorname{dist}}

\renewcommand{\dh}{\dim_{\mathrm H}}
\newcommand{\dpak}{\dim_{\mathrm P}}

\newcommand{\push}{_{\#}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calD}{\mathcal D}
\newcommand{\calK}{\mathcal K}
\newcommand{\calT}{\mathcal T}

\newcommand{\calH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\lam}{\lambda}

\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\dint}{\,d}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Observed laws and digit histories on distance\\[3pt]
fibers of random self-affine sets\par}
\vspace{12pt}
{\large Mark Gladden - Astra 6.3\par}
\vspace{4pt}
EQP.ai research laboratory
\end{center}
\begin{abstract}
Independent copies of a bounded offspring list of mean length greater
than one code a random set in $\R^{p+1}$, $p\ge2$, by integer-base
expansions. The mean label law factors into independent uniform slow
digits and a joint law on the two fastest axes of distinct bases.
We observe distances to $p$ centers whose difference matrix has all
maximal minors nonzero. Assume the optimized normalized entropy surplus $\beta$
is positive. Almost surely on survival, simultaneously for every such
tuple and every full-support fast reweighting with positive branching
entropy, positive surplus gives absolute continuity and nonpositive
surplus gives singularity. The positive-surplus readings are equivalent
to volume restricted to the outputs with Hausdorff fiber dimension
$\beta$. Almost every other nonempty fiber has a fixed dimension gap
below $\beta$. A common inverse recovers the spatial
input for singular laws up to a possible reflection when $p=2$.
The reflection can give partial overlap. For each tuple, at almost every
positive-surplus reading we compute Hausdorff and packing dimensions
simultaneously for empirical histories, including critical histories.
For eventual exact block counts with a power margin, packing dimension
uses a minimum over the entire future. Allowing vanishing errors gives
minima over proportional windows and can strictly increase the answer.
We also treat digit approximation and compute oscillating local
dimension spectra of conditional populations under additional
balance, drift, separation and sparsity assumptions. For similarity
codings we prove equivalence on almost every projection plane for
time-dependent rules near positive homogeneous finite-memory rules
of coded lower Hausdorff dimension above the projection dimension.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section[2]{\vskip .50em\@dottedtocline{1}{0em}{2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{The observation problem}\label{sec:intro}

A reading of a random point specifies a fiber. Changing the law of the
point can change the typical fiber, even on a fixed realization of the
set. We ask when different laws agree on which readings are negligible,
what can be recovered from a reading, and which digit records coexist
in a typical fiber. The last question requires control of a set of
readings chosen before specifying any of the records.

There are three different exceptional-set questions. For a countable
list of sampling laws fixed in advance, comparison of their readings
already transfers a whole-fiber result from an optimizer. We take
this as a baseline and give a short proof below. A law selected from
the realized tree requires a uniform comparison. Even that comparison
alone says nothing about the fibers where all densities vanish.
Finally, a history may be selected using the reading itself, including
a history whose own sampling measure would almost surely miss that
reading region. We construct witnesses for these choices inside one
closed fiber.

\subsection{Lists, measures and observations}
Fix $m\ge1$, integer bases $2\le A_i<B<C$ for $1\le i\le m$, and put
\[
 p=m+1,\qquad a=\prod_{i=1}^m A_i,\qquad c=\log C,\qquad
 r=c/\log B,\qquad \ell(j)=\lceil rj\rceil .
\]
All logarithms are natural unless a base is indicated. In estimates
$\mathsf C$ denotes a finite constant that may change between uses.
A label consists
of $m$ slow digits and a fast pair $(y,z)$ in bases $B,C$, called the
row and column. Each digit in base $b$ is in $\{0,\ldots,b-1\}$.
Starting from one root, give each vertex an independent copy of a random
ordered list of at most $D_0$ child labels. The mean length is $M>1$.
For each particular slow tuple and fast letter $i$ the expected count is
$MP_i/a$, where $P$ is a probability with support $S$ in the fast
alphabet. Only letters in $S$ will be used. Dependence and repetitions
within lists are allowed. Children have distinct identities.

The boundary $\partial\calT$ of realized rays is compact in the product
of the finite index sets. The coding map $\Pi$ sums successive digits
times inverse powers of their own bases. Write $K=\Pi(\partial\calT)$
and $(x,v)=(x,y,z)$ for spatial points with $x\in[0,1]^m$ and
$v=(y,z)$. A spatial condition on a coding requires at least one
realized ray and counts a point only once. Both expansions at a grid
boundary are allowed. For centers $o_0,\ldots,o_m\in\R^{m+2}$ let
\[
 F(X)=(|X-o_j|)_{0\le j\le m},\qquad K_t=K\cap F^{-1}(t).
\]
We call the tuple admissible if every $m$-column minor of the matrix
with rows $o_j-o_0$, $1\le j\le m$, is nonzero. Volume means Lebesgue
measure in the output dimension $p$.

For a probability $Q$ on $S$ write $H(Q)=-\sum Q_i\log Q_i$ with
$0\log0=0$. Use the row marginal $Q_y$ and define
\begin{equation}\label{eq:rates}
\begin{aligned}
 w_i&=\log(MP_i/a), &\lam(Q)&=\sum Q_i w_i, & b(Q)&=H(Q_y),\\
 J(Q)&=H(Q)+(r-1)b(Q)-c, & L(Q)&=J(Q)+\lam(Q),\\
 d(Q)&=c^{-1}\min(J(Q),L(Q)), &\beta&=\max_Q d(Q).
\end{aligned}
\end{equation}
The maximum ranges over the closed simplex. Throughout the distance
problem assume $\beta>0$. Strict means $d(Q)>0$. We reserve the term strict reading for
a reading sampled under a full-support strict law. The function $cd$ is
strictly concave, being the sum of $H$, a concave row term, a constant
and $\min(0,\lam)$. Its unique maximizer $Q_*$ has full support.
Mixing in a missing letter at proportion $\tau$ gains
$\tau\log(1/\tau)$ in joint entropy up to $O(\tau)$, while concavity
of the other terms bounds their losses by $O(\tau)$. Also $\beta\le1$.

For homogeneous sampling we use the domain
\[
 \calD=\{Q>0\text{ on }S:\ s_0(Q)=\log M-\KL(Q\Vert P)
                  =\log a+H(Q)+\lam(Q)>0\}.
\]
Here $\KL(Q\Vert P)=\sum Q_i\log(Q_i/P_i)$. Strict full-support laws
belong to $\calD$, since $H(Q)+\lam(Q)\ge \log B+L(Q)$.
For a vertex $u$ with fast word $i_1\cdots i_n$ put
\[
 b_Q(u)=\prod_{j=1}^n \frac{Q_{i_j}}{MP_{i_j}}.
\]
Sum the weights at later levels within a fixed ray cylinder and pass
to the limit to obtain its mass under $\Gamma_Q$. Write
$\mu_Q=\Pi\push\Gamma_Q$ and $\sigma_Q=F\push\mu_Q$. We use unnormalized
measures. At $Q=P$ normalizing gives the population law, obtained by
uniform sampling in distant generations. We use $\sim$ for mutual
absolute continuity and $\wedge$ for the greatest common submeasure.

\begin{theorem}[Observed laws and recovery]\label{th:laws}
Almost surely on survival the following statements hold simultaneously
for all $Q\in\calD$ and admissible tuples. The event precedes
both choices. Statements about volume-almost every output allow
a separate exceptional set for each tuple. The cylinder limits exist
and have finite positive total mass. Distinct $Q$ give mutually singular
spatial measures.

For every strict $Q$,
\[
 \sigma_Q\sim\LL^p|_{E_F},\qquad E_F=\{t:\dh K_t=\beta\},\qquad
 \LL^p(E_F)>0.
\]
There is a model-dependent $\Delta>0$ such that for volume-almost every
$t\notin E_F$ either $K_t$ is empty or $\dh K_t\le\beta-\Delta$.
Locally on the strict domain the reading measure is real analytic in
total variation. For compact families of strict laws in $\calD$ and
compact families of admissible tuples, some deterministic $\eps>0$
satisfies
\[
 \sup_{U,V,F}\int (d\sigma_U/d\sigma_V)^{1+\eps}\dint\sigma_V<\infty .
\]
Any prescribed finite power above one works for sufficiently close
laws on these compact sets.

One Borel $\HH^p$-null subset of $K$ carries all $\mu_Q$ with
$d(Q)\le0$. Thus their readings are singular to volume. For each
$F$ there is a Borel subset of this carrier of full $\mu_Q$-measure for all
these laws on which $F$ has a Borel inverse if $m\ge2$. When $m=1$
each ambiguity consists of two points with the same $x$, exchanged
by $T(x,v)=(x,T_0v)$ where $T_0$ reflects in the line through the fast
parts of the centers. Recovery modulo this symmetry is Borel. For
distinct non-strict $U,V$ in this case,
\begin{equation}\label{eq:meet}
 \sigma_U\wedge\sigma_V=F\push(\mu_U\wedge T\push\mu_V),\qquad
 \sigma_U\sim\sigma_V\quad\Longleftrightarrow\quad
 \mu_U\sim T\push\mu_V .
\end{equation}
Thus a strict and a non-strict law are always singular in observation.
For $m\ge2$ distinct non-strict laws also have singular observations.
In every dimension two distinct laws are equivalent in observation
for \emph{every} tuple precisely when both are strict.
For Lebesgue-almost every tuple in center space, the common inverse
is single-valued also when $m=1$.
\end{theorem}

The assertion concerns the spatial input on a carrier. Other points
of $K$ can solve the same equations. In general we leave open whether
$F(K)\setminus E_F$ can have positive volume. A special model in
Section~\ref{sec:balance} admits a whole-image conclusion.

\subsection{Exact schedules and histories}
Partition time into $I_k=((k-1)^2,k^2]\cap\N$. In an exact schedule
the counts on $I_k$ are nonnegative integers summing to $2k-1$,
and $q_k$ is this count vector divided by $2k-1$. A ray matches the
schedule if the counts are exact on all but finitely many blocks.
Write $K_t[T]$ for the corresponding part of $K_t$.

We give a common rate calculation for schedules and for the
optimization over histories. In block $k$ choose a distribution $q_k$
on $S^{l_k}$. For letters take $l_k=1$. For full histories take
\begin{equation}\label{eq:tiles}
 l_k=\max\{1,\lfloor\log(k+1)/(10\log|S|)\rfloor\}.
\end{equation}
At every slot in the block use the three rates
\[
 H(q_k)/l_k,\qquad H((q_k)_y)/l_k,\qquad
 l_k^{-1}\E_{q_k}\sum_{i=1}^{l_k}w_{\omega_i}.
\]
Here the marginal is the entire row word. Denote cumulative sums through
$j$ by $H_j,B_j,W_j$ starting at zero, and write
\begin{equation}\label{eq:profile}
 \begin{aligned}
 G(j)&=H_j+B_{\ell(j)}-B_j-cj,\qquad S_j=G(j)+\min_{0\le i\le j}W_i,\\
 d&=\liminf_j\frac{S_j}{cj},\qquad
 D=\limsup_j\frac{\inf_{i\ge j}S_i}{cj},\\
 D_*&=\inf_{L\in\N,\,L\ge1}\limsup_j
             \frac{\min_{j\le i\le Lj}S_i}{cj}.
 \end{aligned}
\end{equation}
The subscript distinguishes the surplus $S_j$ from the alphabet $S$.
The denominator in both packing expressions uses $j$. Outside
the margin hypothesis below the tail infimum defining $D$ is
allowed to be $-\infty$. All increments
of $S_j$ are bounded and $S_j\le cj+O(1)$.
The notation $\dpak$ means packing dimension, equivalently the
infimum over countable covers of the supremum of upper box dimensions.
We use this characterization also for arbitrary subsets. At a cut $i\le j$ we count particles up to
$i$, then available pairs up to $j$ and extra rows to $\ell(j)$.
The slow coordinates cancel from the exponential rate after slicing.
The remaining exponent is $G(j)+W_i$. This explains the first
minimum in \eqref{eq:profile}. A later loss of possible continuations
can also reduce the number of cylinders needed at the current scale.
This is the reason for a second minimum in the packing problem.

A full history records for every finite fast word its number of starts
through time $n$, modulo an error $o(n)$ for each word. Equivalently,
empirical shift measures are identified if their difference tends weakly
to zero, by uniform approximation of continuous tests by cylinder
functions. For a choice $(q_k)$ assign to each slot the expected number
of occurrences wholly within a $q_k$-word divided by $l_k$, then sum
through $n$. These sums define its history. In the letter version
record just the one-letter counts, with $l_k=1$. We also allow a
blockwise letter version, identifying sequences of block distributions
whose differences tend to zero. Here use $q_k$ itself as the block
distribution. In each version one may select any collection of histories.

\begin{theorem}[One fiber for all choices]\label{th:hist}
On the same event, for each admissible $F$ there is a volume-full
subset of $E_F$, hence a full set under every strict $\sigma_Q$, on
which all the following hold simultaneously.

For every exact schedule $T$, the section is empty if $d<0$ and has
Hausdorff dimension at most zero if $d=0$. There exists
$\gamma_0<1$ depending only on the model such that if
\begin{equation}\label{eq:margin}
 S_j\ge b j^\gamma\quad\text{eventually},\qquad
 b>0,\qquad \gamma_0<\gamma<1 ,
\end{equation}
then $K_t[T]$ contains a compact set supporting a diffuse probability and
\[
                  \dh K_t[T]=d,\qquad \dpak K_t[T]=D.
\]
This includes all $d>0$, in which case $D=D_*$. For arbitrary unions
of exact schedules, delete negative $d$ and take the supremum of $d$
for Hausdorff dimension if any remain, subject to possible emptiness at
zero. Within \eqref{eq:margin} the packing dimension of any nonempty
family's union is the supremum of $D$.

For each of the three notions of history retain all choices $(q_k)$
with accepted history and $d\ge0$. The corresponding section is empty
if and only if no choice remains. Otherwise it has continuum cardinality
and its Hausdorff and packing dimensions are respectively
\[
                         \sup d,\qquad \sup D_* ,
\]
over retained choices. In particular the collection can be prescribed
by any condition on accumulation sets of empirical measures.
Every nonempty section defined by histories has infinite Hausdorff measure for
each gauge $\exp(-(\log(1/\rho))^\xi)$, $0<\xi<1$.

For an invariant probability $\eta$ on $S^{\N}$ consider rays generic
for $\eta$, meaning that every fast word has its prescribed limiting
frequency. Both dimensions equal
\begin{equation}\label{eq:eta}
 d(\eta)=\big[h(\eta)+(r-1)h(\eta_y)-c+\min(0,\textstyle\int w\,d\eta)\big]/c
\end{equation}
when this number is nonnegative. Here $h$ is entropy rate and $w$ uses
the first symbol. A negative value gives emptiness. No ergodicity is
needed. The infinite gauge measure assertion applies even at zero. The same conclusions for
a limiting letter distribution $Q$ use $d(Q)$ even on a simplex face.
\end{theorem}

The exceptional readings can depend on $F$. The histories, their
unions and the homogeneous input law can all be chosen after the
realization and the reading, with the stated restrictions. We do not
classify bare exact schedules at $d=0$. Section~\ref{sec:split} shows
why that question differs from the critical history test. It also
exhibits one plan with $d=D=0$ whose blockwise relaxation has
packing dimension $\log 2/(4\log 5)$ at the same readings. The
boundary here concerns a target on a tree with $\beta>0$.
We make no assertion for $\beta=0$.

\subsection{Related results and proof strategy}
Sections~\ref{sec:tree}--\ref{sec:inverse} prove
Theorem~\ref{th:laws}. Proposition~\ref{pr:transfer} gives
the comparison for two inputs. Its translation estimate in
Section~\ref{sub:translation} leads to Lemma~\ref{lem:zero} and
the converse in Section~\ref{sec:gap}. Sections~\ref{sec:upper}--%
\ref{sec:split} prove Theorem~\ref{th:hist}.
Corollary~\ref{cor:conditional} concerns individual conditional
probabilities for a countable list fixed in advance.
Theorem~\ref{th:digits} in Section~\ref{sec:approx} uses the
intermediate cut at the start of a long run.
Theorem~\ref{th:balanced} transfers the separate count spectrum
of Theorem~\ref{th:mass} to conditional measures under extra
hypotheses. Section~\ref{sec:orth} proves Theorem~\ref{th:orth}
independently of the random tree.

We refer to the theorem numbering of the versions in the bibliography.
The distance configuration is a pinned $p$-star. For general compact
sets, Borges, Ou and Pasquariello \cite[Theorem 1.1]{BOP} prove existence
of pins in the set giving positive volume under a dimension bound.
Here the observer may be any admissible tuple, including centers
outside the set. The hypothesis is a surplus condition on the list
model.
Coordinate projections of random sponges have entropy formulae in
Barral and Feng \cite[Theorems 2.7--2.8 and 2.12]{BFs}. One can encode
a repeated label by an additional faster coordinate recording child
identity. At the first two visible cuts the entropy of the weights is
$s_0$ and the mean visible entropies are $\log a+H(Q)$ and $\log a+b(Q)$.
For $d(Q)\ge0$, $s_0\ge\log a+b(Q)$. Clipping the visible entropies
at $s_0$ and weighting by differences of reciprocal logarithms gives
$m+(H(Q)+\min(0,\lam(Q)))/c+(1/\log B-1/c)b(Q)=p+d(Q)$.
The entropy $s_0$ is already the largest possible weight entropy
at this mean fast marginal. Indeed distribute expected weight $Q_i$
over all occurrences of $i$ in the probability space of lists with a
distinguished child, of total counting mass $MP_i$. Concavity of
$-x\log x$ bounds the contribution by $-Q_i\log(Q_i/(MP_i))$.
Uniform independent slow digits also maximize the remaining suffix
entropies. For any marginal the first clipped term is at most
$\log a+H(Q)+\min(0,\lam(Q))$, the next at most $\log a+b(Q)$,
and the slower terms at most their full values. Thus the ambient
optimization gives $p+\beta$. Equal slow bases can be grouped.
For a related clipped entropy formula with independent edge labels
in a self-similar system satisfying the open set condition see Allaart
and Streck \cite[Theorem 2.1]{AS}.

Intermediate cuts and a future minimum occur explicitly in Barral and
Brunet \cite[Definition 2.3, (2.5), Theorem 2.4]{BB} for inhomogeneous
Mandelbrot measures. For example, for a single visible axis with
cumulative entropy $T_j$ and weight entropy $T_j+W_j$, the corresponding
algebra with the first cut allowed at zero gives
\[
 \min\{T_j+\min_{i\le j}W_i,\ \inf_{i\ge j}(T_i+W_i)\}
   =\inf_{v\ge j}(T_v+\min_{i\le v}W_i).
\]
Split the minimizing index at $j$ and use monotonicity of $T_v$.
An auxiliary axis of finite base $D'$ would first stop around
$cj/\log D'$, costing up to $O(j/\log D'+1)$ in the cut comparison.
Their two-sided dimension theorem has a positive lower average
weight-entropy hypothesis. We work out the fixed-product reduction
below. For invariant measures on symbolic full shifts the two
deterministic entropy terms of \eqref{eq:eta} are already the generic
set formula of Barral and Feng \cite[Theorem 1.7]{BFw}, with weights
$1/c$ and $1/\log B-1/c$.
Attia and Barral \cite[Theorems 1.1--1.2]{AB}
study simultaneous accumulation sets on branching boundaries.
Here we need chronological constraints in spatial sections, including
cases where the lower surplus vanishes.

Rapaport \cite[Theorem 3.1, Corollary 3.2 and Remark 3.3]{Rap}
gives equivalence of projections of singular inputs in every direction
for a class of strongly separated planar similarities with irrational
rotation and an exceptional set of contraction parameters. In that
setting, applying their conditional dimension result at maximizing
weights and then transferring null sets already gives the whole
fiber dimension for the other qualifying laws by slicing.
Jin and Sahlsten \cite[Theorems 1.1--1.2]{JS} obtain full surplus
on almost all of each projection for self-similar sets of dimension
above the target dimension in ambient dimension at least three
with dense rotations. They obtain equivalence on the whole projection
for positive weights with finite energy of some order above the
target dimension. See also their planar Diophantine result \cite{JSp}.
A self-similar copy can supply a fixed fraction of volume at the
scale of a ball when the projected densities are uniformly integrable
over rotations. An elongated random descendant need not supply such
a fraction. For a coordinate projection of a Mandelbrot measure,
Barral and Feng \cite[Theorems 3.1--3.2]{BF} compare it with its own
Bernoulli expectation, including reverse integrability under additional
offspring hypotheses. Different reweightings can have singular
expectations.
Shmerkin and Suomala \cite[Theorems 4.1 and 12.8]{SSu} give uniform
martingale and section results under spatial independence hypotheses.
In our model several particles can occupy a single rectangle and a
single list can affect many fine cells. We average a slow-coordinate
indicator at the root of an equation for coincident readings, then use
independence between parents. Quantitative control under changes of
tails gives both comparison of laws and pointwise control over a
countable tree of approximations to histories. For the converse from
zero density we also need a translation estimate.

The singular case involves a different uniformity issue.
Bara\'nski, Gutman and \'Spiewak \cite[Theorem 3.1]{BGS} give almost
sure injectivity for a fixed probability on an appropriate null carrier
under generic linear perturbations. Squared distances are precisely
such perturbations of a fixed quadratic vector up to constants.
For simultaneous dimension and embedding results under transversality,
relative dimension separability and regularity assumptions see
B\'ar\'any, Simon and \'Spiewak \cite[Theorem 2.7]{BSS}. Their
near-bi-Lipschitz conclusion requires an ambient Assouad dimension
below the target dimension, which fails on $K$ on survival.
We will separate two kinds of null carriers to handle prescribed
tuples and the whole family of laws. Later sections treat approximation
by terminating digits, actual conditional masses in a more restrictive
model, and a separate comparison for ordinary orthogonal projections.

\subsubsection*{How far a product measure calculation goes}
Here is a more precise comparison with \cite[Theorems 2.1 and 2.4,
Proposition 2.2]{BB}. Fix in advance one sequence of uniformly
positive fast laws $Q_i$, independent over times, and define
$H_j,B_j,W_j$ by adding the corresponding single-letter rates.
Suppose $d>0$ in \eqref{eq:profile}. Encode child positions by
interior digits of an auxiliary base $D'>\max(C,D_0+1)$, using
only attainable indexed labels, and use the time-$i$ weights
$Q_i(e)/(MP_e)$ on children of fast letter $e$. Their expected
sum is one. Positive weights and their positive expectations on
attainable indexed labels are uniformly bounded away from zero
and infinity. Hence the normalized weight moments are bounded
and the log-moment series of \cite[Theorem 2.1]{BB} converges with
linear normalizer and power two. Every coordinate avoids each
extreme digit with probability uniformly bounded below in the
mean path law. This verifies the boundary condition. The cumulative
weight entropy is $n\log a+H_n+W_n$, whose lower average is
positive by the cut at $n$, since $H_n+W_n\ge n\log B+S_n-O(1)$.

At log scale $cj+O(1)$ the first cut in \cite[(2.5)]{BB} is
$cj/\log D'+O(1)$. For cuts $n$ from there to $j$ the mixed entropy is
\[
 n\log a+H_n+W_n+H_j-H_n+B_{\ell(j)}-B_j+mcj-n\log a
                  =pcj+G(j)+W_n
\]
up to bounded integer errors. Including the missing early cuts
changes the minimum by $O(j/\log D'+1)$ since $w$ is bounded.
At $n\ge j$, including the future term, the expression becomes
\[
 n\log a+H_n+W_n+\sum_i(cj-n\log A_i)_+
                  +B_{\max(n,\ell(j))}-B_n+O(1).
\]
This is at least $pcj+S_n-O(1)$. The slow terms give at least
$mcj$, and at most $(n-j)c+O(1)$ of row entropy is missing from
the clock at $n$. Thus the liminf after division by $cj$ lies
between $p+d$ and $p+d+O(1/\log D')$. The same calculation covers
arbitrary integer log scales by taking $j$ within one of the
corresponding column depth.

Forgetting the index cannot increase either dimension of a measure
and costs at most $\log D_0/\log D'$. A visible carrier lifts inside
its product with the index Cantor set, coverable in the second
factor at radius $\rho$ by $O(\rho^{-\log D_0/\log D'})$ balls.
Apply this to Hausdorff covers or to upper box covers followed by
countable decomposition. The visible measure is unchanged by $D'$.
Letting $D'$ grow through integers therefore recovers its ambient
Hausdorff dimension $p+d$ on nondegeneracy. In the single visible
axis example above with $t$ children, means $m_i$ and prescribed
uniformly positive laws $q_j$, the same calculation uses weights
$q_j(i)/m_i$, entropy increments $H(q_j)$ and drift increments
$\sum_i q_j(i)\log m_i$. With positive lower linear surplus and
separated column digits, taking also the limsup gives the tail
minimum for packing by the displayed identity. The removed index
costs at most $\log t/\log D'$. To see that the liminf gives the
usual lower surplus, write $S'_j=T_j+\min_{i\le j}W_i$.
If $\liminf S'_j/j=d'>0$, then for any $\epsilon\in(0,d')$,
$\inf_{i\ge j} S'_i\ge (d'-\epsilon)j$ eventually, while testing
at $j$ gives the reverse liminf. These reductions are for a fixed
product input. Even when the expected block frequencies are tracked
to vanishing error, they impose no exact type on each late block
and give no witnesses at a specified common reading.

\section{Uniform estimates on the realized tree}\label{sec:tree}

Uniform convergence of branching random walk martingales has a
general theory due to Biggins \cite{Big}. We give a bounded-list
proof including a uniform estimate for growing families of tests.
Write $\pi_Q$ for the iid label law with uniform independent slow
digits and fast distribution $Q$. For any function of the first $n$
labels, summing its values over generation $n$ and taking expectation
gives $M^n$ times its $\pi_P$-integral, by induction. With weights $b_Q$
one gets its $\pi_Q$-integral. We use closed rectangles in affine
simplex coordinates contained in $\calD$, with nonempty relative
interior in the affine space. Countably many interiors cover $\calD$.

\begin{lemma}\label{lem:tree}
On each such box the cylinder limits are continuous in $Q$, with
$\E\sup_Q\Gamma_Q(\partial\calT)<\infty$. Almost surely the masses
are strictly positive on survival simultaneously throughout $\calD$.
There is a deterministic $\kappa>0$ per box such that, with a finite
random constant,
\[
 Z_j(Q)=\sum_{|u|=j}b_Q(u)\le C_\omega,\qquad
                 \max_{|u|=j} b_Q(u)\le C_\omega e^{-\kappa j}.
\]
For each prescribed array of at most $\exp(n^H)$ tests $0\le f\le1$
of the first at most $n^H$ labels at index $n$, with $H$ fixed, let
$k=\lfloor n^\delta\rfloor$, $0<\delta<1$, or a fixed positive
fraction of $n$ rounded down. Almost surely eventually, for all these
tests and all $Q$ on the box,
\begin{equation}\label{eq:tests}
 \left|\Gamma_Q(f)-\sum_{|u|=k} b_Q(u)
       \pi_Q(f\mid\text{labels of }u)\right|\le \mathsf C{} e^{-\kappa' k}
\end{equation}
for some $\kappa'>0$. The estimate holds also for any finite terminal
conditional sum at depth at least $k$. The array may be supplied by
independent randomness. The event is for a prescribed array
or countable collection of arrays. The tests inside an array may
subsequently be selected using the tree.
\end{lemma}

\begin{proof}
Uniformly on the box there exist $1<q\le2$ and $\theta<1$ with
\[
 \E\sum_{|u|=j}b_Q(u)^q
 =\left(\sum_i MP_i(Q_i/(MP_i))^q\right)^j\le\theta^j.
\]
The sum at one is one and its derivative is $-s_0(Q)$. Conditional
on the past the increments of $Z_j$ are sums of independent centered
variables bounded by a constant times the parent weights. Their summed
$q$-moment is bounded by a constant times the sum of the $q$th powers
of the bounds. Indeed subtract independent copies by Jensen, insert
independent signs by symmetry, take the second moment in signs and
use $(\sum a_i^2)^{q/2}\le\sum|a_i|^q$.
For any normed-space valued polynomial of degree at most $l$ on the
box, its supremum is at most twice its maximum on a rectangular mesh
of step $\epsilon/(1+l)^2$ for small fixed $\epsilon$. Apply Markov's
polynomial derivative inequality on each rescaled interval to scalar
linear functionals and use duality. The mesh size is polynomial in $l$.
Apply this to the increments and the vector of vertex weights in the
maximum norm. Summing the resulting $L^q$ estimates with a small
exponential factor proves the bounds, uniform convergence and the
integrable supremum. The same reasoning in every descendant tree
gives consistent cylinder limits. For fixed $Q$ expectation of total
mass is one. The zero probability solves the offspring generating
function fixed point equation by positivity of all factors, so it
equals extinction.

For each $Q$, continuity supplies a deterministic open neighborhood
on which the limiting mass is bounded below by some positive constant
with positive probability. Indeed use countably many shrinking
neighborhoods and rational bounds. Take a countable subcover.
On survival generation sizes tend to infinity. To see this, if the
extinction probability is positive, its power with exponent the
current size is the conditional extinction probability and tends to
zero on survival. Otherwise sizes are nondecreasing and cannot stay
bounded since $M>1$. For each neighborhood independent subtrees at a
large generation therefore give a success somewhere almost surely
(the failure probability on sizes at least $L$ is at most $(1-p_0)^L$
for success probability $p_0$). The product above the success is
everywhere positive.

For \eqref{eq:tests} expose the conditional sum one level at a time.
The level $j$ centered independent contributions given the past are
bounded by $\mathsf C{} b_Q(u)$. On the past event $Z_j\le R$ and
$\max b_Q\le R e^{-\kappa j}$ their squared bounds sum to at most
$\mathsf C{}R^2e^{-\kappa j}$. Hoeffding's inequality gives failure probability
at most $2\exp(-c_R e^{\kappa j/2})$ for threshold $e^{-\kappa j/4}$
on that event. Each increment is polynomial of degree at most
$j+1+\lceil n^H\rceil$. Apply the mesh bound, summing the failures
at its points over tests, $j\ge k$ and $n$. Use all integer $R$ and
the first part of the proof. Summing the increment thresholds proves
the assertion, including the limit since the tests use finite words.
Conditioning proves the independent-array version.
\end{proof}

In particular tests of mean probability $a_n(Q)$ cost at most
$C_\omega e^{\mathsf C{} k}a_n(Q)+\mathsf C{}e^{-\kappa'k}$ by the minimum label mass.
For tests of positions after $k$ the main term in \eqref{eq:tests}
is $Z_k(Q)a_n(Q)$. We may use the lemma in any remaining subtree
conditional on a fixed finite history. Only countably many arrays
will be taken. Applying it to unions of type classes gives the
simultaneous law of large numbers for every fixed word frequency.
Indeed disjoint residue classes of starts give exponential deviations
for each fixed tolerance by Hoeffding, and the number of count vectors
is polynomial, so even all their unions fit the bound. Use $k=o(n)$.
Both fast coordinates vary on $S$, since a constant coordinate gives
$J\le0$. Hence none of the coordinate expansions is eventually extreme
on these full sets. The limiting fast type is a Borel spatial statistic
there. This proves the spatial singularity assertion.

\begin{lemma}[Thin tubes]\label{lem:tube}
Uniformly on a law box, the coded mean law of every affine
hyperplane tube of radius $\rho<1$ is $O(\rho^\zeta)$ for some
$\zeta>0$. At $\rho=e^{-b n}$ for fixed $b>0$ the realized $\mu_Q$
give exponentially small masses uniformly over the planes and laws,
almost surely. This holds also for the depth $n$ weighted atoms with
arbitrary continuations inside their coding rectangles when
$b<\min_i\log A_i$.
\end{lemma}
\begin{proof}
The common mean support spans the ambient space. In fact the fast
support has dimension greater than one. Restrict $Q_*^\N$ to a
positive-mass event where the cumulative pair and row informations
differ from their expectations by at most $\epsilon j$ at all
sufficiently large $j$ with fixed onset. A ball of radius $C^{-j}$
meets boundedly many cells specifying $j$ pairs and rows to $\ell(j)$.
Subtracting the two row sums gives mass at most
$O(\exp[-cj-jJ(Q_*)+O_r(\epsilon j)])$. Small $\epsilon$ proves
the claim by covering. Slow coordinates fill their cube.
Choose fixed-length cylinders near affinely independent points so that
at least one misses any sufficiently thin tube, by compactness of
normalized planes meeting a bounded box. Each has uniformly positive
probability. Pullback through $j$ digits increases thickness by at
most $C^j$. Iterate the loss for a constant multiple of
$\log(1/\rho)$ blocks. For realized measures take a net of normalized
planes of mesh $\rho$ on the bounded range and test prefix corners at
depth $O_b(n+1)$ with enlarged thickness $O(\rho)$. The net has
$\exp(O_b(n))$ points. Use \eqref{eq:tests} with $k$ a sufficiently
small fraction of $n$. For the last assertion the depth $n$ corners
already suffice and we stop the conditional sums there.
\end{proof}

\section{Localized densities with uniform control}\label{sec:transfer}

Subtract squared distances and invert the slow minor. An invertible
affine change of the squared outputs gives
\begin{equation}\label{eq:normal}
 \mathcal F(x,v)=(s,g(s,v)),\quad s=x+Rv,\qquad
 g(s,v)=|s-Rv-o_{0,x}|^2+|v-o_{0,v}|^2 .
\end{equation}
Here $R$ is the inverse slow minor times the fast columns. All its
entries are nonzero by column replacement and for $m\ge2$ it has
rank two. On the nonnegative orthant squaring is one-to-one and
preserves volume null sets in both directions, by countable localization
away from coordinate faces and separate treatment of the faces.
We often use $t$ for the transformed output. Total variation (mass of
the variation measure) is preserved by this Borel change on the range.

Fix a row $R_j$. Write
\[
 \mathfrak d=\det\begin{pmatrix}g_v\\-2R_j\end{pmatrix},\qquad
 g_{s_jv}=-2R_j .
\]
The vanishing of $\mathfrak d$ is a proper affine plane in $(x,v)$
since $g_v=2(v-o_{0,v})^{\mathsf T}-2(x-o_{0,x})^{\mathsf T}R$
in these coordinates. On compact admissible parameter sets its
gradient is bounded below. We use product boxes in parameters and
$(s,v)$ with nonnegative smooth cutoffs $\chi$ supported inside
a larger regular box in $(s,v)$. Require $|\mathfrak d|\gtrsim u$
and one fixed $|g_{v_i}|\gtrsim u$ on that box, $0<u\le1$.
All constants below refer to compact parameter sets.

Here are precise conventions for varying boxes. On a bounded region
containing the relevant $(s,v)$, take a rectangular grid in parameters
and variables of side $\epsilon_0 u$. Use translates of a smooth
partition of unity subordinate to doubled cubes (normalize translates
of a bump positive on a unit cube). Retain terms meeting
$|\mathfrak d|\ge u$. On a fixed enlargement of each retained cube
the two margins hold, by uniform derivative bounds, if $\epsilon_0$
is sufficiently small. Include the parameter partition factors in
$\chi$. These cutoffs sum to one on the indicated region of good
determinant and at most one elsewhere. The number of terms is
$O(u^{-D_1})$ for a dimension-dependent $D_1$, and first derivatives
are $O(u^{-1})$. One may shrink $\epsilon_0$ further to use the
alternative below for the divided equation. Use a countable exhaustion
of parameter sets. For fixed localizations a countable family suffices
to cover $\mathfrak d\ne0$. In estimates $u^{-A}$ allows a fixed
power, enlarged finitely many times. Exponents in exponential rates
will depend on the model and the bounds on the laws, while leading
constants and starting depths may depend on the compact parameter set.

\subsection{The deterministic input}

Let $\nu$ be a finite fast subprobability on $S^\N$. We also integrate
its coded fast point $v$ with this notation, retaining symbolic
restrictions such as $[i_1\cdots i_k]$. Put $R_k^\nu(w)=\nu[w]/P[w]$
where $P[w]$ is product probability. At a generation $k$ particle use
weight $M^{-k}R_k^\nu(w)$ and extend with independent uniform slow tails
and the conditional fast tail under $\nu$. A zero weight is omitted.
These extensions need not lie in $K$. They are consistent in conditional
mean. Denote the limiting path measure by $\Gamma(\nu)$ when it exists.

Fix a nonnegative smooth bump $\psi$ on $\R^2$ of $L^2$ norm one
with support diameter less than one. Set $\psi_i=C^i\psi(C^i\,\cdot)$.
Use a scalar component $1$ and, initially for finitely many $i\ge1$,
components $\sqrt{u_i}\psi_i(\cdot-v)$ in separate copies of $L^2(\R^2)$,
where $0\le u_i\le e^{2ci+1}$. Denote their Hilbert direct sum including
the scalar by $\calH$. The inner product kernel is
\begin{equation}\label{eq:kernel}
 \calK(v,v')=1+\sum_i u_i(\psi_i*\widetilde\psi_i)(v-v'),\qquad
                         \widetilde\psi_i(x)=\psi_i(-x).
\end{equation}
Terms are nonnegative, vanish at distances $\ge C^{-i}$ and the
autocorrelations are uniformly positive at distances $\le d_0 C^{-i}$
for small fixed $d_0>0$. At distance $\rho=|v-v'|\ge C^{-J}$
the size and first derivatives are $\le e^{A(J+1)}$.
We allow infinitely many terms by passage to the limit in squared
norms. No pointwise infinite Hilbert mark is required.

Assume for $9/10\le\gamma\le1$, $a_0>0$ and $H_0\ge1$ that
\begin{equation}\label{eq:input}
\begin{aligned}
 (a/M)^k\sup_w R_k^\nu(w)&\le H_0 e^{-a_0 k},\\
 \sup_{w,v}\frac{(a/M)^k}{P[w]}
       \int_{[w]}\frac{\calK(v,v')}{\rho}\dint\nu(v')
         &\le H_0 e^{-a_0 k^\gamma},\\
 \sup_v\int_{\rho\le C^{-i}}\frac{\calK(v,v')}{\rho}\dint\nu(v')
         &\le H_0 e^{-a_0 i^\gamma}.
\end{aligned}
\end{equation}
Here $|w|=k$ and the inequalities include zero depth.
We may divide by $H_0$ throughout and restore it by linearity.

\begin{prop}[Uniform transfer]\label{pr:transfer}
Under \eqref{eq:input}, $\Gamma(\nu)$ exists with mean label law
equal to uniform slow digits times $\nu$. On each fixed chart the
localized transformed extensions have densities $D_k$ with values in
$\calH$ and converge in output $L^2$ almost surely uniformly in chart
parameters. The limit $D_\infty$ represents the localized path measure.
For $k$ large the tail $\sup_{l\ge k}\sup_{\rm chart}\|D_l-D_k\|_2$
is bounded by
\begin{equation}\label{eq:decay}
 H_0 C_1 u^{-A} e^{-a_1 k^\gamma}
\end{equation}
except with probability at most $C_1\exp(-\exp(a_1 k^\gamma))$.
This estimate applies also on the varying charts when $\log(1/u)=O(k)$.

For two inputs with the same constants, agreeing in mark weights
through $n$ and differing on depth $n$ fast words by total variation
at most $H_0 e^{-a_2 n}$, the chart supremum of the $L^2$ distance
of their vectors at any depths $\ge n$, including infinity, is at most
\begin{equation}\label{eq:couple}
 H_0 C_1 u^{-A}\exp(-a_3 n^{\gamma^3})
\end{equation}
outside probability $C_1\exp(-\exp(a_3 n^{\gamma^3}))$, provided
$\log(1/u)$ is at most a sufficiently small multiple of $n^{\gamma^3}$.
Here $a_2>0$ is fixed. For fixed charts the expected squared suprema
in these two estimates obey the same bounds with $H_0^2$ and possibly
changed constants and positive rates.
\end{prop}

\begin{proof}
First take $H_0=1$. The conditional second moment of a parent's total
child weight is bounded by its maximum possible value times its
conditional mean. Thus the sum of expected conditional variances
at generation $k$ is at most
$D_0 M^{-k-1}\sup R_{k+1}^\nu$ times the initial total mass.
This is exponentially summable. The same bound works for the sum
over disjoint cylinders of earlier depth by independence.
The expected sum of squares of depth $k$ limiting cylinder masses
is bounded by $M^{-k}\sup R_k^\nu$ plus this tail of variances.
Consequently the limits give a consistent atomless path measure with
the asserted expectation by $L^2$ convergence on cylinders.
On each fixed label cylinder every sufficiently late approximation
has expectation equal to its product input mass. Summability of
the squared-cylinder estimate makes the largest limiting cylinder
mass tend to zero almost surely. Domination
of deterministic inputs passes to limits for any countable comparisons
by the finite-generation inequalities.

\subsubsection*{Coincidence integrals}
For a full label word at depth $k$ let $f$ denote its localized
output vector including $R_k^\nu$ but omitting $M^{-k}$.
Its slow density is $a^k\one_I(s-Rv)$ for the prefix rectangle $I$.
Its fast measure is $\nu|_{[w]}/P[w]$, without conditioning denominators.
In a mixed product at the same parameter with another such word
of depth $l$ use the
corresponding primed factors. At fixed $s_{-j}$ (all coordinates but
$j$), $v,v'$ consider
\[
             G_0(s_j)=g(s,v)-g(s,v').
\]
For $\rho>0$ this affine function and its derivative, divided by $\rho$,
are the two rows defining $\mathfrak d$ at the midpoint in $v$, applied
to the unit difference. The least singular value is $\gtrsim u$.
On the enlarged box either $|G_0|\gtrsim u\rho$ everywhere relevant
or $|G_0'|\gtrsim u\rho$. This follows directly since $G_0'$ is
constant in $s_j$. More explicitly, writing $a_*$ for a fixed
lower bound on the least singular value divided by $u$, if
$|G_0'|<a_*u\rho/2$ then $|G_0|\ge a_*u\rho/2$ on the entire
common interval. The midpoint lies in the enlarged box by convexity.
At a relevant root $s_j^*$ the integrand after
eliminating $s_j$ is
\begin{equation}\label{eq:root}
 \frac{a^{k+l}\chi(s,v)\chi(s,v')\one_I(s-Rv)\one_{I'}(s-Rv')
                 \calK(v,v')}{|G_0'(s_j^*)|}.
\end{equation}
Integrate in $s_{-j}$ and the two fast measures. Use zero if there is
no contributing root. For unequal marks use their common coordinates
with geometric mean weights.

To justify the formula, smooth only the last output coordinate by a
smooth compact probability kernel, with independent widths in the two
factors. Their scalar product uses a convolution of height at most
a constant divided by the larger width and support within a constant
times that width. The $s_j$ integral costs $O((u\rho)^{-1})$ either
by change of variable or because a contributing width must be
$\gtrsim u\rho$. For the same marks the last line of \eqref{eq:input}
gives domination even for two different fast measures obeying that
bound for the common marks. For general marks first truncate to finitely many terms, with
a finite multiple of $1/\rho$ as dominating kernel. Pass to the
full mixed product by Cauchy--Schwarz on the tails of the two
separate squared norms. The diagonal has measure zero.
Free-coordinate endpoint hits are Lebesgue null. For an endpoint
in coordinate $j$ of $I$, fix $v,s_{-j}$ and substitute the endpoint
plus $(Rv)_j$ into $s_j$. The other point must lie on a level of
$g(s,\cdot)$. A strip of width $d$ in the value of this function
can be covered by $O(u^{-1}/d)$ balls of radius $O(d)$.
In each interval of length $d$ on the other axis the bounded first
derivative enlarges the range by $O(d)$. Monotonicity in the solved
fast variable with derivative bounded below in modulus by a constant
times $u$ leaves an interval of length $O(d/u)$. This argument
also covers a strip of width $w\ge d$ by $O((1+w/(ud))/d)$ such
balls. Each ball has mass at most
\[
 \mathsf C{} d\exp[-a_4(\log(1/d))^\gamma]
\]
by \eqref{eq:input}, for $d$ small. This proves nullity on letting
$d$ decrease, also at the primed endpoint by exchange. Dominated
convergence for the two widths gives the same limit for every mixed
product, hence a Cauchy limit in $L^2$ for each word. Continuous tests
identify it. Nonnegative summation of component squared norms gives
the infinite version by \eqref{eq:root}. Conditional mean consistency
of the vectors follows by mixing the next digit.

\subsubsection*{A modulus including sharp indicators}
We give details because both the law and the observer will vary.
For words of depths $\le k+1$, even after summing all terms with
generation factors in a squared increment, changing the parameters by
at most $e^{-bN}$ changes its squared norm by at most
\begin{equation}\label{eq:mod}
 C_2 u^{-A} e^{A(k+1)}
 \left[e^{-a_5 J^\gamma}
      +e^{A(J+1)}\big(e^{-bN}+e^{-a_5 N^\gamma}+\tau\big)\right].
\end{equation}
Here $b>0$ is fixed, $J\ge1$, $J+\log(1/u)$ is a sufficiently small
fraction of $N$, and $\tau=0$ for parameter changes. The same bound
holds for the squared norm of a difference of two depth $k$ extensions
at the same parameters if their prefix variation at $N\ge k$ is
$\tau$ and their marks agree through $N$, with $b=\log B$.
Constants multiplying the displacement can be absorbed in $C_2$.

Indeed all counting, slow factors and outside inverse word probabilities
cost at most $e^{A(k+1)}$. For the second assertion discard marks
above $N$ in the squared norms, at cost $\mathsf C{} u^{-A}e^{A(k+1)-a_0 N^\gamma}$
by their support and the last line of \eqref{eq:input}. Use the squared
triangle inequality for these discarded coordinates. Couple common
mass separately within each depth $N$ word, moving points by $O(B^{-N})$.
Expand the remaining squared difference into scalar products.
Use the product of two independent couplings for the two integration
variables, comparing each mixed product with the unchanged product.
Unmatched mass on the separated range costs the $\tau$ term.
In either assertion remove separations below $2C^{-J}$ by a smooth
cutoff, paying the first term by the last line of \eqref{eq:input}
in each product. The outer fast mass is at most one and the last
line of \eqref{eq:input} applies to the inner measure at $J-O(1)$.
This uses the common truncated kernel, dominated by both original
kernels. On the remaining range the parts with unmatched mass cost
at most the supremum of the integrand times $2\tau$ before multiplying
by the outside word factors.

On the separated range a contributing root has denominator at least
a constant times $uC^{-J}$. The affine root formula, the enlarged
chart and extension of the cutoffs by zero give root displacements
and changes of smooth factors at most
$\mathsf C{} u^{-A}e^{A(J+1)}e^{-bN}$. Indeed the denominator and numerator
change by $O(e^{-bN})$, and division and one derivative use only
fixed powers of the inverse denominator. For affine equations
$A_1 x+B_1=0$, $A_2 x+B_2=0$ with a bounded first root, the
root difference is at most
$\mathsf C(|A_1-A_2|+|B_1-B_2|)/|A_2|$ and the change
in reciprocal absolute slope at most $|A_1-A_2|/|A_1 A_2|$.
Thus when $J+\log(1/u)$ is a sufficiently small fraction of $N$,
the slope stays at least a constant times $uC^{-J}$ in modulus
and the root displacement is $o(u)$. A contributing root persists
in the larger box. The kernel times the separation cutoff has
derivative $O(e^{A(J+1)})$ there. A changed free indicator costs
the displacement bound in free Lebesgue measure since the corresponding
coordinate of $s-Rv$ is a translate of that free variable.
For a solved indicator, substitute its old endpoint as above.
The strip width in $g$ is at most $\mathsf C{} u^{-A}e^{A(J+1)}e^{-bN}$.
Cover at the \emph{original} radius $e^{-bN}$, using at most
$\mathsf C{} u^{-A'}e^{A'(J+1)}e^{bN}$ balls by the strip argument. Thus the
mass costs at most $\mathsf C{} u^{-A'}e^{A'(J+1)}e^{-a_5 N^\gamma}$.
One may interchange the two products if the contributing root is
on the other side. For a change of law this strip test on either
side depends only on the original two points on that side. Their
joint submeasure is bounded by the product of the two marginals
since the couplings were taken independently. No conditional strip
estimate given a matched word of length $N$ is needed.
These estimates use unnormalized fast restrictions
dominated by their original measures before the outside factors.
They prove \eqref{eq:mod}. In particular the finite-stage squared
norms are continuous on fixed charts.

\subsubsection*{Averaging and concentration}
Condition a $\pi_P$ word at depth $k$ on all its fast letters and its
first $i$ slow tuples, $i\le k$. In \eqref{eq:root} for its squared
norm the root is independent of the remaining slow digits. Drop one
indicator. The other holds with probability at most $2^m a^{i-k}$
including boundaries. The outer fast integral has mass $R_k^\nu$.
The inner one divided by $P[w]$ and including $\calK/\rho$ is
$\le(M/a)^k e^{-a_0 k^\gamma}$. Thus this conditional average is at
most $\mathsf C{} u^{-1} a^i M^k R_k^\nu e^{-a_0 k^\gamma}$. Average also over
the remaining fast letters, replacing $R_k^\nu$ by $R_i^\nu$.
With $\epsilon_k=e^{-a_0 k^\gamma}$ the nonnegative word function
$H_k=u\|f\|_2^2/(M^k\epsilon_k)$ satisfies
\begin{equation}\label{eq:word}
             \E_{\pi_P}(H_k\mid\text{first }i)\le \mathsf C{} b_0^i,
            \qquad b_0=\max(1,Me^{-a_0})<M .
\end{equation}

For any terminal function satisfying \eqref{eq:word} let $X_i$ be
$M^{-i}$ times the sum of its prefix conditional means over particles
at depth $i$. Given the tree to that depth, $X_{i+1}$ is a sum of
independent nonnegative parent contributions bounded by
$d_i=\mathsf C{}D_0(b_0/M)^{i+1}$ with total conditional mean $X_i$. The chord
bound for the exponential on $[0,d_i]$ gives
\[
 \E(e^{tX_{i+1}}\mid\calT_i)\le
       \exp[(t+C' d_i t^2)X_i]\qquad(td_i\le1).
\]
Backward iteration from small $t_0>0$ keeps the arguments below
$2t_0$, since $4C't_0\sum d_i<1$ can be imposed. Hence $X_k$ has
uniformly bounded exponential moment at $t_0$.

The same moment bound applies with terminal function
$\E_{\pi_P}(H_{k+1}\mid\text{first }k)$ by the tower property.
In deriving \eqref{eq:word} only one of the two slow indicators
was averaged. They depend on the same slow digits.

The density increment is a sum of conditionally independent centered
Hilbert vectors. The bound on each norm is
$M^{-k}(\|f\|_2+D_0 M^{-1}\max_{\rm child}\|f_{\rm child}\|_2)$.
The largest child square costs at most its mean square divided by
the smallest positive mean label probability. Thus the sum of squared
bounds is at most
\[
 \mathsf C{} u^{-1}\epsilon_k M^{-k}
 \sum_{|v|=k}\big(H_k(v)+\E_{\pi_P}(H_{k+1}\mid v)\big).
\]
By the exponential moment it is at most $\mathsf C{} u^{-1}\epsilon_k^{3/4}$
except with probability $O(\exp(-c_1\epsilon_k^{-1/4}))$.
The conditional mean of the increment norm is at most the square
root of the sum of squared bounds. Changing a parent changes this
norm by at most twice its bound. The bounded differences inequality
(obtained by exposing the parents and applying the exponential
Hoeffding bound to the scalar martingale differences) at threshold
$\mathsf C{} u^{-1/2}\epsilon_k^{1/4}$ gives the same order of failure.

To take the supremum, expand the squared increment into inner
products of words at depths $k,k+1$. There are at most
$(D_0^k+D_0^{k+1})^2$ ordered pairs, including coincident words.
The inverse fast word probabilities cost at most
$(\min_{e\in S}P_e)^{-2(k+1)}$ and the slow factors at most
$a^{2(k+1)}$. These costs are included in $e^{A(k+1)}$ in
\eqref{eq:mod}. Use $J=\lceil k^3\rceil$, $N=\lceil k^7\rceil$
there with $b=1$.
The interpolation error is smaller than any fixed exponential in $k$
for large $k$, even with $\log(1/u)=O(k)$. A net of log size $O(N)$
suffices in the finite-dimensional parameter box. Sum the failures
and thresholds from depth $k$ onwards to obtain \eqref{eq:decay}.
On a fixed chart, a deterministic bound $\mathsf C{} u^{-A} e^{A(k+1)}$
for each increment follows from \eqref{eq:root}. This and the failure
bounds give the stated mean-square estimate by summing root mean
squares. The finite suprema used here are measurable by continuity.
For \eqref{eq:couple} compare at depth
$k=\lfloor\epsilon_2 n^{\gamma^2}\rfloor$ with $N=n$ and
$J=\lfloor\epsilon_1 n^\gamma\rfloor$. First choose $\epsilon_1$
small to absorb the separated errors including $e^{-a_2n}$, then
$\epsilon_2$ small to absorb $e^{A(k+1)}$ in both errors.
Indeed, apart from powers of $u^{-1}$ and constants the two
logarithmic errors in \eqref{eq:mod} are at most
\[
 A\epsilon_2 n^{\gamma^2}-a_5(\epsilon_1/2)^\gamma n^{\gamma^2},
 \qquad
 A\epsilon_2 n^{\gamma^2}
       +(A\epsilon_1-\min(b,a_5,a_2))n^\gamma .
\]
The inputs have already been divided by $H_0$. Both bounds can
thus be made negative by a fixed multiple of $n^{\gamma^2}$.
The two tails from \eqref{eq:decay} now cost
$O(u^{-A}\exp(-a_1(\epsilon_2/2)^\gamma n^{\gamma^3}))$,
and $\log(1/u)=O(k)$ as required. This proves \eqref{eq:couple}
and, using the fixed-chart tail bound in mean square, the expectation
version. The powers of $u^{-1}$ and the exponent $A$ in the mesh
and word costs can all be taken independent of compact patch since
only finitely many derivatives, products and divisions and a fixed
alphabet are used.

Finally the extensions converge weakly in space by convergence on
fixed tree cylinders and shrinking diameters, first testing finitely
many continuous marks. Thus the limiting vectors represent the
localized path measure for every parameter on the event of convergence.
\end{proof}

Disintegrate the cutoff path measure over transformed output volume,
writing $\zeta_t$ for the finite conditional measure (its probability
conditional multiplied by the scalar density). The spaces are standard
Borel. For almost every $t$ it is carried by the closed ray fiber and
\begin{equation}\label{eq:disint}
 \zeta_t(\partial\calT)=(D_\infty)_0(t),\qquad
 \|D_\infty(t)\|_{\calH}^2=\iint\calK(v,v')\dint\zeta_t\dint\zeta_t'.
\end{equation}
The prime denotes a second variable of the same measure. Test each
component against continuous output tests and a countable dense set
of $L^2$ bump-variable tests. This identifies the convolutions of
the transverse conditional with $\psi_i$. Sum the finite squared norms
and use monotone convergence. The null set can include all failures
of specified countably many full-measure path conditions. In particular
this procedure can be done at once for countably many inputs, for
each $F$ separately. On a fiber of \eqref{eq:normal} the map
$v\mapsto(s-Rv,v)$ is bi-Lipschitz.

\subsection{A translation estimate}\label{sub:translation}
We need a further deterministic consequence when $\gamma=1$ and
only the scalar is used. Denote output translation by $\tau_h$.
For $|h|\le C^{-n}$ and $J+\log(1/u)$ sufficiently small compared
with $n$,
\begin{equation}\label{eq:trans}
 \|\tau_h D_k-D_k\|_2^2
 \le C_3 H_0^2 u^{-A}e^{A(k+1)}
               \big(e^{-a_6 J}+e^{A(J+1)-a_6 n}\big).
\end{equation}
To prove it, split the input fast plane into disjoint half-open squares
of side $C^{-J}$, retaining their output densities separately. For
pairs of squares at distance $\le 3C^{-J}$ bound translated inner
products by half the sum of the two untranslated squared norms.
There are boundedly many neighbors. The sum of those squares of norms
is bounded by the first term using \eqref{eq:root} for pairs at
distance $\le 2C^{-J}$ and \eqref{eq:input}. This step avoids any
derivative assumption on translated coincidences near the diagonal.
For the other pairs use $s+h_s$ and an additive shift in the last
coordinate in the second factor. The difference is still affine
in $s_j$, with value and derivative perturbed by $O(|h|)$.
Indeed expanding $|s+h_s-Rv'-o_{0,x}|^2$ adds only
a constant and a linear term in $s$. On the enlarged box the
untranslated value and derivative cannot both be smaller in modulus
than $a_*u\rho/2$. Since $|h|/(uC^{-J})$ tends to zero the same
alternative holds with halved constants. In the endpoint test
the level in the primed variable is now one of
$g(s+h_s,\cdot)$, with the same partial derivative margin.
Smoothing as before gives the mixed product.
The displaced slow indicators, root and smooth factors have exactly
the separated bounds in \eqref{eq:mod}, with $N=n$, $b=c$ and the
original fast points unchanged. Sum the integrals over these disjoint
pairs before applying the strip bounds. This proves \eqref{eq:trans}
by expanding the squared difference. In particular the estimate
contains no factor equal to the square of the number of fast
squares. For the near pairs the bounded number of neighbors
multiplies the sum of self-products. For the far pairs each point
of the product integration domain occurs only once.

\section{Comparison of strict laws}\label{sec:strict}

\subsection{A fixed tail after a finite prefix}
Fix a small law box about a strict $Q^0$ and write $h_0=H(Q^0)$,
$b_1=b(Q^0)$, $\lambda_0=\lam(Q^0)$. Allow independent letters
with laws anywhere in this box. Restrict the product to words with
every prefix type of length $\ge N$ within a fixed small tolerance
of $Q^0$. The lost mass is $O(e^{-a_7 N})$ by Hoeffding if the box
is small compared with the tolerance. For any desired sufficiently
small $\delta>0$, shrinking tolerance and box, on supported words
\begin{align}
 \log \nu[\text{$k$ pairs, rows through }l]
    &\le -kh_0-(l-k)b_1+\delta l+O(N+1),\quad l\ge k,\label{eq:band}\\
 \left|\sum_{i\le k} w_{\omega_i}-k\lambda_0\right|
    &\le\delta k+O(N+1).\nonumber
\end{align}
Indeed compare all log probabilities with those of $Q^0$, subtract
the two row prefix informations, and bound short prefixes by $O(N)$.
The pattern upper bound uses its unrestricted probability.

These estimates imply \eqref{eq:input} with $\gamma=1$,
$H_0=e^{O(N+1)}$ and a fixed positive rate. To check the first line
use $h_0+\lambda_0\ge\log B+L(Q^0)$. A ball of radius $C^{-j}$
meets boundedly many patterns of $j$ pairs and rows to $\ell(j)$,
so the saving against inverse distance on that annulus is
$jJ(Q^0)-O(\delta j+N+1)$. In the second line of \eqref{eq:input}
the multiplier is $\exp(-\sum_{i\le k} w_{\omega_i})$.
For $j\ge k$ drop the prefix inside the integral to obtain saving
\[
             (j-k)J(Q^0)+k L(Q^0)-O_r(\delta j+N+1).
\]
For $j<k$ keep all $k$ pairs and rows to $\max(k,\ell(j))$.
The saving is at least $kL(Q^0)-O_r(\delta k+N+1)$ since
$(\ell(k)-\ell(j))\log B\le(k-j)c+O(1)$.
Distances above one use the first line. Summing proves the bounds.
With smaller tolerances one may include $u_i=C^{\alpha i}$ for
$0<\alpha<d(Q^0)$ by paying at most $\alpha c\max(j,k)+O(1)$
in either range. At depth zero the scalar root estimate alone needs
only $J(Q^0)>0$.

\subsubsection*{What a countable comparison requires}
For two fixed laws $U,V$ on this box use $U$ through time $n$,
then $V$, with the same restriction from fixed $N$. Compare the
resulting \emph{infinite} tree measure with the restricted $U$
measure. The two deterministic restrictions differ through $n$
by variation $O(e^{-a_7 n})$, since the tests through $n$ agree
and only later failures can change the masses. Hence on each
chart \eqref{eq:couple} gives $L^2$ convergence of the densities
uniformly in the observer almost surely. Even weak $L^2$ convergence
along a subsequence would allow testing by the indicator of any
$\sigma_V$-null set in a bounded box. Each switched input is
dominated by a finite multiple of $V^\N$, so its path limit is
dominated by the same multiple of $\Gamma_V$. Thus the limiting
localized reading vanishes on the test. Exhaust $N$ by monotone
domination and equality of expected masses, remove the determinant
plane by Lemma~\ref{lem:tube} and interchange $U,V$. Subdivision
of strict segments proves the qualitative result for countably
many predetermined pairs.

A single distant change need not preserve the margin. Take
$A=2,B=3,C=6$ with every label once, so $w=0$. Let $U$ have
uniform rows and independent column probabilities $(.95,.01,\ldots,.01)$
with five $.01$ entries. Let $V$ have rows $(.98,.01,.01)$
and uniform independent columns. Both are strict by \eqref{eq:rates},
but a change from $U$ to $V$ after $n$ gives
\[
 G(n)/n=H(U)+(r-1)b(V)-c+O(1/n)\longrightarrow
              H(U)+(r-1)b(V)-c<-.34 .
\]
Here $G$ uses the single-letter rates at the actual times of the
change. The countable argument does not justify choosing the laws
from the tree. We next estimate a polynomial with a fixed tail.

\subsubsection*{Uniform approximation}
Let $P_{n,F}(Q)$ be the reading measure from generation $n$ with
weights $b_Q$ followed by the fixed deterministic tail $\pi_{Q^0}$.
Use either output coordinate system consistently. We claim
\begin{equation}\label{eq:poly}
      \sup_{Q,F}\|P_{n,F}(Q)-\sigma_Q\|_{\TV}
                        \le C_\omega e^{-\kappa n}
\end{equation}
on the box and compact admissible parameter sets, with $\kappa>0$
independent of the latter compact set.

For a fixed $Q$ compare $Q^\N$ with the product changing from $Q$ to
$Q^0$ after $n$. Restrict both as in \eqref{eq:band} with
$N=\lfloor\epsilon_1 n\rfloor$. Their depth $n$ restrictions differ
by $O(e^{-a_7 n})$ in variation because all prefix tests through
$n$ agree and later failures have this total probability. This rate
is independent of $\epsilon_1$. Compare the infinite stage of the
first with generation $n$ of the second by \eqref{eq:couple}, using
$u=e^{-\epsilon_2 n}$. The second stage has the switched fast
conditional tails, including the restriction. On the bounded output
box $L^2$ controls $L^1$. Sum over the partition of unity of
Section~\ref{sec:transfer}. Taking $\epsilon_1,\epsilon_2$ sufficiently
small absorbs $H_0$ and all polynomial costs in $1/u$, leaving exponential
accuracy and summable failure probabilities even for polynomially many
laws per $n$. The residual is supported in a tube of width $O_F(u)$
about the determinant plane and is bounded by the unrestricted masses
there. Lemma~\ref{lem:tube} pays for it, decreasing $\epsilon_2$ if
necessary. The two restrictions remove mass of expectation
$O(e^{-a_7N})$ by the cylinder identities and domination. Markov's
inequality costs $O(e^{-a_7N/2})$ in probability at that same mass
threshold, independently of $F$. In particular if
$H_0\le C'e^{K N}$, the chart error after summation is at most
\[
 C'_{\rm patch}\exp\{[-a_3+K\epsilon_1+(A+D_1)\epsilon_2]n\}.
\]
We can require $K\epsilon_1<a_3/4$ and
$(A+D_1)\epsilon_2<a_3/4$, as well as the smallness conditions in
\eqref{eq:couple} and Lemma~\ref{lem:tube}. The failure probability
in \eqref{eq:couple} absorbs the factor $O(u^{-D_1})$.
This order works because $a_2$ in that estimate can be fixed below
$a_7$ independently of the onset $N$. Applying the argument to
unrestricted tail errors of order $e^{-a_7N}$ in place of prefix
variation would lose this independence.

Use these comparisons at both depths $n,n+1$ for every point in the
polynomial mesh for the difference $P_{n+1,F}-P_{n,F}$.
The difference is a polynomial of degree at most $n+1$ with values
in finite measures with the variation norm. Lemma~\ref{lem:tree}'s
mesh argument bounds the supremum by twice the mesh maximum.
Summation gives uniform convergence with the claimed rate. Weak
identification for all $Q$ follows from the cylinder limits, proving
\eqref{eq:poly}. We take only countably many small law boxes and
tails, including a box centered at $Q_*$. For any predetermined
additional countable list one may include boxes centered there too.
No exceptional event for an individual law is intersected over
the continuum. Each prefix extension gives absolutely continuous
readings. Indeed its mean law is dominated by a constant times the
central mean law, for which \eqref{eq:band} at depth zero and the
root formula give absolute continuity on charts on exhausting $N$.
The remaining plane is null by Lemma~\ref{lem:tube}. Thus all strict
readings have densities.

\subsection{Analyticity and likelihoods}
After rescaling the box to $[-1,1]^d$ in its $d$ free coordinates,
expand each difference in tensor Chebyshev polynomials. The cosine
coefficient integrals bound every coefficient in variation by $2^d$
times the real supremum. There are $O((n+2)^d)$ terms, each basis
element bounded on a product of Bernstein ellipses of parameter
$\rho>1$ by $\rho^{d(n+1)}$, since
$T_j((z+z^{-1})/2)=(z^j+z^{-j})/2$. Choose $\rho$ close to one.
Normal convergence of the resulting complex measure series gives
local real analyticity in total variation.

For a Borel set $A$ the positive common tails give
$P_{n,F}(U)(A)\le e^{Dn} P_{n,F}(V)(A)$,
$D=\max_i\log(U_i/V_i)$. If $D<\kappa$, then
\[
 \sigma_U(A)\le e^{Dn}\sigma_V(A)+C_\omega e^{-(\kappa-D)n}.
\]
For zero right-hand input mass send $n$ to infinity. For small
positive mass use $n$ within one of $\kappa^{-1}\log(1/\sigma_V(A))$.
Larger masses use the total bound. This gives
$\sigma_U(A)\le C_\omega'\sigma_V(A)^{1-D/\kappa}$.
A compact set of strict laws has compact convex hull inside the
strict domain by concavity. A finite box cover with a Lebesgue number
allows all connecting segments to be divided into boundedly many
steps with $D\le\kappa/2$ both ways. Compose the inequalities to get
a uniform power $\theta>0$, as close to one as desired for sufficiently
close laws. With $A=\{d\sigma_U/d\sigma_V>t\}$ this bounds
$\sigma_V(A)$ by $O_\omega(t^{-1/(1-\theta)})$. Integrating proves
the moment assertion. This also works after normalization by continuity
and strict positivity of the totals on compact sets.

For each $F$ there are even versions simultaneously positive or
simultaneously zero almost everywhere. Choose densities of individual
prefix terms and sum with their polynomial coefficients. Pointwise
mesh interpolation bounds the integral of the supremum of each
difference by twice the sum of its mesh $L^1$ norms. This decays
exponentially, so outside a single null set the series converges
uniformly in each box with exponential accuracy (sum with a smaller
exponential weight). Use a countable cover and dense comparisons
on overlaps. The same polynomial expansion gives pointwise analyticity.
Take nonnegative versions of the countably many prefix densities,
the same for every $Q$ within a box before multiplying by its
prefix weights. At a zero the termwise comparison with $D$ smaller
than the pointwise rate forces vanishing nearby. The zero set is open and closed in
the convex strict domain. Thus for each tuple the versions agree
on positivity outside one null set, even for laws selected using
the output.

\section{Detecting the region of maximal dimension}\label{sec:gap}

Use $Q=Q^0=Q_*$ in \eqref{eq:poly} and work in \eqref{eq:normal}.
Use a star on scalar rates to indicate evaluation at $Q_*$.
Let $f$ be the limiting density.

\begin{lemma}\label{lem:zero}
There is $b'>0$ independent of the observer such that at volume-almost
every zero $t$ of $f$, for each fixed finite $R_0>0$, eventually
\begin{equation}\label{eq:zero}
        P_{n,F}(Q_*)\big(B(t,R_0 C^{-n})\big)\le C^{-pn}e^{-b'n}.
\end{equation}
\end{lemma}
\begin{proof}
Take a bounded compactly supported probability density $\varphi$ bounded below
by a positive constant on the unit ball and write $\varphi_\rho$
for its dilate of integral one. We first prove
\[
      \|\varphi_{R_0C^{-n}}*f-f\|_1\le C_{\omega,F,R_0} e^{-b'' n}.
\]
Replace $f$ by the depth $k=\lfloor\epsilon_2 n\rfloor$ measure
using \eqref{eq:poly}. Restrict the entire deterministic input as
in \eqref{eq:band} from $N=\lfloor\epsilon_3 n\rfloor$, losing
exponentially small mass almost surely by the expectation estimate.
Use the regular partition with $u=e^{-\epsilon_4 n}$. The discarded
tube costs exponentially little by Lemma~\ref{lem:tube} applied at
depth $k$, for $\epsilon_4$ sufficiently small relative to $\epsilon_2$.
Use \eqref{eq:trans} on each piece with
$J=\lfloor\epsilon_1 n\rfloor$. A fixed factor $R_0$ in the translation
range changes only the leading constant or a fixed shift in $n$.
Choose $\epsilon_1$ small for the separated term, then $\epsilon_2$
and $\epsilon_3$ small to absorb $e^{A(k+1)}H_0^2$ in both errors,
then $\epsilon_4$ small for the powers of $u^{-1}$ including the
number of charts. Explicitly, with $H_0\le C'e^{K N}$ the sum of
the bounds for the $L^2$ norms in \eqref{eq:trans} is at most
\[
 C'_{\rm patch}\exp\left(\frac n2\left[
 A\epsilon_2+2K\epsilon_3+(A+2D_1)\epsilon_4
       -\min(a_6\epsilon_1,a_6-A\epsilon_1)\right]\right).
\]
Choose the minimum positive and the three positive terms together
less than half of it. Also impose
$\epsilon_4<\epsilon_2\min_i\log A_i/2$ and the displacement
condition of \eqref{eq:trans}. The realized tube at depth $k$ is
contained eventually in one of radius
$\exp(-\epsilon_4 k/(2\epsilon_2))$ up to a fixed enlargement.
All exponents can thus be chosen independently of compact observer
patch. Cauchy--Schwarz on the bounded output box converts to $L^1$.
Average translations to obtain the estimate.

Write $Z=\{f=0\}$ in the transformed coordinates. For
$\rho=R_0 C^{-n}$ the estimate and \eqref{eq:poly} give
\[
 \int_Z \varphi_\rho*P_{n,F}(Q_*)\dint t
 \le \|P_{n,F}(Q_*)-\sigma_{Q_*}\|_{\TV}
        +\|\varphi_\rho*f-f\|_1
 \le C_{\omega,F,R_0}e^{-b_2 n}
\]
with $b_2>0$ common to all patches. Markov in volume at threshold
$e^{-b_2 n/2}$ and summability give eventual exponential smallness
at almost every zero. Ordinary differentiation without this rate
would give only a little-oh estimate. The lower bound on the kernel
gives \eqref{eq:zero}, reducing the exponent to absorb constants.
Integer radii suffice.
\end{proof}

\subsection{Counting completions}
At depth $n$ specify a full label word, the rows from $n+1$ to
$\ell(n)$ and the additional slow digits to depths
$\lceil cn/\log A_i\rceil$. Call this a completed cell. Its diameter
is $O(C^{-n})$. Let $q$ be the fast prefix type, $q'$ the extra
row type and $\bar q$ the row type through $\ell(n)$. Almost surely,
for all types the log number of these cells with realized prefix is
at most
\begin{equation}\label{eq:countcells}
 n\big[mc+H(q)+\min(0,\lam(q))+(r-1)H(q')\big]+o(n).
\end{equation}
Indeed the number of prefix words is bounded by $a^ne^{nH(q)}$.
Their expected particle count is at most this times $e^{n\lam(q)}$.
Markov with slack $e^{\sqrt n}$ and polynomially many types gives
the second bound simultaneously. More explicitly the number of
occupied full words is bounded by the smaller of the deterministic
word count and the realized particle count. Complete the slow axes at cost
$O(C^{mn}/a^n)$ and use the multinomial entropy bound on extra rows.

For every $\eta>0$ every path has infinitely many scales with
\begin{equation}\label{eq:recur}
                         H(\bar q)\le b(q)+\eta .
\end{equation}
Otherwise iteration of $n\mapsto\ell(n)$ forces unbounded row entropy.
Concavity implies $H(q')\le b(q)+O_r(\eta)$ there. Moreover off any
fixed neighborhood of $(Q_*,(Q_*)_y)$ the exponent in
\eqref{eq:countcells} on these scales is at most $(p+\beta)c-\delta_0$
for some $\delta_0>0$ if $\eta$ is small enough. Indeed at the limiting
constraint $\eta=0$ with weights $1/r,1-1/r$, equality requires
the unique optimizer and equality in row concavity, whence $q'=q_y$.
Use compactness.

For a family of $\le \exp(n[(p+\beta)c-\delta_0])$ cells at each
depth, its limsup on volume-almost every fiber has Hausdorff dimension
$\le\beta-\delta_0/(2c)$, decreasing $\delta_0$ if necessary.
The volume of outputs meeting each closed cell is $O_F(C^{-pn})$.
Integrate the sum of diameter powers at the indicated exponent and
sum in $n$. This deterministic implication on the counting event
applies to each $F$. Similarly \eqref{eq:recur} with $\eta\downarrow0$
gives the upper bound $\beta$ almost everywhere.

\subsection{When copies matter}
If $\lambda_*=\lam(Q_*)>0$, consider an independent target of law
$\pi_{Q_*}$ and let $N_n$ count particles matching its first $n$
full labels. For $0<\delta<\lambda_*$,
\begin{equation}\label{eq:small}
           \PP(0<N_n<e^{(\lambda_*-\delta)n})\le \mathsf C{} e^{-c_\delta n}.
\end{equation}
This is a small positive population estimate averaged over a
random environment, related to \cite[Theorem 3.1]{BBo}.
We give a direct bounded-list argument including the case where
no label ever dies.
From state $i$, given the next target label, $N'$ is a sum of $i$
independent bounded counts with positive common mean
$m_e=MP_e/a$ where $e$ denotes the fast letter. On $N'>0$ put
$Y=\log(N'/i)$. Then $\E[Y\one_{\{N'>0\}}]\to\lambda_*$ and
$\E[Y^2e^{|Y|}\one_{\{N'>0\}}]$ stays bounded. Indeed Hoeffding
controls deviations beyond half the mean exponentially in $i$,
and $N'/i\ge1/i$ on the positive event. Taylor expansion gives
\[
 \E[(i/N')^q\one_{\{N'>0\}}]\le e^{-q(\lambda_*-\delta/2)}
\]
for all sufficiently large $i\ge i_0$ and small $q>0$.
If some label can give zero, each of the finitely many smaller
positive states has positive extinction probability in one step.
Decrease $q$ for these states. Otherwise counts are nondecreasing,
and every small state has a positive chance of strict increase.
The time to $i_0$ thus has an exponential moment, by comparison with
a finite sum of geometric times. Iterate the estimate after this
time, taking $q$ small enough for its exponential moment and bounding
the probability of still waiting by its exponential tail. In both
cases Markov applied to the negative moment proves \eqref{eq:small}.

In the deterministic count case the test can be omitted altogether,
since every prefix has exactly $\exp(\sum_{i\le n} w_{\omega_i})$
copies. In general \eqref{eq:small} need not hold conditional on
each prescribed target word.
By averaging over targets and applying Markov again, almost surely
the total $\pi_{Q_*}$-probability of words with such small positive
multiplicity is eventually $\le e^{-c_\delta n/2}$. A full word near
$Q_*$ has probability at least
$\exp[-n(\log a+H(Q_*)+\epsilon)]$ with $\epsilon$ arbitrarily small
on a suitably small neighborhood. Complete these words as above with
$q'$ near $(Q_*)_y$. Since $\beta c=J(Q_*)$ in this case, the
exceptional completions have a fixed exponential count gap from
$(p+\beta)c$ by shrinking the neighborhood after fixing $\delta$.

\subsection{Charging each cell and identifying the region}
For a remaining near-optimal cell with prefix multiplicity $N$ the
unprojected generation $n$ extension assigns its symbolic event at least
\[
 N\exp\!\left[-n\{mc+H(Q_*)+\lambda_*+(r-1)b(Q_*)+\epsilon\}-O(1)\right].
\]
Indeed the vertex weight contributes the exponent
$\log a+H(Q_*)+\lambda_*$ up to the type error, the slow completion
has probability comparable to $a^n C^{-mn}$ and the extra rows have
the stated product cost. Use $N\ge1$ for $\lambda_*\le0$ and
$N\ge e^{(\lambda_*-\delta)n}$ otherwise. Choose $\delta$ when needed,
then the neighborhood and $\eta$ in \eqref{eq:recur}, to give a mass
at least $\exp[-n((p+\beta)c+b'/2)]$ eventually. These specifications
are disjoint on the extension space even at grid boundaries.
For a cell meeting $K_t$ all its contributions land inside the ball
in \eqref{eq:zero} for a sufficiently large $R_0(F)$. Thus at almost
every zero of $f$ at most $\exp[n(\beta c-b'/2)]$ such cells meet the
fiber at large $n$. Their limsup has a fixed dimension gap. Combining
the discarded families and the recurrent scales proves the asserted
drop with a common $\Delta>0$. For instance, reducing $b'$ if
needed, take $\Delta$ less than $\beta/2$, $b'/(2c)$ and half
each discarded count gap divided by $c$. The last count is
pointwise at zeros. It already counts only cells meeting the
fiber and incurs no further slicing factor.

On $\{f>0\}$ apply \eqref{eq:band} to $Q_*$ with power marks for
each rational $0<\alpha<\beta$. For a fixed tolerance the restrictions
increase with $N$ and exhaust the true path law almost surely by
domination and equality of expected masses in the limit.
Lemma~\ref{lem:tube} removes the exceptional plane for every observer.
Consequently at almost every positive reading some restricted
localized density is positive, for each $\alpha$. By
\eqref{eq:disint} the corresponding transverse conditional has finite
$\alpha$-energy since \eqref{eq:kernel} dominates a constant times
$\rho^{-\alpha}$ near zero. A positive-mass subset with bounded
potential has ball masses $O(\rho^\alpha)$, proving the Hausdorff
lower bound by covering. Let $\alpha$ increase to $\beta$. This
identifies $E_F$ modulo volume zero. Its measurability follows by
testing finite rational open covers of the compact fibers, with strict
bounds on mesh and cost, then taking countable limits. Containment
in a fixed open cover is open in the output since $K$ is compact.
This finishes the strict part of Theorem~\ref{th:laws}.

\subsection{A finite count criterion for the remaining image question}
Consider $A=2,B=3,C=9$, two rows $0,1$ and three columns $0,1,2$
on both rows. At each parent choose ten of the twelve full labels
uniformly without replacement. The uniform fast law maximizes both
branches since $w$ is constant, giving $J_*=\log(4/3)$ and
$L_*=\log(10/9)$. Let $K_n$ be the union of closed completed cells
at depth $n$, allowing all represented row continuations and all
slow continuations. These sets decrease to $K$ by finite branching
and shrinking diameters. In transformed coordinates let $N_n(t)$
count those cells with image at distance at most $9^{-n}$ from $t$.
Writing $\mathcal E$ for the transformed $E_F$, for every sufficiently
small fixed $\delta>0$,
\[
 |\mathcal F(K)\setminus\mathcal E|
   =\lim_n\left|\{t\in\mathcal F(K_n):
                    N_n(t)\le (10/9)^n e^{-\delta n}\}\right|.
\]
In fact each symbolic completion has mass
$10^{-n}2^{-\lceil n\log_2 9\rceil}\asymp90^{-n}$, since there are
$n$ extra uniform binary rows and no repeated full labels.
The count times this mass lies between the approximating ball
masses at radii $9^{-n}$ and $R_F9^{-n}$ for fixed large $R_F$.
At zeros apply \eqref{eq:zero}. At almost every positive density
point use differentiation at the smaller radius, replacing the
true measure there by the approximant. The normalized error has
summable volume integral by Fubini and \eqref{eq:poly}. Thus the
indicators converge almost everywhere to the missing part, up to
null sets, and bounded convergence proves the formula. It does
not decide whether that limit is zero.

\section{A common inverse for singular inputs}\label{sec:inverse}

\subsection{Two summable covers}
Let $a'$ denote a pattern of $n$ fast pairs followed by rows through
$\ell(n)$. Set
\[
 D(a')=\sup_Q\pi_Q[a'],\quad \rho_n=C^{-n},\quad t_n=n^{2/5},\quad
 W(a')=\sum_{i\le n} w_{\omega_i}.
\]
The supremum can range over the simplex. Its sum over patterns is
at most $(n+1)^{O(1)}$ since each joint type and extra row type class
has constant probabilities and maximal total at most one. Use the tests
\begin{equation}\label{eq:cheap}
 \calA_n:\ \rho_n\le e^{-t_n}D(a'),\qquad
 \calB_n:\ \rho_n e^{W(a')}\le e^{-t_n}D(a').
\end{equation}
The transverse $\calA_n$ cells have total diameter
$O(e^{-t_n/2})$ eventually. Their deterministic limsup $A_0$ is
$\HH^1$-null. The product with the slow cube is $\HH^p$-null by
filling at the same mesh. For $\calB_n$ retain each particle with
the indicated fast prefix and fill its slow rectangle at cost
$O(C^{mn}/a^n)$ balls of diameter $O(\rho_n)$ with the indicated
transverse cell. The expected sum of $p$th powers of diameters per
pattern is at most $C'\rho_n e^{W(a')}$. By Markov and summation the
total cost is almost surely at most $e^{-t_n/2}$ eventually.
The limsup is $\HH^p$-null. Each cover also works restricted to
particles in any given tree cylinder. Fixed enlargements only change
constants.

For all $Q\in\calD$ with $J(Q)\le0$ almost every ray under $\Gamma_Q$
passes $\calA_n$ infinitely often. For $L(Q)\le0$ the analogous
statement holds for $\calB_n$. To see this, replace $D$ by the
smaller $\pi_Q[a']$. The log of the left side divided by that
probability is
\begin{equation}\label{eq:sum}
 -cn+\sum_{i\le n}(-\log Q_{\omega_i}+\chi w_{\omega_i})
               -\sum_{n<i\le\ell(n)}\log Q_y(y_i),\qquad \chi=0,1 .
\end{equation}
Its mean is $nJ(Q)+O(1)$ or $nL(Q)+O(1)$. Negative drift follows
from the simultaneous law of large numbers. At equality the limiting
variance divided by $n$ is positive. If zero, the row law is uniform
on represented rows and either the pair law is uniform ($\chi=0$)
or $Q=P$ ($\chi=1$). This would maximize the corresponding branch
at zero since $H+\lam=\log(M/a)-\KL(\cdot\Vert P)$, contrary to
$\beta>0$.

For a simultaneous proof at equality use $n_{j+1}=n_j^3$, $n_1\ge2$.
In the centered version of \eqref{eq:sum} at $n_j$ omit positions up to $\ell(n_{j-1})$.
They cost deterministically $o(\sqrt{n_j})$ on compact law boxes.
On compact parts of the zero locus with variance bounded below, the
remaining sum is below $-c'\sqrt{n_j}$ with probability at least
$c_0>0$ eventually, uniformly under $\pi_Q$. This follows from
the bounded triangular-array central limit theorem, since along
any sequence the summands divided by their total standard deviation
are uniformly $O(n_j^{-1/2})$. Fix an integer $h$. The failure of all
these excursions over $h$ consecutive disjoint intervals starting at
$j$ has probability at most $(1-c_0)^h$. The tests use neither the
omitted initial digits nor any observations. All possible such failure
events are unions of count classes on the $2h$ portions of the sums.
There are at most $\exp(n_j^{H(h)})$ tests of length at most
$n_j^{H(h)}$ for some finite $H(h)$, by the cubic recursion.
Apply \eqref{eq:tests} with $k=\lfloor n_j^{1/4}\rfloor$ before the
first tested position, since $n_j^{1/4}<n_{j-1}$ for $j>1$.
The conditional mean in \eqref{eq:tests} is consequently just
the mean failure probability times $Z_k(Q)$. Realized failure mass is bounded by
$C_\omega(1-c_0)^h+o(1)$ uniformly. Eventual absence of excursions
lies in the liminf of these failures. Send $h$ to infinity then
exhaust the compact sets. Each late excursion passes \eqref{eq:cheap}.
Thus one spatial $\HH^p$-null set carries the entire non-strict family,
giving singularity under every Lipschitz observation into $\R^p$.
For each observer its image is contained in a Borel volume-null
set. We may remove this set when choosing the full set of strict
readings in Theorem~\ref{th:hist}. This does not assert that the
singular readings give zero mass to $E_F$ itself.

\subsection{Removing collisions}
First we show simultaneously for every $F,Q$ that for $\mu_Q$-almost
every $(x',v')$ a collision with a point having $v\in A_0$ requires
$R(v-v')=0$. Impose a rational lower bound $\delta>0$ on the norm
of this vector and use compact parameter patches. Replace $v$ by
an $\calA_n$ cell center. At $s=x'+Rv'$ we need
\[
 |g(s,v)-g(s,v')|\le C'\rho_n,\qquad |R(v-v')|\ge\delta/2 .
\]
For fixed $v'$ the first difference is affine in $x'$ with gradient
$-2R(v-v')$. Uniform slow digits thus charge $O_\delta(\rho_n)$
to its strip. Summing cells costs $O(e^{-t_n/2})$ under every
mean law in a box. Take a parameter net of mesh $\rho_n$, test
label corners at depth $O(n)$ with error $\le\rho_n$ and enlarge
the tolerances by fixed factors, decreasing the separation to
$\delta/4$. These $\exp(O(n))$ containing tests satisfy the same
bounds. Apply \eqref{eq:tests} with $k=\lfloor n^{1/5}\rfloor$.
Both $C_\omega e^{\mathsf C{} k-t_n/2}$ and the error are summable. This
excludes the indicated collisions by the limsup test.

Second, for $J(Q)>0$ a point sampled in one tree cylinder almost
surely in its spatial law avoids readings of the $\calB_n$ limsup
of any incomparable cylinder. It also avoids readings from
$[0,1]^m\times A_0$. To establish the first claim fix two incomparable
vertices, condition on the finite ancestral lists needed to reach both
and on the entire other subtree. The tested subtree is still fresh.
The deterministic first cover requires no conditioning. In either case
the target output balls from the cover, enlarged at scale $\rho_n$,
have total volume $O_F(e^{-t_n/2})$. On a fixed smaller regular chart
of the tested point the deterministic mean law charges a set of output
volume $v_0$ at most
\[
                 C'e^{-c_1N}+C'e^{C'N}v_0^{1/2}.
\]
Indeed use a cutoff equal to one there and \eqref{eq:band} about a
law with $J>0$. The depth-zero scalar formula only needs the global
inverse-distance bound. Its $L^2$ norm costs $e^{O(N+1)}$, and the
deleted mass is exponentially small. Fixing the ancestral label word
costs a bounded conditioning factor on the box. Choose $N$ a sufficiently
small positive multiple of $t_n$. This gives $O(e^{-c_2 t_n})$.
For each net parameter use the entire target union as one test,
enlarging it and the tested chart inside a larger regular box to
allow corner and parameter errors $O(\rho_n)$. Apply the independent
version of \eqref{eq:tests} in the tested subtree with the same $k$
as before and sum. This argument is conditional for almost every
realization of the independent covers. Countably many vertex pairs,
law boxes and charts suffice. Lemma~\ref{lem:tube} removes exceptional
planes for all the laws.

Here is a Borel construction. In both classes require unambiguous
digits and limiting type in $\calD$ with $d\le0$. For $J\le0$ take
spatial points of $K$ with $v\in A_0$ and remove the first forbidden
limsups. For $J>0$ take rays passing the second test infinitely often
and remove the second forbidden limsups for all their prefixes.
These exclusions may be made with the finite enlarged closed
inequalities at the actual parameter, since they are contained in
the tested enlargements. The retained ray set in the second class
is Borel and injects even under the reading map. Indeed distinct
rays eventually have incomparable prefixes, and the target ray
belongs to the corresponding restricted limsup. Its spatial image
is Borel by the Borel injection theorem \cite[Corollary 15.2]{Kec}.
A second-class point hitting the first class would hit the
deterministic target cover infinitely often, so no collision
between classes remains. In this argument the ray exclusions use
only the countably many ancestral cylinders of that ray and
incomparable target cylinders. The tested point is required to
belong to some regular chart, an extra Borel condition of full mass
by Lemma~\ref{lem:tube}.

Between first-class points, equal readings now force $R(v-v')=0$,
$x=x'$ and $|v-o_{0,v}|=|v'-o_{0,v}|$. Rank two gives equality.
For $m=1$ the row is proportional to the difference of the fast
centers, giving exactly the stated reflection alternative. Partition
by the two open sides and the fixed plane. On each piece the reading
is a Borel injection, so the images and inverse branches are Borel.
Selecting a branch gives recovery modulo reflection. For distinct
types the disjoint frequency carriers give, at each common reading
of their carriers, precisely one point of each type, related by $T$.
On these common readings the two Borel isomorphisms identify their
common submeasures with those of $\mu_U,T\push\mu_V$. Outside them
there is no common part since $F\circ T=F$. This proves
\eqref{eq:meet}. A reflection line disjoint and sufficiently far
from the square makes the reflected supports disjoint, and can be
chosen with both direction components nonzero and distinct slow
centers. This proves the assertions for prescribed tuples.

\begin{example}[An actual reflection]
Use $A=2,B=3,C=9$ with one child of every full label deterministically.
Take ternary probabilities $u=(.98,.01,.01)$ and $v=(.96,.02,.02)$.
Use $u\times(v\otimes v)$, grouping two ternary digits into one
nonary digit, and its counterpart interchanging $u,v$. Here $w=0$,
$\beta=1$, and both laws have $d=(H(u)+H(v))/\log3-1<0$ and positive
$s_0$. The centers $(0,0,0),(1,1,1)$ are admissible and cannot
distinguish the swap of fast coordinates. The singular readings coincide.

There is also genuine partial overlap. Keep the two laws and take
centers $(0,0,1/3),(1,1,4/3)$. The reflection now sends
$(y,z)$ to $(z-1/3,y+1/3)$. The reflected second spatial law is
the first one translated by $(-1/3,1/3)$ in the fast coordinates.
On the overlap $[0,2/3]\times[1/3,1]$ the two measures are
equivalent. Translation only changes the first ternary digit in
each coordinate on the corresponding source cells, all first
digits have positive probability, and the subsequent independent
digits have identical distributions. Grid boundaries have zero
mass. Each measure also gives positive mass outside the other's
square. By \eqref{eq:meet} the readings have a nonzero common
part and neither is absolutely continuous with respect to the
other. In fact the mass of the meet of the readings is
\[
 \sum_{i=0}^{1}\sum_{j=1}^{2}
      \min(u_i v_j,u_{i+1}v_{j-1})=\frac{51}{5000},
\]
by taking the smaller weight in each common first-digit cell,
indexing the ternary digits from zero.
\end{example}

For completeness \eqref{eq:meet} gives a test using only spatial
masses. In a containing cube with nested dyadic partitions, sum
$(\mu_U(I)-k\mu_V(TI))_+$ over cells $I$ with disjoint boundary
conventions. For each integer $k\ge1$ the increasing limit over
depth is the positive-part mass of $\mu_U-kT\push\mu_V$, by
approximation from the generating algebra in the sum measure.
Subtract the limit for $k=1$ from the first total to obtain the
meet mass. As $k\to\infty$ the positive-part mass decreases to the
mass singular to $T\push\mu_V$ by Lebesgue decomposition. Test in
both directions for equivalence.

\subsection{Generic tuples even in the reflection case}
For almost every tuple in parameter volume one can remove even the
reflection ambiguity on one common full carrier. We give the reduction
to the slab argument of \cite[Lemma 2.1 and Theorem 3.1]{BGS} to
clarify the distinction between generic and prescribed centers.
On a law box $U$ one has almost surely
\[
                 \sum_{|v|=j}\sup_{Q\in U}\Gamma_Q([v])
                                      \le (1+j)^{O(1)}
\]
eventually. Indeed each cylinder mass is $b_Q(v)$ times the total
of an independent descendant tree. The latter has integrable
supremum by Lemma~\ref{lem:tree}. Group prefixes by fast type.
Within each type a single deterministic $Q$ maximizes all the
prefix weights, whose expected sum in that class is at most one.
This gives polynomial expectation, and Markov with extra factor
$(1+j)^2$ proves the bound.

Fix a good tree and a bounded box of center tuples. The two covers
in \eqref{eq:cheap}, filling the slow cube in the first, have
total $p$-cost $O(e^{-t_n/2})$ using balls of one common radius
$C'\rho_n$ at each $n$. Choose
$j=\lceil K'n\rceil$ large enough for all depth $j$ cylinders
to have diameter $\le\rho_n$. For separation at least $2\delta>0$,
a collision with a covered point forces the cylinder corner and
cover center to be at least $\delta$ apart and their squared
readings to agree to $O(\rho_n)$. For each center this is an affine
slab of width $O_\delta(\rho_n)$ in its own parameter. Multiply
the $p$ volume bounds, sum over cover balls and then charge all
cylinders with the supremum masses above. The resulting integral
in tuple space is summable in $n$. Thus for almost every tuple the
limsup of these enlarged tests has zero mass simultaneously on
the box. Use spatial tests directly with the cover centers and a
smaller fixed separation, enlarging once more in the corner bound.
These are Borel. Remove their limsups for countably many rational
separations, law boxes and tuple boxes. Every distinct collision
on the common carrier would have passed infinitely many such tests.
Borel inversion on what remains finishes Theorem~\ref{th:laws}.

\section{Upper bounds for arbitrary families of records}\label{sec:upper}

We work with either tile length in Section~\ref{sec:intro}. Split
$I_k$ from the left into $m_k=\lfloor(2k-1)/l_k\rfloor$ disjoint
tiles and a remainder. An exact tile plan prescribes the empirical
distribution of these $m_k$ words in each block, ignoring remainders.
The letter case is the exact schedule. For full histories a ray
induces such a plan and has its history. Indeed crossings for a fixed
word of length $h$ cost at most $O(h/l_k)$ per site in complete
tiles, remainders through $n$ cost $O(\sqrt n\log(n+2))$, and the
unfinished block costs $O(\sqrt n+1)$. The total error is $o(n)$.

By \eqref{eq:tiles} the number of plan lists through the block meeting $\ell(j)$ is
$\exp(O(j^{0.6}))$. For each block the number of types is at most
$(2k+1)^{|S|^{l_k}}$, where $|S|^{l_k}=O((k+1)^{1/10})$.
This also bounds the total logarithmic multinomial error, since
the log size of a type class of $m$ objects from $N$ letters is
$mH(q)+O(N\log(m+1))$ by factorial bounds. Row tiles obey the
same estimate. At a block end $n\le j$ the expected number of particles
with specified prefix plan is at most
\[
               \exp(n\log a+H_n+W_n+O(j^{0.6})).
\]
For complete tiles the sum of $w$ is exact, and the omitted remainder
information is bounded by a constant times remainder length. Markov
with slack $e^{j^{0.8}}$ and summability give the corresponding
almost sure bound for every list and cut at all late $j$, including
cut zero.

For each particle at the cut, fill slow axes to mesh $C^{-j}$ at
cost $O(C^{mj}/a^n)$ since $A_i^{-n}\ge C^{-j}$. Count remaining
pair words through $j$ and row words thereafter to $\ell(j)$, at
log cost at most $H_j-H_n+B_{\ell(j)}-B_j+O(j^{0.6})$. Cutting two
blocks costs $O(\sqrt j+1)$ even if they coincide. Moving the
minimizer of $W$ to a preceding block end costs the same order.
This gives at most $\exp(pcj+S_j+O(j^{0.8}))$ closed balls of
diameter $O(C^{-j})$ for the list. Integrate their incidence with
fibers in output volume and apply Markov with another $e^{j^{0.8}}$
slack. For each Lipschitz $F$ separately, on this same tree event
at almost every output the counts meeting the fiber are bounded by
\begin{equation}\label{eq:slice}
                        \exp(S_j+O_F(j^{0.8}))
\end{equation}
for every list at all sufficiently large $j$. In particular every
actual plan there has $d\ge0$.

For rational $h>0$ use all lists with $S_j<hcj$. Summing the
diameter powers at any exponent larger than $h$ bounds the dimension
of their limsup by $h$. This bounds arbitrary unions by the supremum
of $d$. For packing, group plans with $D_*<h$ by a common integer
$L$ and onset after which for each $j$ some $i\in[j,Lj]$ has
$S_i<hcj$. Cover by \emph{all} such lists at these $i$, enlarging
the mesh to $O(C^{-j})$. By \eqref{eq:slice} the log cost is
$\le hcj+o_L(j)$. Countable stability gives the upper bound by
$\sup D_*$ for any union of induced plans. For exact plans with
\eqref{eq:margin} group also by rational $b,\gamma$ and onset,
decreasing the constants if necessary. The tail infimum is attained
by $i\le C_b j^{1/\gamma}$ since $S_j\le cj+O(1)$. Use this window
with a common onset for $h>D$. Its logarithmic errors remain $o(j)$
when $\gamma>0.96$. Thus $\sup D$ suffices there. If $d>0$ the
window can be taken proportional to $j$, proving $D=D_*$.
Finite block changes affect $S_j$ by $O(1)$ and preserve all these
rates and the margin. Hence the bounds cover eventual matching.
The countable groupings, with rational dimension tests, justify
arbitrary unions without a measurability assumption on their choice.

\section{Putting the records on one fiber}\label{sec:lower}

\subsection{Blocks and admissible energies}
Use $U=Q_*$ and $u_0=cd(U)>0$. A reference block is an independent
$U$-product on $I_k$, conditioned for $k\ge k_0$ on each letter
frequency being within $k^{-1/4}$ of its expectation. Use unconditioned
blocks earlier. Choose $k_0$ large. The total log normalization is
bounded by summability of the Hoeffding failures, and the unnormalized
restrictions increase to full mass as $k_0$ increases. In reference
blocks use the per-site rates of $U$. Other blocks use a uniform
permutation of an exact tile multiset, with a fixed supported remainder.
Blocks are independent. The row tile word is uniform on its induced
type class by permutation invariance. For all these laws, uniformly
for fixed $k_0$,
\begin{equation}\label{eq:plan}
\begin{aligned}
 \log\nu[\text{$n$ pairs, rows to }l]&\le-H_n-B_l+B_n+O(1+l^{0.9}),
                                      &&l\ge n,\\
 \left|\sum_{i\le n}w_{\omega_i}-W_n\right|&\le O(1+n^{0.9})
                                      &&\text{on supported words}.
\end{aligned}
\end{equation}
Complete exact blocks use the preceding type estimates. In reference
blocks, log pair and row probabilities and the sum of $w$ have
errors $O(k^{3/4})$ per block by the count test and positivity on the
support. Their sum is $O_{k_0}(1+l^{7/8})$. Drop the two cut blocks
at bounded cost per site. This proves \eqref{eq:plan}.

Allow scalar densities or marks at positive perfect squares $k$ only,
with $u_k=e^{h_k}$ if active, $h_k$ an integer in $[0,2ck+1]$.
Put $m(j)=\max(\{0\}\cup\{h_k:k\le j\text{ active}\})$.
Fix rational $0.96<\gamma<1$, $b>0$ and an onset $j_0$, and require
\begin{equation}\label{eq:reserve}
               S_j\ge m(j)+b j^\gamma\qquad(j\ge j_0).
\end{equation}
This implies \eqref{eq:input} uniformly. In fact the cut $n$ gives
$H_n+W_n\ge n\log B+b n^\gamma-O(1)$ by bounding the extra row
entropy with the row alphabet. With \eqref{eq:plan} this gives
the exponential first line. On the annulus
$C^{-j-1}<\rho\le C^{-j}$ the kernel costs at most
$(j+2)e^{m(j)}$ and a ball meets boundedly many patterns of mass
$\le\exp(-cj-G(j)+O(1+j^{0.9}))$. Cut zero gives the global
tail by summation. For the multiplied prefix integral of length $n$,
annuli $j\ge n$ give saving $G(j)+W_n-m(j)$ before logarithmic
and $O(1+j^{0.9})$ errors. For $j<n$ retain the prefix and specify
rows to $\max(n,\ell(j))$. The saving before errors and marks is
\[
 H_n+W_n+B_{\max(n,\ell(j))}-B_n-cj
                  \ge G(n)+W_n-O(1)
\]
by the same missing-row estimate as in \eqref{eq:band}. Pay at
most $m(n)$ in marks. Summing these $n$ annuli and using the first
line for distances above one proves the remaining bound.

\subsection{Pointwise control for countable representatives}
For each fixed class \eqref{eq:reserve}, keep the finite prefixes of
block and mark choices having at least one infinite continuation in
the class. Choose one actual infinite continuation per such node.
The node of depth $k$ records blocks through $s=k^2$ and marks through
$s$. The log number of nodes and edges there is $O(s^{0.6})$, since
the extra mark choices cost $O(\sqrt s\log(s+2))$. On an edge the
representatives agree through $s$ in law and weights. By
\eqref{eq:couple} the sum over all edges of the chart suprema of
the $L^2$ distances is almost surely finite, since $\gamma^3>0.6$.
Indeed the expected sum on a fixed chart is bounded, up to
constants and finitely many initial edges, by
\[
 \sum_{k\ge1}\exp\{\mathsf C(k^2)^{0.6}
                         -a'(k^2)^{\gamma^3}\}<\infty
\]
by the mean-square bound and Cauchy--Schwarz. Here the supremum
in each summand is over chart parameters for a \emph{fixed} edge.
We never take a supremum over infinite continuations in the transfer
estimate. Take the same
event for all rational parameter bounds, integer onsets, $k_0$,
tile conventions and countably many charts.

For each $F$ the output box is bounded. By Cauchy--Schwarz the sum
of the pointwise Hilbert distances over the edges is finite at
almost every output. More precisely, for a fixed observer choose
measurable versions for the countably many vertices. If $T_k(t)$
sums the norms of the differences on all edges below level $k$,
then $\int T_0(t)\dint t<\infty$ and $T_k(t)\downarrow0$ almost
everywhere. Two branch limits agreeing through that level differ
by at most $2T_k(t)$. Thus the vector values along every branch
converge there, with a uniform bound and with a common bound tending
to zero for the variation beyond any late level. For each countably
specified actual law in the class this limit agrees almost everywhere
with its own density vector. Indeed its representatives converge to
it in $L^2$ by \eqref{eq:couple} and summability. Include in the
scalar comparisons all underlying laws of marked representatives
belonging to the scalar class, as well as the pure reference whenever
admitted. This is still countable. We use \eqref{eq:disint} for these
countably many actual measures. No disintegration for a law chosen
after seeing the output is assumed.

\subsection{Changing from the reference}
Here we prove a uniform interpolation inequality. For a target plan
use, before rounding, the mixture of its tile law with $U^{\otimes l_k}$
with reference coefficient $\lambda(k^2)$, where $\lambda$ is
nonincreasing, positive, at most one and
\[
       \lambda(i)/\lambda(j)\le(j/i)^\delta\quad(i\le j),\qquad
                             0<\delta\le1/2 .
\]
We may use actual reference blocks on an initial interval where the
coefficient is one. Round other mixtures to counts within one of
their ideal counts, preserving the total by distributing the remainder.
For the resulting surplus $S'_j$,
\begin{equation}\label{eq:mix}
 S'_j\ge (1-\lambda(j))S_j+u_0 j\lambda(j)
                       -K\delta j\lambda(j)-O(1+j^{0.6}).
\end{equation}
Indeed for each cut $n\le j$ use concavity separately for the entropy
on $[1,j]$ and the row entropy on $(j,\ell(j)]$, and linearity for
$W_n$. Compare the coefficients of these bounded per-site quantities
to the single coefficient $\lambda(j)$. The summed errors are bounded
by a constant times
\[
 \delta\lambda(j)\sum_{i\le\ell(j)}
      |\log(i/j)|\max(1,(j/i)^{1/2})=O_r(\delta j\lambda(j))
\]
by integral comparison. Using block ends changes the sum by $O(\sqrt
j+1)$ by monotonicity and maximum block length. Rounding changes
each normalized entropy sum over a block by
$O((1+|S|^{l_k})\log(k+2))$, including remainders. Indeed moving
mass $x$ on $N$ symbols changes entropy by at most
$x\log(N/x)+O(x)$ by separating common and residual mass. For the
linear sum use bounded $w$ per site. Summation and the constant-law
surplus $u_0 j+O(1)$ prove \eqref{eq:mix} by taking the minimum over
$n$. In particular $K$ is independent of the target and $\delta$.
Fix $\delta$ small enough that $K\delta<u_0/4$ and set
$\gamma_0=\max(0.96,1-\delta)$.

Take an exact tile plan satisfying \eqref{eq:margin}, decreasing
$\gamma$ to a rational in $(\gamma_0,1)$ if necessary. For a switch
after a late square $s$, take $\lambda(i)=\min(1,(s/i)^\delta)$
and actual reference blocks through $s$. On later blocks replace
the coefficient by zero whenever
$k^2\lambda(k^2)\le\kappa(k^2)^\gamma$. This eventually holds
forever since $1-\delta<\gamma$. At zero use the exact target.
In the proof of \eqref{eq:mix} apply concavity anew with the
altered coefficients. Only the linear lower bound has to be
compared with its previous value. At slot $i\in I_k$ the deleted
coefficient is at most $\kappa(k^2)^{\gamma-1}\le\kappa i^{\gamma-1}$.
The resulting loss is at most $K'\kappa j^\gamma$ by summing
through $\ell(j)$. This avoids a Lipschitz assumption on entropy
at zero entries.
Take $\kappa$ small compared with $b,u_0$. Thus all such switches
and the reference obey a common scalar \eqref{eq:reserve}, uniformly
in $s$ for fixed target margin and onset. For fixed $s$ only finitely
many blocks differ from the target. With marks satisfying
\eqref{eq:reserve} for the target one therefore has the marked
condition with reduced slack and later onset. These bounds can all
be covered by countably many classes.

Fix an output where the localized scalar reference has positive
density and the preceding pointwise comparisons and identifications
hold. All sufficiently late switches sharing this reference prefix
have limiting scalar value at least half the reference value, by
the summable scalar edge differences. Fix one such switch and its
marked class. Along its prescribed branch take the chosen marked
representatives. Their norms are uniformly bounded. Their scalar
components have the same positive lower bound eventually. To see the
compatibility of classes explicitly, restrict the marked class also
to the common scalar condition and the prescribed reference prefix,
and use representatives from this intersection. There are countably
many such intersections. Their underlying laws were included in
the scalar comparisons. Equivalently one can first enumerate
the scalar and marked classes and all these intersections, select
the representatives, and only then impose the countably many
density identities. For a representative whose scalar law matches
the reference through $s=k^2$, the scalar error is at most
$2T_k(t)$ in the common scalar class, independently of the eventual
marked onset. This is why the switch may be fixed before seeking
the marked bound.

Normalize the representatives' localized path conditionals at this
reading and take a weak subsequential limit on the compact ray space.
All are on the same closed fiber. Every specified exact block after
the transition is a clopen path condition satisfied eventually
along this sequence, since the mean identity and disintegration
enforce it for each representative. It passes to the limit. Each
finite sum of kernel terms with the prescribed weights is continuous
and the weights eventually agree. By \eqref{eq:disint} and monotone
convergence the limit has finite full kernel energy. The intersection of the closed fiber with the countably many
prescribed late block conditions is compact and has full limit
mass. Its continuous image therefore contains the spatial support
and lies in the desired section. Finite energy precludes atoms
whenever the kernel is infinite on the diagonal. Exhaust the reference
restrictions in $k_0$, undoing the bounded normalizations. Domination
and expected masses give exhaustion of $\Gamma_U$ as before.
Lemma~\ref{lem:tube} and the chart cover show that at volume-almost
every reading in $E_F$ some such localized reference is positive.
All arguments at such a reading now apply to every target.

\subsection{Choosing the weights}
If $S_i\ge b i^\gamma$ eventually, take a rational
$\gamma_0<\gamma'<\gamma$. At sufficiently late squares $k$ activate
\[
              h_k=\left\lfloor\inf_{i\ge k}(S_i-i^{\gamma'})\right\rfloor .
\]
These integers eventually lie between a positive multiple of
$k^\gamma$ and $2ck+1$. They satisfy \eqref{eq:reserve} with exponent
$\gamma'$ by testing the infimum at $j$ for each $k\le j$.
The subtracted cost is a uniformly vanishing fraction of $S_i$ for
$i\ge k$, so
$h_k=\inf_{i\ge k} S_i+o(k)$ using $S_k\le ck+O(1)$.
The normalized tail infimum has liminf $d$ by the definition of
$d\ge0$ and comparison at $i=k$, and limsup $D$. Restricting to
squares does not change these limits since the tail infimum has
bounded increments and consecutive squares differ by $o(k)$.

Restrict the resulting spatial probability to a positive-mass
subset where the potential of \eqref{eq:kernel} is bounded. Balls
of radius a fixed small multiple of $C^{-k}$ have restricted mass
$O(e^{-h_k})$, by positivity of the autocorrelation near zero
and recentering at a point of the subset. Hence the measure is
diffuse. Interpolation between squares gives the Hausdorff lower
bound by covering. For packing every subset of positive outer
measure requires at least a constant times $e^{h_k}$ balls at these
scales. In any countable cover some member has positive outer
measure, proving the lower bound $D$. Moreover for every $\xi<\gamma$,
$\xi>0$, the mass bound at arbitrary small radii is little-oh of
$\exp(-(\log(1/\rho))^\xi)$. Summing over a cover gives infinite
measure in that gauge. This proves the exact assertions of
Theorem~\ref{th:hist}, also for tile plans. A compact support of a
diffuse probability has continuum cardinality, for instance by
recursively choosing two separated positive-mass compact subsets
of shrinking diameter.

\section{Critical histories and two separations}\label{sec:split}

\subsection{Lifting late minima without changing the history}
Take any retained choice in Theorem~\ref{th:hist}, possibly with
nonintegral block counts. Put $e_j=\max(0,-S_j/j)$, so $e_j\to0$.
Fix $\gamma_0<\gamma<1$. Take bounded nonnegative requirements
$a_j\to0$ dominating $4e_j/u_0$ and $j^{\gamma-1}$. Define
\begin{equation}\label{eq:env}
       \lambda(j)=\min\left(1,\sup_{i\ge1}
                    a_i\min(1,(i/j)^\delta)\right).
\end{equation}
Each function in the supremum is nonincreasing with $j^\delta$
times it nondecreasing. The supremum and cap preserve these
properties. Splitting at a fixed large index proves $\lambda(j)\to0$,
and $\lambda(j)\ge a_j$ eventually. In particular $j\lambda(j)$
is nondecreasing. Mix and round as in \eqref{eq:mix} without
truncation. Then eventually
\[
 S'_j\ge (1-\lambda(j))S_j+\tfrac12 u_0 j\lambda(j)
                \ge \tfrac14 u_0 j\lambda(j).
\]
Also $S'_j\ge S_j-o(j)$. The mixture and rounding change expected
normalized internal counts by $o(1)$ per block, since
$|S|^{l_k}/m_k\to0$. Thus the rounded plan has the required history
in the chosen version. The preceding exact construction gives the
Hausdorff lower bound $d$ and continuum cardinality, even if $d=0$.
Choosing $\gamma$ arbitrarily close to one proves the stated gauge
bound for every nonempty history section.

For the packing lower bound suppose $0<h<h'<D_*$. Take integers
$L_t\to\infty$ and successively larger $j_t$, beyond the preceding
windows, with
\[
             S_i\ge h' c j_t\qquad(j_t\le i\le L_tj_t).
\]
They exist by \eqref{eq:profile}. Add the requirements
$a_{L_tj_t}\ge8c/(u_0L_t)$ in \eqref{eq:env}. They still tend to
zero. Throughout the window the first mixed lower bound gives at least
$(1-o(1))h'cj_t$ since $\lambda(i)\le\lambda(j_t)$ and rounding
is already absorbed. For every $i\ge L_tj_t$ the second bound gives
$S'_i\ge2cj_t$ eventually by monotonicity of $i\lambda(i)$.
Thus the exact plan has $D\ge h$ as $D_*\le1$. This argument keeps
control in units of $j_t$ even at indices far larger than $j_t$.
Let $h\uparrow D_*$. The upper bounds of Section~\ref{sec:upper}
apply to the induced tile plans of all actual rays. This proves the
criterion for arbitrary accepted collections.

\subsection{Stationary targets}
For histories converging to an invariant process $\eta$, fix $h$.
In each tile of length $l\ge h$ subdivide at each of the $h$ offsets
into disjoint $h$-words, leaving at most $2h$ letters. Subadditivity
at each offset and averaging give
\[
 H(q)\le h^{-1}\sum_{i=1}^{l-h+1} H(q_{[i,i+h-1]})+2h\log|S|.
\]
Apply concavity to the marginals weighted by slot counts, first on
$[1,j]$ and then on $(j,\ell(j)]$, ignoring the vanishing mean
boundary errors. The averaged internal laws converge to $\eta_{[1,h]}$
on either interval, by the history condition and subtraction of
cumulative counts. Thus the joint and row limsup rates on the respective
intervals are at most $H(\eta_{[1,h]})/h$ and
$H((\eta_y)_{[1,h]})/h$. Let $h\to\infty$ using subadditivity for
entropy rates. Since $W_j/j\to\int w\,d\eta$, cuts $0,j$ give
$\limsup S_j/(cj)\le d(\eta)$. Conversely take $q_k$ to be the
$l_k$-marginal of $\eta$. Stationarity gives the desired history
and convergence of all per-site rates. The running minimum of a
sequence $W_i=i\lambda+o(i)$ is $j\min(0,\lambda)+o(j)$ through
$j$, since the maximum error up to $j$ is $o(j)$. Thus the normalized
surplus tends to \eqref{eq:eta}. For letter frequencies use concavity
directly on the two intervals and the constant choice $Q$.
This completes Theorem~\ref{th:hist}.

One consequence distinguishes generic points from sampling. A
non-strict Bernoulli law in $\calD$ at $d=0$ gives a singular
observation although its generic points occur in continuum abundance
at almost every strict reading. Even for strict $Q$ the whole fiber
dimension $\beta$ can exceed the dimension seen by the conditional
law.

\begin{cor}\label{cor:conditional}
For any fixed countable list of strict $Q\in\calD$, almost surely
on survival for each admissible tuple, at $\sigma_Q$-almost every
reading the spatial conditional probability is exact dimensional
of dimension $d(Q)$. This means its log ball mass divided by log
radius tends to $d(Q)$ at almost every point under that conditional.
\end{cor}
\begin{proof}
For the upper local dimension, the conditional is carried by the
frequency level, by the simultaneous law of large numbers and
disintegration. Its packing dimension as a set is $d(Q)$ by
Theorem~\ref{th:hist}. For each $\epsilon>0$ cover that set by
countably many sets of upper box dimension below $d(Q)+\epsilon$.
For each cover member and all late $n$, at most
$2^{n(d(Q)+\epsilon)}$ balls of radius $2^{-n}$ suffice. Those
of conditional mass below $2^{-n(d(Q)+2\epsilon)}$ together have
summable masses. Outside their limsup the balls with doubled radii
centered at the point have at least that mass eventually. Letting
$\epsilon\downarrow0$ proves the upper bound.

For rational $0<\alpha<d(Q)$ apply \eqref{eq:band} at $Q$ with
power marks and increasing restrictions. The countable localized
restrictions are dominated by the full path law and together cover
it, in the sense that the sum with positive summable coefficients
has the same null sets. Use cutoffs bounded by one and
Lemma~\ref{lem:tube}. These comparisons disintegrate over volume,
as is seen by testing a countable generating algebra on paths.
Thus for almost every reading under $\sigma_Q$ the conditional
probability is equivalent to a countable mixture of finite conditional
measures of finite $\alpha$-energy by \eqref{eq:disint}.
At almost every point of each such component its own ball mass is
$O(\rho^\alpha)$ by finite potential. By differentiation of finite
measures in Euclidean balls, the ratio of that component mass to
the full conditional mass tends to a positive derivative almost
everywhere for the component. Hence the same bound holds almost
everywhere for the full conditional. Let $\alpha\uparrow d(Q)$.
\end{proof}

\begin{example}[Different dimensions at one reading]
Use eight independent children in bases $2,3,6$. The slow digit and
row are independent fair bits, and the column is the row flipped
independently with probability $.4$. Write $h$ for binary entropy,
$K_0=(1-\log_3 2)\log6$ and $x$ for the probability of a mismatch.
At fixed $x$ a fair row independent of the mismatch maximizes joint
and row entropy while fixing $\lambda$. The two numerators are then
$h(x)-K_0$ and $h(x)-K_0+\log1.2-x\log1.5$.
The first increases on $[0,1/2]$ and the second is
maximal at $.4$. They cross at
$x_*=\log(1.2)/\log(1.5)\in(.4,.5)$, so their minimum is maximal
there. Consequently the ordinary conditional dimension is
$(h(.4)-K_0)/\log6\approx0.006545$ and the whole fiber dimension
is $(h(x_*)-K_0)/\log6\approx0.014949$ at the same typical reading.
\end{example}

\subsection{Exact equality can exclude every bounded rounding}
Use uniform rows independent of a full column law $\pi$ with
$t=M/(aB)>1$ and $t\pi_0<1$. On the segment from $\pi$ to the
point mass at zero choose $q$ with $\KL(q\Vert\pi)=\log t$,
possible strictly before the endpoint by continuity. For
$Q=\mathrm{Unif}_B\times q$ one has $d(Q)=0$. Fix a rounding with
bounded count errors on every block and zero entries preserved.
At $j=k^2$ use cut $j$, allowing all later rows. The expected total
$p$-cost of the resulting cover is at most a constant times
\[
       \prod_{i=1}^k t^{2i-1}
             P^{\otimes(2i-1)}(\text{specified joint type in }I_i).
\]
This follows by completing slow digits and rows as in the counting
proof. By Stirling each late factor is $O((2i-1)^{-(s-1)/2})$,
$s\ge2$ the number of positive joint entries. Indeed the exponential
cost cancels since the divergence from $P$ changes by $O(1/i)$
at the rounded type. Hence the product is $\exp(-\Omega(k\log k))$
or smaller. In fact one can exclude \emph{all} bounded roundings at once,
even allowing a choice of the interior $q$ with
$\KL(q\Vert\pi)=\log t$ after the reading. Fix an integer error
bound $K'$ per joint entry, a common onset $i_0$ and a rational
lower bound $\epsilon>0$ on the joint probabilities. Cover the
union by all admissible lists through block $k$. There are only
$(2k)^{|S|}$ possible final count vectors $v_k$. Each earlier
vector $v_i$ for $i_0\le i\le k$ must satisfy
\[
 \left\|v_i-\frac{2i-1}{2k-1}v_k\right\|_\infty\le2K'.
\]
Thus at most $(4K'+1)^{|S|}$ choices per earlier constrained block
suffice. The initial unconstrained blocks cost a fixed factor.
For each admissible list choose any witnessing $Q$. The Stirling
estimate is uniform because the late types have entries at least
$\epsilon/2$ and the divergence has bounded derivative there.
Hence the expected total cost for the entire union is at most
$\exp(O(k)-\Omega(k\log k))$, summable. Almost surely these covers
have cost tending to zero. Take the countable union over
$K',i_0,\epsilon$. The resulting spatial set is $\HH^p$-null, so
its image is volume-null for every $F$. At the same typical
readings in $E_F$ the blockwise relaxation for each such $Q$
has continuum many points, and \eqref{eq:env} gives exact plans
with the same limiting frequencies which do occur. The example
does not decide feasibility for general critical exact plans.

\subsection{Two packing dimensions on the same fiber}
Use $(A,B,C)=(2,3,5)$, $M=12$, uniform rows and independent columns
$0,2,4$ of probabilities $\pi=(1/2,1/4,1/4)$. For example take
twelve iid labels at each parent. The population is strict.
All $w_i\le0$, so the running minimum is $W_j$. For ideal uniform
rows times a column distribution $q$ the surplus adds the rates
$\log2-\KL(q\Vert\pi)$ up to a bounded row rounding of the clock.
These cover $[-\log2,\log2]$ along the segment from the point mass
at digit $2$ to $\pi$.

Choose $\gamma_0<\gamma<\eta<1$ and $1<\alpha<1/\eta$.
At successive large integers $N$, with disjoint intervals far apart,
let $P_0(j)$ rise linearly from zero at $N$ to $N$ at $2N$, stay
there until $T=\lfloor N^\alpha\rfloor$, then fall linearly to zero
at $T+N$. Set it zero elsewhere. Choose the average increment of
\[
                     X_j=\tfrac12\log2\,(j^\eta+P_0(j))
\]
on each square block as the ideal rate, possible since each increment
lies in the indicated interval. Round joint types to counts. The
partial block costs $O(\sqrt j)$ and entropy continuity on all blocks,
including extra rows, costs $O(\sqrt j\log(j+2))$. Thus
$S_j=X_j+O(\sqrt j\log(j+2))$. The power margin holds with $d=0$.
Within a pulse the later value at $T+N$ is $o(N)$ since
$\alpha\eta<1$, and between pulses one can use $j$ itself. Hence
$D=0$. For fixed $L$ the whole window $[2N,2LN]$ eventually lies
on the plateau. Since $P_0(j)\le j/2$, this gives exactly
\[
                        D_*=\frac{\log2}{4\log5}.
\]
A change $o(1)$ per block changes each cumulative sum through $i$
by $o(i)$ by entropy continuity and weighted averaging. A minimum
changes by at most the maximum perturbation, so the new surplus
$\widetilde S_i$ satisfies
\[
 |\widetilde S_i-S_i|=o(i),\qquad
 \sup_{j\le i\le Lj}\frac{|\widetilde S_i-S_i|}{j}
 \le L\sup_{i\ge j}\frac{|\widetilde S_i-S_i|}{i}\longrightarrow0
\]
for every fixed $L$. This preserves every fixed-window normalized
limsup. The exact section therefore has
packing dimension zero, while its blockwise letter relaxation has
packing dimension $\log2/(4\log5)$ at the very same readings. Both
sections have Hausdorff dimension zero.

\section{Joint digit approximation and terminating tails}\label{sec:approx}

Suppose $P=\mathrm{Unif}_B\times\pi$ with all rows and a column
alphabet containing $0,C-1$, positive probabilities there and on
all its other represented digits, and $t=M/(aB)>1$. In this section
$t$ denotes this ratio and the reading is denoted by $\tau$. No
extra independence among siblings is imposed. Write
\[
 u=\max_{i=0,C-1}\log(t\pi_i),\qquad
 \lambda(q)=\sum q_i\log(t\pi_i).
\]
The ordinary population is strict since $cd(P)=\min(H(\pi),\log t)$.
For column coordinate $z$ define $R_n=-\log_C\|C^nz\|$, with distance
to the nearest integer and $-\log 0=+\infty$. Put
\[
 v=\limsup_n R_n/n,\qquad h=\liminf_N N^{-1}\max_{1\le n\le N}R_n .
\]

\begin{theorem}\label{th:digits}
At the common readings of Theorem~\ref{th:hist}, after possibly
discarding another volume-null set for each observer, the following
hold simultaneously. For nonterminating columns,
$0\le h\le v/(1+v)$ with upper bound one at infinity.
For $0<v<\infty$ in this range put $g=vh/(v-h)$, $f=1-g$.
Use $g=0$ at $v=h=0$. Set
\begin{equation}\label{eq:approx}
 \mathcal A(v,h)=
 \frac{\displaystyle\max_q\min\{fH(q),\
      f(H(q)+\lambda(q))+gu+v\min(u,0)\}}{(1+v)c},
\end{equation}
where $q$ ranges over the represented columns. A negative value
excludes the level. Otherwise it has continuum cardinality and
Hausdorff dimension $\mathcal A(v,h)$. For $v=\infty$ and
$0\le h\le1$ it is empty for $u<0$ and has continuum cardinality
and Hausdorff dimension zero for $u\ge0$.

Terminating columns have $(v,h)=(\infty,\infty)$. For each endpoint
digit $i$, there are countably infinitely many points admitting a
ray eventually equal to $i$ in the column if $t\pi_i>1$, or if
$t\pi_i=1$ and every base label (slow tuple and row) has exactly
one child of that base label and column $i$ almost surely. In all
other cases there are none. Take the union of the two endpoint tests.
\end{theorem}

\begin{proof}
For a nonterminating expansion $R_n$ differs by at most one from the
length of the run of zeros or of $C-1$ immediately after $n$, counting
zero if neither. This follows by bounding both the tail and its
complement by the position of the first nonextreme digit for that
endpoint. Use successive strictly record-breaking maximal runs, with
$n_k$ the position just before the run and $L_k$ its length. If
unbounded, then $v=\limsup L_k/n_k$ and
$h=\liminf L_k/n_{k+1}$ by evaluating the running maximum just before
the next record. Since $n_{k+1}\ge n_k+L_k$ these imply feasibility.
Bounded scores give $(0,0)$. This record argument is the one underlying
the line spectrum of Bugeaud and Liao \cite[Theorems 1.1--1.2]{BL}.

Take a subsequence with $L_k/n_k\to v$ finite positive. If $h>0$,
the previous $a_0$ records for any fixed $a_0$ have total length at
least
\[
     n_k(h-\epsilon)\sum_{j=0}^{a_0-1}
                   ((h-\epsilon)/(v+\epsilon))^j
\]
eventually by iterating the two ratio bounds backwards. This approaches
$gn_k$ in the successive limits. For $h=0$ use no previous records.
In the ray's induced letter plan, $G(j)$ is bounded above by the
sum of column entropies through $j$ plus $O(1)$ by the row alphabet
bound. At $j=n_k+L_k$ use cuts $0,n_k,j$. Keep just the required
fraction of old records as forced, shortening the last selected
interval if needed. Blocks crossing endpoints cost
$O_{a_0}(\sqrt j+1)$. On forced slots the column entropy vanishes and
the drift is at most $u$. Combine all remaining slots before $n_k$
into a free average $q$ by concavity. The three upper numerators
per $n_k$ in the limit are
\[
 fH(q),\qquad f(H(q)+\lambda(q))+gu,\qquad
 f(H(q)+\lambda(q))+(g+v)u.
\]
Compactness, followed by sending the old fraction to $g$, gives
\eqref{eq:approx} as an upper bound on the plan's $d$.
For $(0,0)$ use just cuts zero and $j$ and the free average.
For $v=\infty$ the last run dominates the total length along a
subsequence, giving $d\le \min(0,u)/c$. Apply the arbitrary union
upper bounds. The numerator in \eqref{eq:approx} also equals
\[
 \min_{0\le s\le1}
          \left\{ f\log\sum_i(t\pi_i)^s+s(gu+v\min(u,0))\right\}.
\]
Indeed bound the minimum by each convex combination and use the
entropy maximum at the corresponding tilt. At a minimizing $s$
the derivative vanishes or has the one-sided sign selecting the
smaller branch for that tilt. This proves equality, also directly
when $f=0$. Since $H(q)+\lambda(q)=\log t-\KL(q\Vert\pi)$, for
$u<0$ feasibility is $f\log t+(g+v)u\ge0$ by taking $q=\pi$.
If every $t\pi_i\le1$, the second branch always wins, so the
numerator is simply $f\log t+(g+v)u$. For $u\ge0$ positivity
is equivalent to $f>0$. If also the uniform column law has
nonnegative drift, that law attains the first-branch ceiling
$f\log R$ for $R$ represented columns. In particular these
simplifications include the uniform examples on either side of
mean count one.

For attainment with $0<v<\infty$ force the better endpoint in the
record runs. In free slots take a maximizing column law $q$ at a
positive value and take $\pi$ at equality. All rows are uniform
independent of columns. Start sufficiently late and take $n_{k+1}$
nearest to $(v/h)n_k$ when $h>0$, and $n_{k+1}=n_k^2$ when $h=0$.
Use length $\lfloor vn_k\rfloor$, shortened by $\lceil n_k^\eta\rceil$
at equality, with $\gamma_0<\gamma<\eta<1$. In particular there
are free gaps when $v/h=1+v$. Initially ignore rounding to blocks.
The past forced proportion at starts tends to $g$ by the geometric
sum, or to zero in the lacunary case. Thus $W$ divided by $n_k$
at start and end tends to $A=f\lambda(q)+gu$ and $A+vu$ respectively.
The running minimum divided by $n_k$ at the end tends to
$\min(0,A,A+vu)$. Indeed minima occur at phase endpoints, all
earlier such values have these asymptotic coefficients times
$n_i/n_k\le1$, and finitely many early errors disappear. Up to a
bounded ceiling error $G$ is the cumulative free entropy. The
surplus at the start is at least that at the end up to $O(1)$.
On either phase the ideal surplus is affine plus a minimum of affine
functions, hence concave. Its ratio to time is bounded below by
the smaller endpoint ratio. This gives the claimed liminf and a
linear margin in the positive case. For $(0,0)$ use the constant
maximizing law.

At equality with $u<0$ one has $f>0$ and
$f\log t+(g+v)u=0$. If $\lambda(\pi)\le0$, $W$ is nonincreasing.
If $\lambda(\pi)>0$, its end values divided by $n_k$ tend to
$-fH(\pi)<0$, so the late ends are successive minima by the growth
of the starts and the signs on each phase. In either case the
surplus at a late end is the number of free slots times $\log t$
plus forced length times $u$, up to $O(1)$. The unshortened past
forced length is $gn_k+O(k+1)$ for geometric starts by summing
$n_{i+1}-(v/h)n_i=O(1)$, or $O(\sqrt{n_k})$ for lacunary starts.
Earlier shortenings help. Thus the end surplus is at least
$|u|n_k^\eta-O(k+1+\sqrt{n_k})$. For $u\ge0$ at equality $f=0$.
The surplus is at least $\min(H(\pi),\log t)$ times cumulative
free length up to $O(1)$, and that length is $\gtrsim n_k^\eta$.
On a free gap the surplus grows at least at this positive rate,
and on a run it is nonincreasing apart from ceiling errors.
These bounds imply \eqref{eq:margin} throughout, even on long gaps
(use the preceding end bound until twice that time, then linear growth).

At $v=\infty$, $u\ge0$, use $L_k=\lfloor n_k\log n_k\rfloor$ and
next start nearest $L_k/h$ for $0<h<1$, $L_k+2n_k$ for $h=1$
and $L_k^2$ for $h=0$. Use $\pi$ in the gaps. Cumulative free length
at the end is $\gtrsim n_k$ for $h<1$. At $h=1$ the preceding gap
has length $n_{k-1}$ and $n_k=O(n_{k-1}\log n_{k-1})$, giving
at least a constant times $n_k/\log n_k$.
The latter weaker bound suffices for every fixed
$\gamma<1$ at run ends, and free growth handles gaps.

Now assign whole square blocks contained in runs to the endpoint
and use rounded free types elsewhere, preserving zero entries.
Moving boundaries and rounding through $j$ cost
$O(\sqrt j\log(j+2))$ in the sums since the record times grow at
least geometrically. The free distribution is nondegenerate, so
each late free block breaks runs of either extreme. The intended
runs have boundary errors $O(\sqrt{n_k+L_k}+1)=o(n_k)$ and the
free gaps contain whole blocks. Other runs near $n$ have length
$O(\sqrt n+1)$. Consequently the limsup and the liminf of running
maxima have the prescribed ratios. For positive $v$ (including infinity), the intended
lengths eventually increase at least geometrically, the previous maximum
divided by the next start tends to $h$, and extra free runs through
that start contribute at most $O(\sqrt{n_{k+1}})$, negligible after
division. At $v=0$ there are only free blocks, so both exponents
are zero. This applies to every matching ray with finite exceptions.
The exact schedule result proves the lower assertions.

\subsubsection*{An eventually fixed column}
After any prefix, match a specified base point digit by digit with
future column $i$. This is a branching process in a varying
environment, for which general extinction and second-moment
criteria appear in Kersting \cite[Theorem 1]{Ker}. The present
bounded case has a direct proof. When $t\pi_i<1$ the first moment forces extinction.
At equality the count is a nonnegative integer martingale, hence
eventually constant almost surely. Every particular base label recurs
infinitely often for almost every Lebesgue base target. If its count
can fluctuate, from any fixed positive population the sum of
independent counts has positive variance and a fixed positive chance
of change at each recurrence. Positive stabilization has probability
zero. Fubini gives a base-volume-null set almost surely on each such
face. Countably many prefixes and Lipschitz images give the simultaneous
necessity.

In the deterministic exception every base target is available from a
fresh root. For $m_i=t\pi_i>1$ each fixed target has survival probability
at least $p_0>0$ uniformly. Indeed the count divided by $m_i^n$
has variance increments $O(m_i^{-n})$ by bounded offspring and
independence. In fact if the next variance per parent is $V_n$
the expected squared normalized increment at step $n$ equals
$V_n m_i^{n-1}/m_i^{2n}$. Hence Cauchy--Schwarz bounds the finite survival probabilities
below, then take the decreasing limit.

To pass to actual readings, integrate the unnormalized $\Gamma_P$
against the tree probability, a joint probability on trees and
marked rays. Along the ray each list and choice of child has the
original list law weighted by $1/M$ for each possible choice,
independently at successive steps. All off-ray subtrees retain their
independent original laws. This follows on cylinders by the mean
identity and independence, then by extension. The base point $X=(x,y)$
of the ray is uniform, and infinitely often there is a sibling with
the same base label as the chosen child. Indeed each base label has
mean count $t>1$, giving a positive probability of this event at each
independent step. At each such step $n$ choose one sibling from the list.

For $r_n=B^{-n}/n^2$ the base ball about $X$ of radius $r_n$ lies in
its level $n$ cell eventually, since the volumes of grid strips are
$O(n^{-2})$. Conditional on the ray and its ancestor lists, the
portion of this ball covered in the sibling tree by the prescribed
tail has expected relative volume at least $p_0$, by integration
over targets. With probability bounded below it covers at least
$p_0/2$ of the ball. The trials are independent given this information, since the
chosen siblings root disjoint trees. For each successful trial the
column prefix is the sibling's own prefix, which shares the first
$n-1$ columns of the marked ray. Infinitely many succeed, an observer-independent conclusion on almost
every tree for almost every population ray.

Now fix any admissible tuple. At population-almost every ray the
base derivative of \eqref{eq:normal} is invertible since its determinant
up to sign is $g_y$, nonzero off a proper plane. Apply
Lemma~\ref{lem:tube}. Each sibling face has column within
$O(C^{-n})=o(r_n)$ of the ray column. Local invertibility with uniform
Jacobian bounds in a neighborhood thus sends the covered portions
to volume $\gtrsim r_n^p$ in balls of radius $O(r_n)$ about the
reading. For any fixed initial column prefix of the ray the union
of all eventual-$i$ images sharing it is a countable union of compact
sets and has this positive upper density at the reading. Almost every
point outside that union has density zero for the union. Use absolute
continuity of the population readings and the countably many prefixes.
Hence almost every such reading belongs to each applicable union.
The resulting columns approach the original nonterminating column
and differ from it, giving infinitely many points. For each fixed
column there are at most two solutions by the strictly convex quadratic
in $y$ for fixed $s$. This proves countability and finishes the proof.
\end{proof}

\begin{example}[The cut at the start of a run]
Take $(A,B,C)=(2,3,5)$, $M=12$, and $\pi=(3/4,1/8,1/8)$ on $0,2,4$.
Use free law $\pi$ and force zero on $(n_i,2n_i]$,
$n_{i+1}=n_i^2$, with uniform rows and the preceding block rounding.
Write $H=H(\pi)$, $l=\log2$, $u=\log(3/2)$. Then $l<H<l+u$ and
$\lambda(\pi)=l-H<0$. The normalized liminf for cut zero alone,
for cut $j$ alone, and for all cuts is respectively
\[
           H/(2c),\qquad \min(l,(l+u)/2)/c,\qquad l/(2c).
\]
Indeed at a run end the free length is asymptotic to $n_i$ and
the minimum of $W$ is taken at its start up to $o(n_i)$. The other
possible limiting minima are at the starts by phase concavity.
Both single cuts overestimate the positive dimension. For the entire
$(1,0)$ level \eqref{eq:approx} also gives $l/(2c)$ by maximizing
$\log t-\KL(q\Vert\pi)$.
\end{example}

\subsection{A shorter calculation on a prescribed graph}
There is a useful restricted proof of the nonterminating lower
bound. Fix $0<v<\infty$, one feasible $h$, separated columns and a
deterministic assignment of the next base digit to each preceding
column word. Start with one particle and keep the children of the
assigned base label. Suppose $m_i=t\pi_i\le1$ for every column,
$u<0$ and
\[
 A'=\frac{f\log t+(g+v)u}{1+v}\ge0 .
\]
On survival of this assigned tree, the level on its column space
almost surely contains a diffuse compact witness of Hausdorff
dimension at least $A'/c$. Here survival refers to the tree before
imposing the run constraints. The calculation allows repeated
labels and dependence within a list.

Use the same record starts and shorten each run by
$\lceil n_k^\eta\rceil$, $1/2<\eta<1$. At free square positions
prescribe alternately the two extreme digits. This breaks accidental
runs up to $O(\sqrt n)$ at location $n$, including errors at the
ends of planned runs. Since $f>0$, the free gaps eventually have
length comparable to the next start. All retained sequences have
the desired exponents. If $a_j$ is the sum of the allowed means at
slot $j$ and $U_n=\prod_{j\le n}a_j$, then eventually
\[
                      \log U_n\ge A'n+\kappa n^\eta
\]
for some $\kappa>0$. Indeed at a run end the unshortened profile
has error $O(k+1+\sqrt{n_k})$ by the preceding geometric sum.
Shortening the current run gains $(A'-u)\lceil n_k^\eta\rceil$
relative to the line $A'n$, earlier shortenings help and markers
cost $O(\sqrt n)$. Between ends, before the marker costs, the
excess grows with slope $\log t-A'>0$ then decreases with slope
$u-A'<0$. On long gaps use the initial bound up to twice the
previous end, then linear growth.

Write $Z_n(w)$ for the retained multiplicity of a visible word.
The total divided by $U_n$ is a mean-one martingale. Its expected
squared increments are $O(1/U_n)$ from $n$ to $n+1$, since the
conditional variance per particle is bounded and $\inf a_j>0$.
For $T_n=\E\sum_w Z_n(w)^2$, summing conditional second moments
over the allowed children gives
\[
 T_{n+1}\le \sum_{i\ {\rm allowed}}m_i^2 T_n+O(U_n)
           \le a_{n+1}T_n+O(U_n).
\]
Thus $T_n=O((n+1)U_n)$. Taking martingale limits within every
fixed word gives a finite column measure $\nu$ with
\[
 \E\sum_{|w|=n}\nu[w]^2
       \le \mathsf C\left((n+1)/U_n+\sum_{j\ge n}1/U_j\right).
\]
The first term is the initial sum of squares and the second sums
later conditional variances on disjoint prefixes. The bound tends
to zero, ruling out atoms. If $A'>0$, it is summable after
multiplication by $C^{\alpha n}$ for every $0<\alpha<A'/c$,
giving finite $\alpha$-energy by summing over common prefixes.
The total mass has mean one and bounded second moment, hence
is positive with probability bounded below uniformly in the
prescribed assignment. Its support satisfies the closed digit
conditions by construction.

On survival the unrestricted assigned population reaches arbitrarily
large sizes. Below any fixed size threshold, bounded reproduction
with mean $t>1$ gives a uniform positive probability that each parent
has at least two children for enough consecutive steps to exceed
the threshold. Iteration on disjoint time intervals proves the claim.
Restart the complete construction independently at all particles
at the first crossing of size $L$. The conditional probability
of no success is at most $(1-p_0)^L$ for a common $p_0>0$.
A finite prefix affects neither exponent nor dimension. Let
$L\to\infty$.

For one fixed observer when $C>BR$ with $R$ column digits, the
regular inverse graphs of Section~\ref{sec:balance} admit such
assignments at almost every output even without exact balance.
In the grid estimate there count all $(aBR)^{n-1}$ potential
parents. The assignments then depend only on the graph and the
output. Conditional on the finite initial lists, the argument
applies on each surviving piece, and integration in output volume
gives the conclusion for that observer and exponent pair. One can use the
countable chart
choices there and the measurable cylinder martingale tests above.
This proof explains a special case of equality. It does not give
simultaneous choices or apply when a favorable run increases the
multiplicity exponentially.

\section{Visible multiplicities and local mass}\label{sec:mass}

We now study a different statistic. In this section and the next,
every parent has exactly $t\ge2$ children of weight $1/t$, with iid
copies across parents of a random vector of counts $(N_i)_{i=1}^R$,
$\sum_i N_i=t$, $R\ge2$. Sibling counts may be dependent. Forget
child identities. Use the symbolic distance $C^{-n}$ for a longest
common prefix of length $n$, or nonadjacent digits in base $C$,
which give a bi-Lipschitz realization. Set
\[
 m_i=\E N_i>0,\quad w_i=\log m_i,\quad
 w_-=\min_i w_i<0<\max_i w_i=w_+,\qquad c=\log C .
\]
In particular both drift signs are assumed. A visible word $u$ of
length $n$ has multiplicity $Z(u)$, the number of particles writing
it, and mass $\mu[u]=Z(u)t^{-n}$. Use positive words only. The support
consists of the infinite sequences with all prefixes positive by
finite branching. We will also use a fixed finite positive starting
multiplicity $k_0$ with independent founders, dividing the masses
by $k_0$.

Define
\[
 E(s)=\max_{\sum q_iw_i=s} H(q),\qquad
 \Phi(q)=\log\sum_i m_i^q .
\]
In $E$ the variable is a probability vector and in $\Phi$ it is a
real number. $E$ is continuous concave on $[w_-,w_+]$, by compactness,
mixing and continuity of entropy. The tilt proportional to $m_i^q$
has drift $\Phi'(q)$ and realizes $E(\Phi'(q))=\Phi(q)-q\Phi'(q)$
by the entropy inequality. The matrix of mean numbers of positive
extensions, indexed by positive integers, is
\[
 K_{kl}=\sum_i\PP\left(\sum_{j=1}^k N_i^{(j)}=l\right)
\]
where the copies are independent. Its powers count expected word
numbers by conditioning. Put
\[
 r_0=\min\{l\ge1:\exists i,\ \PP(N_i=0)\PP(N_i=l)>0\},\quad
 A=(K_{kl})_{k,l\ge r_0},\qquad
 e=\lim_{n\to\infty}n^{-1}\log(A^n)_{r_0r_0}.
\]
A subcritical digit ensures existence of $r_0$. A positive transition
from at least $r_0$ stays at least $r_0$. Labels without a zero outcome
cannot decrease the count, and every positive sum for a zero-capable
label is at least $r_0$. A witnessing label $i_0$ gives a self-loop
by having one parent produce $r_0$ and the rest zero. The limit exists
and equals the supremum by supermultiplicativity, and $e\le\log R$.

For $1\le k<r_0$ put
\[
 L_k=\sum_{i:\PP(N_i=0)=0}\PP(N_i=1)^k .
\]
Call $k$ active if $L_k>1$ and some reached word of count $k$ has
numbers $Y_j$ of extensions remaining exactly $k$ at every step
with $\liminf_j Y_j/L_k^j>0$, measured from that word. Write
$h_0=\max(\{0\}\cup\{\log L_k:k\text{ active}\})$ and
$e_*=\max(e,h_0)$. For a fixed root and prefix this growth condition
in the supercritical case agrees almost surely with survival of its
constant-count Galton--Watson process. Indeed bounded offspring
give summable variances for the normalized increments, and the
zero-mass fixed point gives extinction. The growth definition will
also apply to observers chosen after the tree.

For $E(0)\le d_0\le\log R$ define $P_{d_0}(0)=d_0$ and for
$0<s\le w_+$ put
\begin{equation}\label{eq:peak}
 \begin{aligned}
 P_{d_0}(s)&=\max_{s\le u\le w_+}
          \{(1-s/u)d_0+(s/u)E(u)\},\\
 D_e(s)&=\max_{0\le v\le-w_-}
                    \frac{vP_e(s)+s E(-v)}{s+v}.
 \end{aligned}
\end{equation}
We prove $E(0)\le e$ below. $P_{d_0}$ is the upper concave envelope
of $E$ on the nonnegative interval with its left endpoint raised
to $d_0$. Indeed in a convex combination merge the positive drifts
by concavity. Continuity at zero follows by splitting $u$ close to
zero from $u$ bounded away.

\begin{theorem}[Spectrum of visible mass]\label{th:mass}
Almost surely all $0\le a'\le b'\le w_+$ occur as lower and upper
limits of $n^{-1}\log Z$ along support paths. The corresponding lower
and upper local dimensions of $\mu$, defined by the liminf and limsup
of $\log\mu(B(x,\rho))/\log\rho$, are $(\log t-b')/c$ and
$(\log t-a')/c$. No other pairs occur. Simultaneously for all pairs
the dimensions of their level sets satisfy
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{range} & c\,\dh & c\,\dpak\\
 \midrule
 0<a'\le b' &\min(E(a'),E(b'))&\max_{[a',b']}E\\
 a'=b'=0 & e_*&e_*\\
 a'=0<b' &\min(P_e(b'),D_e(b'))&\max_{[0,b']}P_e\\
 \bottomrule
\end{array}
\]
At a single depth, let $N_n(s,\epsilon)$ count positive words with
$|n^{-1}\log Z-s|<\epsilon$. For $0\le s\le w_+$ the liminf and
limsup of $n^{-1}\log N_n(s,\epsilon)$ as $n\to\infty$, each followed
by $\epsilon\downarrow0$, both give $P_{e_*}(s)$.
For every real $q$,
\begin{equation}\label{eq:pressure}
 \lim_n\frac1n\log\sum_{|u|=n,\,Z(u)>0}\mu[u]^q
     =-q\log t+\max\left\{e_*,\max_{0\le s\le w_+}(E(s)+qs)\right\}.
\end{equation}
The same limit holds with the sum replaced by
$\int\mu(B(x,C^{-n}))^{q-1}\dint\mu(x)$.
\end{theorem}

For an independent word of iid uniform digits the count chain killed
at zero has matrix $K/R$. Thus $R^{-n}(K^n)_{kl}$ is the probability
of going from $k$ to $l>0$ along the word. When $\bar w=\Phi'(0)>0$,
the environment is supercritical. The return cost from $r_0$ to
itself is $\log R-e$, in the accessible class of Bansaye and
B\"oinghoff \cite[Theorem 2.1]{BBsmall}. Their lower-deviation
formula \cite[Theorem 3.1]{BBo} describes a period at small counts
followed by growth. Here $r_0$ belongs to their set of possible
positive sizes in environments allowing extinction. The finite
collection of bounded laws with positive means has all the required
logarithmic and conditional moment bounds. On the lower side
$0<u\le\bar w$ the environmental cost at drift $u$ is
$\log R-E(u)$ by tilting the uniform law. Waiting a proportion
$\theta$ and then rising at $u$ gives the exponent
\[
 \log R-\theta(\log R-e)-(1-\theta)(\log R-E(u))
                       =\theta e+(1-\theta)E(u)
\]
for expected word counts in that optimization. A cumulative lower
tail alone supplies neither the shrinking-window lower estimate
nor nested words realizing infinitely many successive returns.
In particular $e_*$ can pay for a single peak via a low class
that is inaccessible after a previous positive peak.

The nonnegative orders in \eqref{eq:pressure} have a direct precedent
in Barral and Feng \cite[Corollary 3.4, Theorem 3.6 and Remark 3.8]{BF}.
In a sufficiently large common symbolic base encode the $t$ children
by distinct auxiliary indices and project that coordinate out.
Use one founder for this comparison. The mean visible weights
are $m_i/t$ and each normalized present weight in row $i$ is
$1/m_i$. Its expected row sum of $s$th powers is $m_i^{1-s}$.
The source mass exponent in natural log units is $(q-1)\log t$,
with positive constant intercept in the entropy calculation
$qT'(q)-T(q)=\log t$, hence no finite cutoff. For $0<q\le1$
the sum in the auxiliary minimization is
\[
 \sum_i(m_i/t)^q(m_i^{1-s})^{q/s}=t^{-q}\sum_i m_i^{q/s},
                         \qquad q\le s\le1 .
\]
After adding $q\log t$ the log partition rate is therefore
$\min_{q\le s\le1}\Phi(s)$, with the support formula at $q=0$.
For $q>1$ taking the larger partition rate gives
$\max(\log t,\Phi(q))$. Their Theorem 3.6(2) also gives the local
formalism at each fixed exponent in the stated derivative range.
For precedents on nonconcavity and the contribution of different
components in deterministic overlap models see Testud \cite{Testud}
and Rutar \cite[Theorems A and B]{Rutar}. Our count state space
is unbounded and low classes can die on the realized tree.
We prove the full table directly.

\subsection{Returns and upper bounds at small counts}
Fix a digit $d$ with $m_d<1$. From $k$ founders follow $d$ for
$j=\lceil\log k/|w_d|\rceil+J$ steps with fixed positive integer $J$.
The expected count $k m_d^j$ lies in a fixed compact subset of
$(0,\infty)$. The variance from one founder at $j$ is
$O(m_d^j)$, by iterating
$\operatorname{Var} Z_{i+1}=m_d^2\operatorname{Var} Z_i+
\operatorname{Var}(N_d)m_d^i$. Hence the second moment from $k$
is bounded. Cauchy--Schwarz and Markov put the count between one
and a fixed $H$ with probability bounded below. Follow by $i_0$
with just one parent producing $r_0$ and the rest zero. This gives
a return to $r_0$ with probability bounded below. The proof works
whenever $k m_d^j$ lies in such a compact interval. Grouping terminal
counts by required return time and appending the return yields
\begin{equation}\label{eq:smallret}
 \sum_{r_0\le k\le X}(A^n)_{r_0 k}
       \le \mathsf C{}(1+\log X)\exp(en+O(1+\log X)),\qquad X\ge r_0 .
\end{equation}
Indeed each group times the lower probability is bounded by
$(A^{n+j+1})_{r_0r_0}\le\exp(e(n+j+1))$.

For $s\in[w_-,0]$, sample iid letters with a maximizing law for $E(s)$.
With probability tending to one all partial sums $W_i$ of $w$
through $n$ differ from $si$ by $\le n^{2/3}$ and the word probability
is $\le\exp(-nE(s)+O(n^{2/3}))$, by bounded-sum concentration on
the support. Along a fixed such word from $r_0$ the count mean at
$i$ is $r_0 \mathrm e^{W_i}$. The ratio of second moment to squared mean
at $n$ is at most $1+\mathsf C{}\sum_{i<n} \mathrm e^{-W_i}$ by the conditional variance
recursion and the positive minimum of $m_i$. Thus survival to $n$
has probability $\ge\exp(ns-O(n^{2/3}+\log n))$, whereas counts
above $\exp(n^{0.8})$ have negligible probability relative to this
by Markov. Sum over these words and apply \eqref{eq:smallret}.
Conversely Jensen on the count to powers $0<q\le1$ and word counting
at zero bound the return exponent. We obtain
\begin{equation}\label{eq:eret}
      0<E(0)\le\max_{s\le0}(E(s)+s)\le e\le\min_{[0,1]}\Phi.
\end{equation}
Strict positivity follows from the two signs. If $\Phi'(0)\le0$,
the minimizing tilt on $[0,1]$ has zero drift or is the endpoint
$1$ with nonpositive drift, so equality holds in the last inequality.
Also $h_0\le e$ then, since every label without zero outcome contributes
at least one to every sum defining $\exp\Phi(q)$ on $[0,1]$.

There is a short reduction for negative orders when $\bar w\le0$.
The minimum of $\Phi$ over $[q,1]$ has right derivative zero at
$q=0$. In the preceding one-founder specialization the rightmost
local exponent given by \cite[Theorem 3.6]{BF} is therefore
$\log t/c$ after changing the symbolic scale to $C$. Its level
has Hausdorff dimension $e/c$, the full support growth dimension.
For $\epsilon>0$ group this level by a common onset of
$Z\le\exp(\epsilon n)$. For each $\delta>0$ some group needs at
least $\exp((e-\delta)n)$ cylinders at every sufficiently late depth
by the Hausdorff bound and countable stability. For $q<0$ its
contribution to $\sum Z^q$ has lower log rate at least
$e-\delta+q\epsilon$. The occupied count gives the matching upper
rate as $\epsilon,\delta\downarrow0$. Thus in this regime even the
negative pressure follows from that endpoint. The direct proof
below also applies to the selected nonlinear sections.

We detail the probability estimates needed for future use. For the
plain model they apply with a fixed finite starting count. They
continue to apply if each particle has several choices of a list
with this same count law, possibly dependent at the particle, and
one choice for each visible word is prescribed deterministically
from its preceding digits and depth. Distinct particles still use
independent arrays. Estimates below with failure $\exp(-\Omega(n^3))$
or smaller can be tested over $\exp(O(n))$ such deterministic
assignments through a constant multiple of depth $n$, and exponentially
many starting words. Only after these tests do we choose among
assignments. In the one first-moment case below we give a separate
volume argument in Section~\ref{sec:balance}.

At all sufficiently late depths $n$, for all words of count
$Z\ge n^{10}$ and each label $i$,
\begin{equation}\label{eq:large}
       Z(ui)>0,\qquad \log Z(ui)=\log Z(u)+w_i+O(n^{-2}).
\end{equation}
Here and below $u$ is a visible word. Hoeffding for independent
parents gives failure $\le 2\exp(-\Omega(n^6))$ per test. At smaller
positive counts the next count is at most $t Z$.

For $k<r_0$ the count is nondecreasing until it reaches $r_0$ or
more, on positive words. For descendants of any prefix staying at
$k$, at absolute depth $n$ the current number $Y$ satisfies
\begin{equation}\label{eq:constant}
              |Y_{\rm next}-L_kY|\le n^{-2}Y+n^8
\end{equation}
eventually on one event for every prefix. Given the past, contributions
are independent and bounded by $R$ with mean $L_k$, and the squared
threshold divided by $Y>0$ is at least $4n^6$. For $L_k\le1$
iteration gives a polynomial bound in the final depth, using
$\prod(1+n^{-2})<\infty$. For $L_k>1$, dividing by powers of $L_k$
bounds the size from a single prefix by a polynomial in its depth
times $L_k$ to the number of steps. If $Y\ge n^{12}$ at any
sufficiently late depth, the lower recurrence forces positive
normalized liminf from its initial prefix. Indeed the product of
$1-n^{-2}/L_k$ stays bounded below and discounted additive losses
from that depth are $O_k(n^8)$. Thus inactive supercritical classes
also have only polynomial sizes uniformly over prefixes. Finite
early exceptions only change constants. There are at most $r_0-1$
constant stretches below $r_0$. Summing over lengths and using
at most $R$ choices per increase gives $\exp(h_0 n+o(n))$ as an
upper bound on words still below $r_0$. An active witness gives a
lower dimension $\log L_k/c$ on paths staying there. In fact uniform
measures on its late generations, extended arbitrarily on the support,
have weak limits supported on those paths, with cylinder masses
$\le \mathsf C{}(1+n)^A L_k^{-n}$ by the descendant upper estimate and the
witness lower bound. This proves both dimension lower bounds.

We next bound positive words of count $\le n^{10}$ by
$\exp(e_* n+o(n))$, and within descendants of each fixed prefix
already at least $r_0$ by $\exp(en+o(n))$. If $\Phi'(0)\le0$,
Jensen gives
$\E\sum_{|u|=n,Z>0}Z^q\le k_0^q\exp(n\Phi(q))$ for $0\le q\le1$.
At a minimizer this bounds the expected occupied count, hence both
assertions by Markov with $\mathrm e^{\sqrt n}$ slack for the plain tree.

If $\Phi'(0)>0$, choose $q_0<0$ with $\Phi'(q_0)=0$. For each
$b>\exp e$ we construct a positive function on $k\ge r_0$ with
\begin{equation}\label{eq:super}
              f(k)\asymp k^{q_0},\qquad Af\le b f .
\end{equation}
For $f_0(k)=k^{q_0}$, $Af_0(k)/f_0(k)\to\exp\Phi(q_0)=\exp E(0)$.
This follows by concentration at each positive mean, since the
positive lower tail below half the mean has exponentially small
probability and the ratio costs at most a power of $k$.
The defect $d=(Af_0-bf_0)_+$ therefore has finite support. Put
\[
                  f=f_0+\sum_{j\ge0} b^{-j-1}A^j d .
\]
From each fixed state $l$ in the support there is a fixed positive
return probability to $r_0$. Append that return. For any $n$,
\[
          (A^n)_{k,r_0}\le \binom{k}{r_0}(A^n)_{r_0,r_0}.
\]
For each word ending at $r_0$ some subset of $r_0$ founders accounts
for all the descendants. Use a union bound over subsets and closure
of the positive high states. The series is thus finite pointwise.
Before first entrance to a finite set containing the defect,
$Af_0\le b f_0$. Iterating and retaining stopped terms bounds the
total $b$-discounted first-entrance weight times $f_0$ at entrance
by $f_0(k)$. On the finite set the correction is at most a constant
times $f_0$. Decompose the nonnegative series by first entrance
to obtain the upper comparability everywhere. Applying $A$ to the
series gives $Af=Af_0+b(f-f_0)-d\le bf$.

Sum $f$ over words of count at least $r_0$ at depth $n$. Given the
past the next sum is a sum of independent variables bounded by
$R\sup f$. Its conditional mean is at most $b$ times the current
sum plus a constant per word below $r_0$. For fixed $\epsilon>0$
the next sum is eventually at most $(1+\epsilon)$ times its actual
conditional mean plus $n^3$. Indeed the exponential chord at a small
fixed positive argument bounds failure by $\exp(-\Omega_\epsilon(n^3))$.
This applies as well within descendants of every earlier high
prefix, with no arrivals from lower states. Iterate using the
realized bound $\exp(h_0 n+o(n))$ only after this estimate.
Let $b\downarrow\exp e$, $\epsilon\downarrow0$ through countable choices.
Every count between $r_0$ and $n^{10}$ contributes at least an
inverse polynomial by \eqref{eq:super}. This proves both bounds
with the required strength for assignment tests.

For comparison, in one fixed tree law a shorter argument suffices
for these upper exponents. Let $I_j$ count first entrances into
$[r_0,\infty)$ at depth $j$, allowing an initial high root.
Their counts are bounded by $\max(k_0,t(r_0-1))$. Conditional on
the past through $j$, the expected number of their descendants
at $n$ of positive size $\le n^{10}$ is at most
\[
                      I_j(1+n)^{O(1)}\exp(e(n-j)).
\]
Indeed append returns as in \eqref{eq:smallret} and use the
founder-subset inequality for each bounded starting count.
Markov with extra factor $e^{\epsilon n}$ is summable over
$j\le n$ and $n$. Only then insert $I_j\le\exp(h_0j+o(j))$
from the estimates below $r_0$ and sum over $j$. A fixed high
prefix has just the initial entrance. This proves the same
exponents on sending $\epsilon$ to zero. Its failure bound
$e^{-\epsilon n}$ is too weak for the assignment nets below.

\subsection{Upper bounds for repeated visits}
Split a word at the last depth $j\le n$ with count at most $j^{10}$,
allowing an initial bounded segment if needed. Its next count is
at most $t j^{10}$, and \eqref{eq:large} applies subsequently.
Thus if the final normalized log count tends to $s$ and $j/n\to\theta$,
then $s=(1-\theta)u$ where $u$ is a subsequential limiting suffix
drift when $\theta<1$. For $\theta=1$ we have $s=0$.
All rates lie in $[0,w_+]$ in the limit. This proof is uniform over
words since the initial exceptions contribute only a fixed error.
Polynomially many splits and types and the preceding small-count
bounds give upper log count rate
$\theta e_*+(1-\theta)E(u)\le P_{e_*}(s)$ in shrinking windows.
At zero use $E(0)\le e_*$, and for descendants of a fixed high
prefix use $e$ throughout. Compactness of types gives the same upper
bounds for the iterated window limits in the theorem.

For $a'>0$ one eventually stays in \eqref{eq:large}. Group by onset.
The normalized log count differs by $o(1)$ from the prefix average
of $w$. Ordinary type counts at infinitely many visits to either
endpoint give the Hausdorff upper bound, and eventual membership
in arbitrarily small enlargements of $[a',b']$ gives the packing
upper bound by upper box dimensions. At $a'=b'=0$ use the whole
small-rate window bound. If $a'=0<b'$ every such path eventually
enters the high states. Group by an entering prefix and use $P_e$
for the packing bound and the Hausdorff bound at the peak.

A second Hausdorff bound is required in this last case. Take peaks
at $n$ of rate tending to $b'$ followed by times $k>n$ of rate
tending to zero. Stop earlier at the first count $\le j^{10}$ after
$n$ if it precedes $k$. The new end still has rate tending to zero
and \eqref{eq:large} applies through the last transition. If $k/n$
remains bounded along a subsequence, the descent has average tending
along a further subsequence to $-v<0$ with $k/n\to1+b'/v$.
Its count exponent per end depth is at most
$(vP_e(b')+b'E(-v))/(v+b')$ by suffix type counting. If $k/n$
tends to infinity, the suffix drift tends to zero giving $E(0)$.
For a formal limsup cover sum at each $k$ over all $n<k$ and suffix
types satisfying the two endpoint windows and the summed drift
identity up to $\epsilon k$. There are polynomially many such
indices and types. Compactness as $\epsilon\downarrow0$ gives the
bound $D_e(b')$ in \eqref{eq:peak}. All upper arguments are
deterministic on the stated events and use rational window
enlargements. To emphasize the order of choices, the upper bound
for a shrinking rate window follows along every sequence of types
by compactness. If a fixed closed range had strictly more words
on the exponential scale than its largest predicted rate, a
subsequence of maximizing splits and types would violate that
bound at a limit point of the range.

\section{Constructing paths with prescribed mass oscillations}\label{sec:exc}

\subsection{Starting populations and positive rates}
There are exponentially many occupied words at each large depth.
Indeed the last-small-time argument and \eqref{eq:large} give the
uniform upper bound $\exp((w_++o(1))n)$ on each count. The total
is $k_0 t^n$ and $w_+<\log t$. Group the occupied words by the
return time $O(n)$ used in \eqref{eq:smallret}. In a largest group
independent trials give a fixed positive fraction of returns with
doubly exponentially small failure on group sizes above an exponential
threshold. Thus there are arbitrarily late depths $N$ with
exponentially many words of count $r_0$. Here and below test the
concentration on the event of the current size threshold and then
use the almost sure size bound. Similarly, following a label of
mean $m_+=\exp w_+$ for $n$ steps from each occupied word at depth
$n$ gives a positive probability from even one copy of reaching
$m_+^n/2$, by the bounded second moment of the normalized supercritical
count. Independence gives arbitrarily late words with log count
at least a positive multiple of depth. These tests use at most a
constant times the starting depth and tolerate the exponential
assignment families described above.

For $a'>0$ begin at a sufficiently late such large word. Alternate
phases targeting $a',b'$ and a maximizer of $E$ on their interval,
with successive end depths divided by preceding end depths tending
to infinity. In a phase starting at $N$ use repeated types of length
$\lfloor\sqrt N\rfloor$ rounded from the entropy optimizer at that
drift. Stop at block boundaries. For sufficiently late phases each
block has average drift $\ge a'/2$. The initial linear log count
and these completed gains absorb every within-block loss
$O(\sqrt N)$, the threshold $10\log n$ and the summable errors
in \eqref{eq:large}. More explicitly the log count at each phase start
is bounded below by a fixed positive multiple of its depth by induction,
taking the multiple smaller than the seed rate and $a'/3$.
Thus every permutation exists. The limiting extreme average drifts
are $a',b'$, since each phase interpolates between its starting
average and its target and ends with negligible preceding proportion.
Uniform permutation probabilities have negative log cylinder mass
equal to the sum of the phase entropies times lengths up to $o(n)$,
by Stirling and the negligible partial block. Its lower normalized
rate is at least $\min(E(a'),E(b'))$ by concavity and its upper
rate reaches the maximum. The ball and countable-cover arguments of
Section~\ref{sec:lower} prove both lower bounds. This includes
zero-entropy extreme types.

Equivalently, one may use the deterministic full-shift interval
spectrum from \cite[Theorem 1.1]{AB} with one child per symbol and
increments $w_i$. For bounded increments the accumulation set of
the averages is the interval between their extreme limits, since
successive averages differ by $O(1/n)$. When $a'>0$, group the
deterministic level by an onset $j_0$ after which every sum of the
first $j$ increments is at least $a'j/2$. Prepend to each group
a late word with log count at least $\kappa n$ for fixed $\kappa>0$.
The deficit before $j_0$ is bounded by $j_0\max|w_i|$, and
$\kappa n+a'j/2$ exceeds $10\log(n+j)$ by an arbitrarily large
margin uniformly in $j\ge j_0$ for large $n$. Induction in
\eqref{eq:large} makes all these continuations available.
Prepending scales the metric by a constant, so countable stability
gives the lower dimensions directly. This reduction requires a
positive lower rate.

\subsection{Simultaneous finite constructions}
Fix $l$ with $\mu_l=(A^l)_{r_0r_0}>1$ and put
$e_l=l^{-1}\log\mu_l$. Such $l$ exist arbitrarily large and
$e_l\to e$ by \eqref{eq:eret}. A loop step takes every length $l$
extension returning from $r_0$ to $r_0$. The mean number retained
is $\mu_l$ and the bound is $R^l$.
A growth step from $r_0$ follows a fixed maximal-mean label for
$j$ slots, retaining the word only when its count is between
$C_1^{-1}m_+^j$ and $C_1m_+^j$ for a fixed large $C_1$. Its success
probability is bounded below by the normalized second moment and
Markov. A return step from count within fixed factors of $H$ follows
$d$ for $\lceil\log H/|w_d|\rceil+J$ slots and then $i_0$, retaining
a return to $r_0$. Its success probability is bounded below as
proved above. In both operations equalize qualified success probabilities
to a fixed smaller rational $p_0>0$. Given success accept with
probability $\min(1,p_0/p)$ using an independent uniform variable,
where $p$ is the actual probability of success for that count and
length. No acceptance is made if $p=0$. These auxiliary variables
can be indexed at the starting word, operation and length.
A deterministic type step takes all permutations of a fixed type,
keeping only present words. We use it when \eqref{eq:large} guarantees
all permutations.

Consider every finite sequence of these operations starting with all
words of count $r_0$ at a chosen depth of the component. At a random
step beginning at $n$ let $X$ be the current size and $X'$ the
retained size, either for the whole forest or just descendants of
any one earlier prefix at a step boundary. Eventually simultaneously,
\begin{equation}\label{eq:conc}
       |X'-\E(X'\mid\text{past})|\le n^{-2}X+n^8 .
\end{equation}
Indeed for each fixed choice the subsets are known before this
step. Individual contributions are independent across distinct words
and bounded by $\max(R^l,1)$. Hoeffding gives failure
$2\exp(-\Omega_l(n^6))$ as in \eqref{eq:constant}. Test lengths of
the single-word operations up to $n$ (or a fixed multiple of $n$).
There are at most $\exp(O_l(n\log(n+2)))$ finite descriptions through
this step by listing initial depths, lengths, types, choices of step
and earlier prefixes. The possible types of a given length are
polynomially many. Include the exponential assignment nets, sum
the failures, and take countably many $l,J,C_1,p_0$ and integer bounds
for the fixed factors. The estimates concern the actual conditional
expectation before imposing any future validity of \eqref{eq:large}.
In particular, for a fixed finite sequence of operations its selected
words at the current boundary are functions of lists through that
boundary and the uniforms already used. The same holds for the subset
having a given earlier prefix. Different current visible words use
disjoint particle sets. The uniforms for this step are fresh and
independent across these words. The return test uses the current
count and the prescribed integer length, so the real target $H$
does not add a parameter to the enumeration.
When all starting states qualify the mean is $\mu_l X$ or $p_0 X$.
By Fubini almost every original tree admits auxiliary variables for
which all tests hold. They only select existing words.

At boundaries $n$ let $S(n)$ be the log initial size plus log
multipliers summed up to $n$. A multiplier is $\mu_l$, $p_0$ or the
multinomial count for a full type step. If $S(n)\ge\kappa\sqrt n$
at all boundaries for some $\kappa>0$ and the start is sufficiently
late then the total size is comparable to $\exp S(n)$ throughout.
Divide \eqref{eq:conc} by $\exp S(n_{\rm next})$. The multiplicative
errors are $O(n^{-2}/p_0)$, and the additive errors sum to at most
$\sum_{n\ge N} n^8 \mathrm e^{-\kappa\sqrt n}$, arbitrarily small for a
late start. Iteration in both directions around the normalized
initial size one proves comparability. In detail, if
$Y_n=X\exp(-S(n))$ then at a qualifying random step
\[
 |Y_{n_{\rm next}}-Y_n|\le
       p_0^{-1}n^{-2}Y_n+n^8\exp(-S(n_{\rm next})).
\]
At a full type step $Y$ is unchanged. Both products of the
multiplicative factors $1\pm p_0^{-1}n^{-2}$ approach one as
the starting depth tends to infinity, uniformly over finite
continuations. Thus the lower comparison is strictly positive. For descendants of a single
prefix at boundary $n$ the upper recurrence bounds their fraction
at any later boundary by
\begin{equation}\label{eq:fractions}
 \mathsf C{}\left(\mathrm e^{-S(n)}+
      \sum_{i\ge n,\ \text{step starts}} i^8 \mathrm e^{-S(i_{\rm next})}\right).
\end{equation}
We will have $S(n)=O(n)$ and at most $O(1+\log j)$ negative log
multipliers through $j$, each $\log p_0$. Thus through $i_{\rm next}
\le D n^2$ the sum costs at most a polynomial times $\mathrm e^{-S(n)}$.
For the remaining indices sum $j^8\mathrm e^{-\kappa\sqrt j}$ over
$j>D n^2$ and choose $D$ large. This gives
$\exp(-S(n)+o(n))$ in \eqref{eq:fractions}. Take a weak limit
of uniform probabilities on late retained words extended arbitrarily
on the support. Each finite condition persists. Step lengths $o(n)$
interpolate the mass bounds since the log multipliers are bounded
above by a constant times the step length. The liminf and limsup
of $S(n)/n$ give the respective Hausdorff and packing lower bounds
in growth units. For pure loops the rates are both $e_l$ and all
counts along the paths are bounded by $r_0t^l$. Letting $l$ increase
and including the active witnesses proves the zero row of the table.

\subsection{Excursions and the descent cost}
Fix $0<b'\le w_+$, $u\in[b',w_+]$ and $0<v\le-w_-$. Put
$\theta=1-b'/u$. We construct paths with lower rate zero and upper
rate $b'$ whose peak and return log size ratios tend respectively to
\[
 P_l=\theta e_l+(1-\theta)E(u),\qquad
                  D_l=\frac{vP_l+b'E(-v)}{v+b'} .
\]
Starting from a late forest of count $r_0$ at depth $N$, take
$T=\lfloor N^{3/2}\rfloor$. Use loops up to $\max(2N,\theta T)$
rounded up to a loop boundary. Apply a growth step with the least
$j$ such that $m_+^j\ge T^{30}$. Then use repeated types of length
$L=\lfloor\sqrt{\log T}\rfloor$ rounded from an entropy optimizer at
$u$, ending within one block of $T$. Follow with types of the same
length rounded from the optimizer at $-v$. Use the last whole block
for which the cumulative deterministic $w$-sum from just after the
growth step stays nonnegative at the end of the block. The descending
block drift is negative for large $T$, so the residual is between zero
and $O(L)$ and the descent length is $(b'/v+o(1))T$.
The deterministic sums at completed block ends are nonnegative.
Every intermediate loss $O(L)$ is absorbed by the initial log
count $\ge30\log T-O(1)$. Since the whole cycle ends by $O_v(T)$,
induction using the summable errors in \eqref{eq:large} keeps the
count above the required threshold throughout the type steps,
for all permutations. At their end the counts are within fixed
factors of $H=m_+^j$ times the exponential of the residual, where
the return step uses this entire product as its target size.
It takes $O(\log T)$ steps and restores count $r_0$. Repeat from the
new depth. During the two single-word operations log counts are
$O(\log T)$ along retained paths by the deterministic bound $t$
per step.

Consequently $\log Z/n$ stays between $0$ and $b'+o(1)$ and
reaches the two limiting endpoints. Indeed after the loops and seed
its numerator increases with slope $u+o(1)$, then decreases with
slope $-v+o(1)$, up to within-block errors $o(n)$. By Stirling the
log size $S(n)$ similarly has slopes $e_l,E(u),E(-v)$ up to
$o(n)$ errors in cumulative size. The initial depth is $o(T)$.
The peak and return ratios are as displayed, and between endpoints
the ratios are bounded below by the lesser endpoint ratio or $e_l$
up to $o(1)$. The floor required in \eqref{eq:fractions} holds even
if a type has zero entropy. At least $N$ loop positions precede the
peak and the cycle ends by $O_v(N^{3/2})$. During the initial loops
the preceding lower bound propagates, starting with exponentially
many words. There are at most two constant log losses per cycle and
cycle starts grow at least geometrically. All step lengths are
$o(n)$ at late absolute starts. This verifies the conditions for
\eqref{eq:fractions}.

Choose $u$ maximizing $P_e(b')$, send $l\to\infty$ and approximate
the maximizing $v$ in $D_e(b')$, allowing $v\downarrow0$.
The loop rate imposes no additional loss since $D_e(b')\le e$.
Indeed in the mixture for a peak and descent replace $e$ by $E(0)$.
The resulting weights on drifts $0,u,-v$ have mean zero, so
concavity bounds their entropy average by $E(0)$. The increase on
restoring $e$ is at most $e-E(0)$. This proves the Hausdorff lower
bound. For packing, alternate the cycles with cycles peaking at a
maximizer of $P_e$ on $[0,b']$, using its optimal ascent and any
fixed admissible positive descent speed. If the maximizer is zero,
insert pure loops up to depths asymptotically dominating their starts.
This preserves both rate extremes and the growth floor and attains
the required upper size ratio as $l\to\infty$. Every real choice
uses the same finite tests. This proves the remaining row.

\subsection{Single-depth counts, pressure and balls}
For $s=0$ use pure loops or an active witness, taking prefixes between
loop boundaries of retained descendants (a loss at most $R^l$).
For fixed $s>0$ choose $u\ge s$, $\theta=1-s/u$. For each large
target $n$, from a fixed sufficiently late starting forest loop up
to $\max(\theta n,n^{2/3})$ rounded to a loop boundary, seed at
size comparable to $n^{30}$ and rise as before to $n$.
Fill any final partial block by one prefix of a type permutation.
The same estimates hold uniformly over these finite constructions,
since the initial loops pay for the floor through $n$. This gives
lower log rate $\theta e_l+(1-\theta)E(u)$ at multiplicity rate
$s+o(1)$. If $h_0>e$ and $\theta>0$, use instead an active witnessing
prefix with $\log L_k=h_0$ and its extensions at depth
$\lfloor\theta n\rfloor$. From those copies the supercritical seed
operation succeeds with a fixed positive probability by the same
second moment. A fixed fraction succeeds eventually by conditional
concentration, tested for every prefix, start and length through $2n$
with size at least $n^{12}$ at the start. The failure is at most
$\exp(-\Omega(n^{12}))$ per test. Now rise as before. Maximizing
and taking $l\to\infty$ proves the single-depth assertion including
the raised endpoint $e_*$.

Divide the compact rate range into small bins, use the single-depth
bounds and then shrink the bins. The maximum of $P_{e_*}(s)+qs$
is the maximum over the original graph of $E$ and the raised
endpoint, since the objective is linear in the two graph coordinates.
This proves \eqref{eq:pressure} for all real $q$ on the same event.
Each centered ball of radius $C^{-n}$ lies between the point's
cylinders at $n+O(1)$ and $n-O(1)$ by separation. This gives the
local dimensions by squeezing the two limiting ratios and gives
the integral formula by integrating the power $q-1$, reversing
inequalities for $q<1$. No uniform lower bound on child mass ratios
is needed. This completes Theorem~\ref{th:mass}.

\subsection{A binding descent and a random endpoint}\label{sub:examples}
If $P_e(s)=E(s)$, concavity at zero in \eqref{eq:peak} gives
$D_e(s)=E(0)$ by using $v=0$ for equality. This always holds
at $s=w_+$. If $\Phi'(0)\le0$, choosing $v=-\Phi'(0)$ instead
gives $E(-v)=\log R$ and $D_e(s)\ge P_e(s)$, so the descent does
not lower the Hausdorff answer. If $\Phi'(0)>0$, $E(-v)\le E(0)$
for $v\ge0$. In this case $D_e(s)<P_e(s)$ exactly when
$P_e(s)>E(0)$ by compactness and the choice zero. These checks
separate the roles of the two constraints. In the positive
uniform-drift case one also has, for $s>0$,
\[
 D_e(s)>E(0)\quad\Longleftrightarrow\quad
                    P_e(s)>E(0)+sE'(0).
\]
Indeed $E$ is differentiable at zero since $\Phi''>0$ and zero
is interior to the drift interval. For $v>0$ the descent expression
exceeds $E(0)$ precisely when
$P_e(s)>E(0)+s(E(0)-E(-v))/v$. These secant slopes have infimum
$E'(0)$ by concavity. If $e=E(0)$ then $P_e=E$ and the mixed row
reduces numerically to the ordinary interval spectrum. For
$\bar w\le0\le\Phi'(1)$ this equality follows from the minimizing
tilt in \eqref{eq:eret}.

Take $t=10000$ and five labels. A low digit has count one with
probability $.9$ and zero otherwise. Give each of the other four
one child, then give all remaining children to a uniformly chosen
one of those four. The means are $.9$ and four copies of
$m=(10000-.9)/4$. Here $r_0=1$ and $e\ge\log 3.9$ by the one-step
loop count. With $\ell=-\log .9$ and $x=\ell/(\log m+\ell)$,
\[
 E(0)=-x\log(x/4)-(1-x)\log(1-x)<0.1.
\]
For example $x<.014$ and the expression is at most
$x\log(4/x)+x$. The exact positive-rate spectrum therefore jumps
at zero. The concave envelope from the partition function exceeds
it on an open interval. At the interior peak $s=\ell/2$, the chord
to $E(w_+)=\log4$ gives $P_e(s)\ge\log3.9$. Using $v=\ell$ for
a lower bound and $v/(v+s)\le2/3$ for the upper one gives
\[
 E(0)<\tfrac23\log3.9\le D_e(s)
       \le\tfrac23\log5+\tfrac13 E(0)<\log3.9\le\min(e,P_e(s)).
\]
Here the rightmost minimum uses two \emph{single-depth} rates.
The exact limiting level at $s>0$ instead has exponent $E(s)$.
At the largest peak, $D_e(w_+)=E(0)$, so even a substantial gap
from single-depth counts there need not distinguish the result
from ordinary additive averages.

A second test distinguishes all three comparisons at once. Set
$s=1$, still below the uniform mean $(4\log m-\ell)/5$.
For $-\ell\le z\le\log m$ use
\[
 x_z=\frac{z+\ell}{\log m+\ell},\qquad
 E(z)=-x_z\log(x_z/4)-(1-x_z)\log(1-x_z).
\]
The additive interval $[0,1]$ gives $E(0)$ and $E(1)$ for its
two dimensions in growth units, since $E$ is increasing there.
But $P_e(1)\ge P'=(1-1/\log m)\log3.9+(\log4)/\log m$.
Use the admissible descent $v=.05$ below and bound $P_e(1)$ by
$\log5$ and $E(-v)$ by $E(0)$ above. This gives
\[
 \begin{aligned}
 E(0)<.09<.1138
 &<\frac{.05P'+E(-.05)}{1.05}
       \le D_e(1)\le\frac{\ell\log5+E(0)}{1+\ell}<.234,\\
 .597&<E(1)<.598<\log3.9<1.3642<P'.
 \end{aligned}
\]
For instance all decimal inequalities follow by reducing each
logarithm by powers of two to $1\le x\le2$ and summing
$2\sum_{j=0}^{15} y^{2j+1}/(2j+1)$, $y=(x-1)/(x+1)$,
with remainder at most $2y^{33}/(33(1-y^2))$, also for $\log2$.
Thus the oscillating Hausdorff exponent is strictly above the
additive answer and below both the smaller exact-level exponent
and the smaller single-depth rate. Its packing exponent is at
least $P'$, also strictly above the additive answer.
With unchanged means, divide the $t-N_d$ remaining children as
evenly as possible among the four high digits, randomly permuted.
Now $Kf\le(2/.9+4/2499)f$ for $f(k)=1/k$. Indeed for
$X\sim\mathrm{Bin}(k,p)$,
\[
 k\E[\one_{\{X>0\}}/X]\le2k\E[1/(1+X)]\le2/p
\]
by integrating $(1-p+px)^k$ on $[0,1]$, and every high count is
at least $2499$ per parent. Iteration bounds $\exp e$ strictly
below $3.9$ despite equal means.

For a random endpoint let the low count be two with probability
$.45$ and zero otherwise. Give one to each high digit. Independently
with probability $.99$ concentrate the rest on a uniformly chosen
high digit, and otherwise split the rest evenly up to one, randomly
permuted. The means are unchanged and $r_0=2$. From a singleton the
singleton offspring count is three with probability $.99$ and zero
otherwise. It has $L_1=2.97$ and extinction probability strictly
between zero and one, the smaller nonnegative solution of $x=.01+.99x^3$, namely
$(\sqrt{1+4/99}-1)/2$.
There is no return to one.

To bound $e$ use $f(k)=1/k$ on $k\ge2$. The low contribution to
$Af/f$ is $(k/2)\E[\one_{\{X>0\}}/X]$ for
$X\sim\mathrm{Bin}(k,.45)$. For each high label a parent supplies
at least $2499$ with probability at least $1/4$, independently
between parents, and otherwise at least one. The four contributions
sum to at most $4(3/4)^k+32/2499$ by the binomial bound. For
$k=2,3,4,5$, substitution in
\[
 4(3/4)^k+\frac k2\sum_{j=1}^k
          \binom{k}{j}\frac{9^j11^{k-j}}{20^k j}
\]
gives at most $2.847$ in each case. For $k\ge6$ the bound is
$4(3/4)^6+1/.45$. Adding $32/2499$ gives
$\exp e<2.946942<2.97$
by iteration. Thus in the plain tree from one founder the thin
endpoint and sufficiently negative partition orders have two
different possible values with positive probability. For the latter
claim use $\max_{s\ge0}(E(s)+qs)\to E(0)$ as $q\to-\infty$.
The total population never dies.

\section{Conditional population on balanced distance fibers}\label{sec:balance}

Return to the distance model. Call the slow tuple together with the
row a base label and put $L_0=aB$. Assume \emph{each} base label has
exactly $t\ge2$ children almost surely, with the same column count
law as in Theorem~\ref{th:mass} for each label. Different base labels
at a parent may have dependent counts. Thus $M=tL_0$ and
$P=\mathrm{Unif}_B\times(m_i/t)_i$. Use nonadjacent column digits
in base $C$, the two drift signs and
\begin{equation}\label{eq:sparse}
           C>B R_{\rm eff},\qquad R_{\rm eff}=\min_{0\le q\le1}
                                        \sum_i m_i^q .
\end{equation}

\begin{theorem}\label{th:balanced}
Almost surely for every admissible $F$, the population readings are
equivalent to volume on $F(K)$. At volume-almost every reading there
with nonempty fiber the ordinary conditional probability has full
support on that fiber and satisfies Theorem~\ref{th:mass} for local
dimensions, the level sets and the centered-ball formula. There is
a finite separated decomposition into pieces coded by column
cylinders. For counts and the cylinder partition use these pieces
separately and then sum, with $h_0$ the largest activity exponent
over pieces.
\end{theorem}

\begin{proof}
Write $X=(x,y)$ and let $E$ be the full column Cantor set. Its upper
box dimension is $\log R/c<1$ by separation. In \eqref{eq:normal}
the base Jacobian has absolute value $|g_y|$. The plane $g_y=0$
on $[0,1]^p\times E$ is solvable for $y$ using the displayed
formula for $g_v$ at $(x,v)$, so its image has dimension at most
$p-1+\log R/c<p$. The same bound holds for the base faces and
all base grid faces. These deterministic null images may be removed
per observer. On the remainder the equation with $s$ fixed is
quadratic in $y$ with simple roots, each giving a smooth local graph
$X=h(\tau,z)$ in the transformed reading $\tau$ and column $z$.
The inverse derivative in $\tau$ is nonsingular. Use countably
many relatively compact chart patches in parameters, output and
column, with extensions to larger regular patches and bounds on
first derivatives and inverse Jacobians. For a fixed good output
the candidate preimages in the full cube times $E$ split into finitely
many such branches over column cylinders. Indeed at each column the
simple interior roots persist locally, and no new roots in the cube
can appear by compactness and the exclusions of critical and boundary
points. Cover $E$ by finitely many such neighborhoods and refine
to disjoint sufficiently deep cylinders.

\subsubsection*{Avoiding the grid at every reached parent}
For each prescribed base word of length $n-1$, the expected count of
distinct occupied column words is at most $R_{\rm eff}^{n-1}$.
For $0<q\le1$ bound occupancy by $Z^q$ and its expectation by the
$q$th power of the mean, which is the corresponding power of a
product of $m_i$. At zero count all words. Minimize after summing.
By Markov almost surely the number of distinct full visible parents
is eventually at most $\mathrm e^{\sqrt n}(L_0R_{\rm eff})^{n-1}$.

Let $G_n$ be the union of level $n$ base grid faces. For any fixed
integer $K_1$ the portion of one such parent box within $K_1 C^{-n}$
of $G_n$ has image volume at most
\[
              O_{F,K_1}\big(L_0^{-(n-1)}(B/C)^n\big).
\]
Indeed the parent base box has volume $L_0^{-(n-1)}$ and smallest
side $B^{1-n}$. Only boundedly many next faces per coordinate meet
it. Cover the strips by base cubes of mesh $C^{1-n}$, allowing
this much extra width in every direction. This enlargement preserves
the displayed bound up to constants and the parent column fits one
such mesh. Each image costs $O_F(C^{p(1-n)})$. Summing over occupied
parents and $n$ converges by \eqref{eq:sparse}. Hence for every
$F$ at almost every output, for each fixed $K_1$ and all large $n$,
every candidate graph point in an occupied level $n-1$ box satisfies
\begin{equation}\label{eq:grid}
                         \dist(X,G_n)>K_1 C^{-n}.
\end{equation}
This includes points without known continuation in the box.

Fix such an output. Choose $K_1$ larger than twice $C$ times the
maximum graph Lipschitz bound in $z$. Refine the branch decomposition
to a common depth $N$ past the threshold in \eqref{eq:grid}, with
constant base digits for all levels up to that threshold. This is
possible by compactness and the exclusions of grid faces. If one
point on a branch in a column cylinder of depth $n-1$ matches an
occupied parent, the oscillation on the cylinder is at most the
graph bound times $C^{1-n}$. By \eqref{eq:grid} the entire cylinder
on this branch stays in the same parent base box and has the same
next base digit. For levels from the threshold to $N$ apply this
argument on the finer initial cylinders. Discard unmatched pieces.
Thus each remaining piece starts with a fixed finite positive number
of particles having the same full prefix. Thereafter the prescribed
next base digit is determined by preceding columns alone. Every
matching particle has exactly $t$ children of that digit. Infinite
continuations give points on the graph by nested base boxes, and
all realized points arise this way. The pieces are compact, disjoint
and separated. Their column codings are bi-Lipschitz by separation
and the graph bound.

\subsubsection*{Identifying the conditional probability}
We use the weighted area formula for Lipschitz maps in equal
dimensions \cite[Theorem 2]{Area}. Order the $t$ children for each
base label. For a fixed tree sample a Lebesgue base point $X$ and
an independent sequence $\xi$ of uniform indices in $\{1,\ldots,t\}$.
Following the indicated child at each successive base digit gives
exactly the ordinary population, since each child has probability
$1/(L_0t)$ at a step. Write $z_\xi(X)$ for its column. Off the grids,
the set of $X$ satisfying $C^n\dist(X,G_n)\to\infty$ has full volume,
by summing the volumes $O_{K_1}((B/C)^n)$ and taking all integer
$K_1$. On this set $z_\xi$ is flat to first order for every $\xi$.
If $X,X'$ first differ at digit $n$, their columns differ by at most
$C^{1-n}$ and $|X-X'|\ge\dist(X,G_n)$. As $X'\to X$ that index
tends to infinity. Group by an onset for $\dist(X,G_n)\ge C^{-n}$
and a common initial cell, making the pieces Borel and disjoint.
On each, the column is Lipschitz and any Lipschitz extension has
derivative zero almost everywhere on the piece by differentiability
and the density point theorem. Consequently the absolute Jacobian
of $X\mapsto\mathcal F(X,z_\xi(X))$ is $|g_y|$ there almost everywhere.

The ordinary law is strict. By Theorem~\ref{th:laws} all the excluded
output null sets carry zero population mass. On the remaining
outputs every realized preimage satisfies the flatness condition by
\eqref{eq:grid}, and the base determinant is nonzero. Apply the area
formula on the disjoint Lipschitz pieces for fixed $\xi$ with a
nonnegative continuous spatial test times the reciprocal base Jacobian
on the regular set. Integrating in $\xi$ gives the output density
for that test as the integral over $\xi$ of the sum over inverse
points of the test divided by $|g_y|$. The use of Fubini here can
also be seen directly on Borel sets. The good-output conditions are
countable exclusions of compact images and limsups of such images.
On these outputs the inverse relation for $(\tau,\xi)$ is Borel
with finite sections, since after the initial piece and prefix
the next base digit and index determine the continuation. The
Borel enumeration theorem for countable sections
\cite[Theorem 18.10]{Kec} gives measurable
sums. Equivalently one can enumerate the finitely many initial
branches and prefixes on sets with fixed chart and threshold, then
take limits of the digit recursions.

On one resulting graph piece a positive column prefix of depth
$n\ge N$ has $Z(u)$ different index prefixes. The base digits through
$n$ are fixed for that word. For every matching index prefix and
every index tail there is exactly one continuation on that piece.
Thus its contribution before the inverse Jacobian is $Z(u)t^{-n}$.
On the compact piece $|g_y|^{-1}$ is bounded above and below by
positive constants. The scalar density is therefore positive and
finite for almost every nonempty output. A countable determining
family of spatial tests identifies the actual disintegration after
division by this density. It gives the cylinder comparison
\begin{equation}\label{eq:compare}
              \mu_\tau(\text{piece cylinder }u)\asymp_\tau Z(u)t^{-n}
\end{equation}
uniformly in depth on that fiber. Every such cylinder has positive
mass. This proves full support and the claimed equivalence on the image.

\subsubsection*{Uniformity of the multiplicity arguments}
For the weak first-moment bound when $\Phi'(0)\le0$, the same
occupied-word count gives $\exp(n(\log L_0+e)+o(n))$ full words
at level $n$, by \eqref{eq:eret}. Each full prefix box has output
volume $O_F(L_0^{-n})$ by filling the base at mesh $C^{-n}$.
Integrate the count meeting the fiber and use Markov with another
$\mathrm e^{\sqrt n}$ slack. For every $F$ separately almost every output
therefore meets at most $\exp(en+o(n))$ full words. This suffices
for all subcollections on the graph pieces because every reached
word has a continuation. The additive fixed starting depth has
no effect on the exponents.

For comparison, at $C>BR$ one could count all column words on
a deterministic inverse graph for a fixed observer and apply
Fubini to the fixed assignments. Neither that argument nor almost
sure growth for each fixed starting prefix alone justifies choosing
the observer from the tree.

We justify the stronger tests for the other estimates, including
\eqref{eq:large}, \eqref{eq:constant}, \eqref{eq:super}'s random
sum estimate, the starting trials and \eqref{eq:conc}.
Fix a chart, initial cylinder and base prefix, starting depth,
bounds on the derivatives and grid threshold, and an initial particle
configuration. These data can be grouped countably, conditioning
only on the finite tree through the starting depth. For each test
ending by depth $n$ use a deterministic net in parameter and output
space of mesh $\mathrm e^{-Dn}$ with $D>c$, on the enlarged chart.
For each net point prescribe the next base digit at every preceding
column word by evaluating the graph at a fixed representative in
its column cylinder. Use a default digit outside the chart.
For a given column word these digits prescribe a full base word
recursively from the fixed initial prefix. The resulting assignment
is deterministic on the entire finite column tree. There are
$\exp(O(n))$ assignments, one per net point, regardless of the
number of nodes in that tree. By the grid margin and the
oscillation bound, at each reached word of a good output the true
digit agrees with this prescription for a closest net point, for
all large terminal depths $n$. Indeed throughout the parent cylinder
the remaining distance from the next faces is at least
$K_1 C^{-j}/2$ at step $j\le n$, whereas net error is $O(\mathrm e^{-Dn})$.
Take representatives in $E$ with the stated prefix. The assigned
and actual trees have identical starting particles. Agreement on
the next digit at a reached word then gives exactly the same children,
including their identities and coincident labels. Induction proves
equality of the reached trees through the terminal depth. No
agreement on unreached nodes is required.

For a fixed deterministic assignment the selected count vectors
have exactly the independent-parent law of Section~\ref{sec:mass}.
The summable strong failure bounds there and in Section~\ref{sec:exc}
absorb the net size, also for a step starting at depth $j$ and ending
by a fixed multiple of $j$ by using that terminal net. In applying
\eqref{eq:conc} test the full finite operations with their actual
pasts, before selecting the net point of a realized branch. Auxiliary
uniforms can be indexed by full word addresses and operation data.
Use Fubini for the countably many tests. Hence the estimates apply
even to the assignments selected by the tree and output, with activity
defined by realized growth. More explicitly, for any fixed terminal
multiple $D_2$, group by the absolute step start $j$ and take the
net through $\lceil D_2 j\rceil$. For fixed operation bounds the
total late failure probability is bounded by a summable series
\[
 \sum_j \exp\{O_{D_2,l}(j\log(j+2))-\Omega(j^3)\}.
\]
The constants can depend on the prescribed starting configuration,
including its multiplicity. All random steps have terminal depths
of this form for some integer $D_2$. The type steps use the
one-generation estimate at each actual depth. The net point can
change with $j$, since each bound concerns a finite past and step.
No event about survival of an infinite net assignment is required. This gives one tree event for all observers.

Finally \eqref{eq:compare}, bounded depth offsets and bi-Lipschitz
coding preserve the local dimensions and both set dimensions.
For a finite separated union take the maximum of the dimensions
and of the exponential counts, giving exactly the largest $h_0$.
For each fixed real order bounded comparison factors preserve the
log partition rates. Centered balls are bracketed by cylinders as
before. No claim about negative orders of arbitrary translated grid
fragments is used.
\end{proof}

The improvement $R_{\rm eff}<R$ occurs exactly when $\Phi'(0)<0$,
by convexity. In that range the activity correction is dominated by
$e$ and the descent does not lower the spectrum. For example take $A=2$, $B=3$, $C=7$, $t=2$ and iid columns
$0,2,4$ of probabilities $(3/4,1/8,1/8)$ for each base label.
Then $B R_{\rm eff}\le Bt=6<7<9=BR$, both drift signs occur
and the uniform drift is negative. The binding descent
example of Section~\ref{sub:examples} also occurs under the stronger
condition $C>BR$, for instance with $A=2,B=3,C=16$ and columns
$0,2,4,6,8$. The two outcomes for a plain tree do not assert
independent outcomes at distinct distance readings.

\section{Time-dependent laws under ordinary projections}\label{sec:orth}

The comparison by finite approximations also applies to similarity
codings. Here we average over the observer. Fix finitely many
invertible strictly contracting similarities of $\R^D$, with ratios
in $[r_{\min},r_{\max}]\subset(0,1)$, coding the full one-sided
shift by the nested images of the attractor. We impose no separation,
common ratio or rotation condition. A rule of memory $l\ge0$ assigns
a positive stochastic row to each word of $l$ preceding symbols.
Fix an initial past or a distribution on pasts. At successive times
one may use different such arrays. Use the entrywise supremum norm
over times. For a coded probability $\mu$ put
$\underline{\dim}_{\rm H}\mu=\inf\{\dh A:A\text{ Borel},\ \mu(A)>0\}$.

\begin{theorem}\label{th:orth}
Fix $1\le k<D$. Around every positive homogeneous finite-memory
rule whose coded probability has lower Hausdorff dimension $>k$
there is a deterministic positive radius. Allow every sequence of
rules of that memory in this open ball, and arbitrary finitely many
initial positive exceptions. For Haar-almost every $k$-plane $V$,
simultaneously for all these choices and all qualifying centers,
the orthogonal projections have mutually equivalent densities
with respect to plane volume. For each ordered pair the likelihood
ratio has a moment of some order $1+\epsilon$ under the denominator
law. Without the initial exceptions, for fixed initial distribution
the density depends locally real analytically in $L^1(V)$ on the
bounded sequence of free row entries.
\end{theorem}

\begin{proof}
The first step is a finite-state version of the near-one power-sum
argument of Shmerkin and Solomyak \cite[Theorem 5.1 and Remark 5.2]{SSo}.
For a homogeneous center $P$ let $S_n^P$ be the maximum over initial
states of $\sum_{I\in\calD_n}\mu(I)^q$, for the half-open dyadic
cubes of side $2^{-n}$ and $1<q\le2$. State changes cost a bounded
likelihood ratio since only the first $l$ factors can differ for the
same symbol sequence. All states thus have the same lower dimension.
We claim
\begin{equation}\label{eq:power}
                    S_{n+m}^P\le K^{q-1} S_n^P S_m^P
\end{equation}
with $K$ independent of $q$. Stop each word when its contraction
first falls to at most $2^{-n}$. The ratio is at least
$r_{\min}2^{-n}$. Group the stopped images by the coarse cube of a
representative point. Each group meets boundedly many neighboring
cubes and conversely each cube meets boundedly many groups. For
group masses $a_I$ we have $\sum a_I^q\le K_1^{q-1} S_n^P$.
Indeed split each coarse mass by groups on the symbolic space,
which only decreases the power sum, then merge boundedly many parts
per group. Within a group the normalized mixture has fine power sum
at most $K_2^{q-1}S_m^P$ by convexity. Each rescaled and rotated
fine grid has bounded overlap with the depth $m$ grid in both
directions by the ratio bounds, so the same splitting and merging
argument applies to every tail. Merging groups at the fine scale
costs a third factor of this form. This proves \eqref{eq:power}
even for overlapping codings.

Take $k<s'<\underline{\dim}_{\rm H}\mu$. The points in cubes of
mass $>2^{-ns'}$ infinitely often have dimension at most $s'$ by
counting, hence zero mass. Fatou on normalized negative log cube
mass gives a lower limit of at least $s'$ for Shannon entropy divided
by $n\log2$. Fix $k<s_1<s'$ and take a sufficiently large common
block $N$ for the finitely many states so each Shannon entropy exceeds
$Ns_1\log2+\log K$. The derivative at $q=1$ of each log power
sum is minus that entropy. Thus for a common $q>1$ close enough
to one, \eqref{eq:power} iterates, including bounded remainders, to
\begin{equation}\label{eq:qsum}
                   S_n^P\le C 2^{-(q-1)s_1n}.
\end{equation}
This works with common constants for any fixed pair $P,R$ of centers
of possibly different memories. Also their switched law using $P$
to the scale $n$ stop and restarting $R$ afterwards satisfies
\eqref{eq:qsum} at every depth uniformly in $n$. For depths $j\le n$
couple with the $P$ law by the shared stopped word and use bounded
neighbor overlap. For $j>n$ use the grouping proof with
$S_n^P S_{j-n}^R$.

\subsubsection*{Projected signed measures}
For any of these spatial probabilities $\mu$ and any signed or complex
measure $|\nu|\le\mu$, let $\nu_V$ be its orthogonal image. Use a
fixed smooth radial compact probability bump on each plane and put
$\varphi_j(x)=2^{kj}\varphi(2^j x)$, $D_j=\varphi_{j+1}-\varphi_j$.
We claim that for some $b>0$,
\begin{equation}\label{eq:fourier}
                   \int\|D_j*\nu_V\|_1\dint V\le C2^{-bj}.
\end{equation}
Choose $k<s_2<s_1$ and discard all cubes of mass $>2^{-s_2i}$ at
depths $i\ge J$. By \eqref{eq:qsum} the total discarded mass is
$O(2^{-(q-1)(s_1-s_2)J})$. The remaining probability restriction
has ball bound $C2^{s_2J}\rho^{s_2}$ for $\rho\le1$ by adjacent
cubes, hence energy of order $t$ bounded by $C_t2^{s_2J}$ for
$k<t<\min(s_2,D,k+2)$. Let $\nu'$ be the corresponding restriction.
Plancherel on the planes and polar coordinates bound the average
squared $L^2$ norm for $\nu'$ by
\[
 C\int_{\R^D}|\widehat{\nu'}(\xi)|^2
     |\widehat D_0(2^{-j}|\xi|)|^2|\xi|^{k-D}\dint\xi
       \le C 2^{-(t-k)j}2^{s_2J}.
\]
Indeed averaged angular measure is uniform and radial powers differ
by $|\xi|^{k-D}$. The radial multiplier vanishes at zero and is
bounded, so its square is $O((2^{-j}|\xi|)^{t-k})$. For clarity,
the Fourier energy identity here follows by integrating the
Gaussian kernel $e^{-\pi u|x-y|^2}$ with weight $u^{t/2-1}\dint u$
for $0<u<\infty$. On the spatial side absolute domination justifies
integration and gives a constant times the Riesz energy pairing.
Fourier inversion of the Gaussian gives the positive integrand
$|\widehat{\nu'}|^2 u^{-D/2}e^{-\pi|\xi|^2/u}$ and the integral
in $u$ gives a constant times $|\xi|^{t-D}$.
Use bounded output supports, Cauchy--Schwarz, $J$ a small fraction
of $j$, and the discarded mass in $L^1$ to obtain \eqref{eq:fourier}.
Summation and weak convergence of the mollifications give densities
almost everywhere in $V$ and mean variation error $O(2^{-bj})$
for approximation at level $j$.

For a fixed ordered pair compare the projected $P$ law to the
switched one at scale $n$. Smoothed at $j=\lfloor n/2\rfloor$
the common stopped prefix costs $O(2^{j-n})$ in $L^1$ by the
translation bound for the smooth kernel. The two other errors have
exponentially small plane mean uniformly in $n$. Markov and summation
give a variation error $O_V(e^{-b'n})$ almost surely for some $b'>0$.
The switched path law is bounded by $e^{C(n+1)}$ times the $R$ law,
since the stop takes $O(n+1)$ symbols and restarting affects only
finitely many further factors. Thus for any event the projected
$P$ mass is bounded by $O_V(e^{-b'n})$ plus $e^{C(n+1)}$ times the
projected $R$ mass. Choosing $n$ within one of the negative log of
the latter mass divided by $b'+C$ gives a positive power comparison,
with the zero case by a limit. Interchange the two fixed rules to
get the reverse bound.

\subsubsection*{The last changed time}
Fix one center $P$. Vary all free row entries by complex variables
$z_{i,a}$ at times $i\le L$, making the last entry in a row dependent
to preserve row sums. Revert to $P$ thereafter. For a fixed
initial state, on symbol paths
the likelihood polynomial relative to the central law is
\[
                    \prod_{i=1}^L\left(1+\sum_{a=1}^d
                            z_{i,a} b_{i,a}(\omega)\right).
\]
Here $d$ is the number of free entries per time, and each coefficient
is the signed indicator of the two affected transitions in the given
row divided by the central probability of the realized transition.
Thus $|b_{i,a}|\le B_0$ with $B_0$ the reciprocal minimum entry and
its conditional mean given the past is zero. A degree $h$ monomial
whose last changed time is $n$ has signed spatial coefficient $\nu$
with $|\nu|\le B_0^h\mu_P$.
Before coding the coefficient has zero integral in each symbolic
parent of length $n-1$, since the earlier factors are measurable
given the past and its last factor has conditional mean zero. Subtract the smoothed kernel at one representative per
parent. Its image diameter is $O(r_{\max}^{n-1})$, giving
\[
   \int\|\nu_V\|_{\TV}\dint V
       \le C B_0^h\left(2^j r_{\max}^{n-1}+2^{-bj}\right)
\]
by \eqref{eq:fourier} and its telescope. Cancellation is used before
merging any overlapping spatial images. Choose $j=\lfloor\alpha n\rfloor$
with $\alpha>0$ small. The parenthesis decays exponentially in $n$.

At radius $\delta$ the sum of the factors $B_0^h\delta^h$ at last
time $n$ is bounded by $(1+d B_0\delta)^n$. For small $\delta$
the bounds are summable even after multiplication by $e^{\kappa n}$
for some $\kappa>0$. Tonelli for the countable coefficients gives a
single full set of planes where their projected $L^1$ series converges
absolutely uniformly on the sequence ball, with truncation error
$O_V(e^{-\kappa L})$. The series is analytic on the open ball in
the Banach space of bounded sequences. Indeed the summable coefficient
majorant permits expansion at any interior sequence by the binomial
formula, with absolute convergence on a smaller ball whose radius
plus that sequence norm is less than $\delta$. Grouping by degree
gives continuous homogeneous polynomials by the same norm bounds
on products of coordinate evaluations. For real stochastic schedules
the sum gives the actual projection by weak convergence on every
fixed prefix and continuity of coding.

Shrink $\delta$ so positivity holds and the path likelihood comparison
between the real truncation and the center costs at most $e^{aL}$
both ways with $a=O(\delta)<\kappa$. The forward projection inequality
uses the truncation error directly. In reverse the multiplied error
is still $O_V(e^{-(\kappa-a)L})$. Optimizing as in
Section~\ref{sec:strict} gives both powers uniformly on this ball.

For each memory take a countable subcover of the qualifying centers
by half-radius neighborhoods of this kind in the finite-dimensional
space of homogeneous arrays. A center inside one has a positive
sequence radius inside the corresponding full ball. The deterministic radius assigned
to that center can be taken small enough that its entire sequence
neighborhood lies inside this ball. For each fixed memory, mixtures over initial states preserve
the analytic expansion by finite linearity. Connect each
selected center to one qualifying reference by the fixed-pair result
if the class is nonempty. Take the intersection of the countably
many full sets, including all finitely many initial states for
each center. Initial distributions are mixtures, and changing a past
or making finitely many initial positive exceptions costs only bounded
likelihood factors in either direction. Composition of event powers
and the tail integration from Section~\ref{sec:strict} give the stated
moments. This proves the theorem without a connectedness assumption
on the homogeneous centers.
\end{proof}

\begin{samepage}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

Codex generated the manuscript draft from supplied material and
instructions, checked arguments and references, and revised the text.
\end{samepage}

\end{document}